\documentclass[12pt,letterpaper]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[english]{babel}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage{stmaryrd}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{graphicx}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={Bootstrapping GAGA Theorems},pdfauthor={Aniruddh Venkatesan}}

\allowdisplaybreaks[2]
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[subsection]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}[theorem]{Theorem}
\newtheorem{maincorollary}[theorem]{Corollary}
\newtheorem*{standinghyp}{Hypothesis ($\star$)}

\theoremstyle{definition}

\newtheorem{construction}[theorem]{Construction}

\numberwithin{equation}{subsection}
\setlist[enumerate]{label=(\arabic*),leftmargin=*,topsep=3pt,itemsep=1pt,parsep=0pt}
\setlist[itemize]{leftmargin=*,topsep=3pt,itemsep=1pt,parsep=0pt}

\title[Bootstrapping GAGA theorems]{Bootstrapping GAGA Theorems}
\author{Aniruddh Venkatesan}
\date{}

\begin{document}

\begin{abstract}
Let $X$ be a noetherian scheme with affine diagonal, let $\mathcal{X}$ be a quasi-compact, quasi-separated, locally strongly noetherian analytic adic space, and let $\lambda\colon \mathcal{X} \to X$ be a morphism of locally ringed spaces. We prove a general bootstrapping principle for non-archimedean GAGA: if $\lambda^*$ induces an exact equivalence $\operatorname{Coh}(X) \xrightarrow{\sim} \operatorname{Coh}(\mathcal{X})$ compatible with coherent cohomology, then the same holds for every proper $X$-scheme $Y \to X$ and its relative Huber analytification $Y_{\mathcal{X}}^{\mathrm{ad}} \to Y$. More generally, we establish a fully faithful, colimit-preserving, strong symmetric monoidal functor $\alpha_Y\colon D_{\mathrm{qc}}(Y) \to \mathcal{C}_{\Box}(Y_{\mathcal{X}}^{\mathrm{an}})$ into solid quasi-coherent complexes that restricts to a symmetric monoidal equivalence $D_{\mathrm{pc}}(Y) \xrightarrow{\sim} D_{\mathrm{pc}}^{\Box}(Y_{\mathcal{X}}^{\mathrm{an}})$ and commutes with proper pushforwards. The proof adapts the boundary-localization method of Clausen--Scholze to non-affine bases by algebraizing the proper direct images of boundary twists directly on $X$. As an application, we deduce relative GAGA theorems---both solid and classical---for proper schemes over the Fargues--Fontaine curve in equal and mixed characteristic.
\end{abstract}

\maketitle

\tableofcontents

\section{Introduction}\label{sec:intro}

Since Serre's foundational comparison between algebraic and complex analytic geometry \cite{Ser56}, non-archimedean GAGA theorems have been established in a variety of settings, primarily over affinoid or formal-scheme bases \cite{Hub94, FK18, And21, Hal22, Wan26}. In modern $p$-adic Hodge theory, however, one frequently encounters global non-affinoid bases whose schematic and adic incarnations already satisfy GAGA---most prominently the Fargues--Fontaine curve $X_{F,E}$ \cite{FF18, KL19, FS24}. Whether GAGA extends automatically to proper varieties over $X_{F,E}$ was posed as an open question by Kedlaya \cite{Ked23, Ked24}.

In this paper, we establish a general \emph{GAGA bootstrapping principle} in non-archimedean geometry: any base comparison morphism $\lambda\colon \mathcal{X} \to X$ satisfying coherent and cohomological GAGA automatically lifts to all proper $X$-schemes, at both the derived solid level and the classical Huber level.

\subsection{Setup and main results}

Throughout this paper, we work under the following standing hypotheses on the base:

\begin{standinghyp}
Let $X$ be a noetherian scheme with affine diagonal, let $\mathcal{X}$ be a quasi-compact, quasi-separated (qcqs), locally strongly noetherian analytic adic space, and let $\lambda\colon \mathcal{X} \to X$ be a morphism of locally ringed spaces such that pullback induces an exact equivalence
\[
\lambda^*\colon \operatorname{Coh}(X) \xrightarrow{\;\sim\;} \operatorname{Coh}(\mathcal{X})
\]
and the canonical comparison morphisms
\[
H^i(X, \mathcal{F}) \xrightarrow{\;\sim\;} H^i(\mathcal{X}, \lambda^*\mathcal{F})
\]
are isomorphisms for all $\mathcal{F} \in \operatorname{Coh}(X)$ and all $i \ge 0$.
\end{standinghyp}

For any separated finitely presented $X$-scheme $T$, gluing the local constructions of \cite[A.9--A.13]{LH26} over strongly noetherian affinoid charts of $\mathcal{X}$ yields two analytic stacks over $\mathcal{X}^{\Box}$: the \emph{algebraic realization} $T_{\mathcal{X}}^{\mathrm{alg}}$ and the \emph{analytic locus} $T_{\mathcal{X}}^{\mathrm{an}}$, related by a canonical morphism $j_T\colon T_{\mathcal{X}}^{\mathrm{an}} \to T_{\mathcal{X}}^{\mathrm{alg}}$ that is an equivalence whenever $T/X$ is proper (Proposition~\ref{prop:rel-realizations}). Similarly, gluing Huber's relative analytifications \cite[Proposition~3.8]{Hub94} produces a locally strongly noetherian adic space $T_{\mathcal{X}}^{\mathrm{ad}} \to \mathcal{X}$ together with a morphism of locally ringed spaces $c_T\colon T_{\mathcal{X}}^{\mathrm{ad}} \to T$ (Proposition~\ref{prop:huber-rel}).

Write $D_{\mathrm{qc}}(T)$ for the stable $\infty$-category of quasi-coherent complexes and $D_{\mathrm{pc}}(T)$ for its full subcategory of pseudocoherent complexes (which coincides with $D_{\mathrm{coh}}^{-}(T)$ when $T$ is noetherian). On the analytic side, let $\mathcal{C}_{\Box}(\mathcal{Z})$ denote the stable $\infty$-category of solid quasi-coherent complexes on an analytic stack $\mathcal{Z}$, and let $D_{\mathrm{pc}}^{\Box}(T_{\mathcal{X}}^{\mathrm{an}}) \subset \mathcal{C}_{\Box}(T_{\mathcal{X}}^{\mathrm{an}})$ denote the subcategory cut out by nuclearity and pseudocompactness on bounded charts \cite[A.15]{LH26}; over a strongly noetherian Tate affinoid $V = \operatorname{Spa}(R, R^+)$, this coincides with the essential image $\operatorname{Cond}_R(D_{\mathrm{pc}}(R)) \subset D_{\Box}(R, R^+)$ \cite[Theorem~5.50]{And21}.

Our first main theorem lifts Hypothesis~($\star$) to the solid derived setting.

\begin{maintheorem}[Theorem~\ref{thm:solid-gaga}]\label{thm:main-A}
Assume Hypothesis~($\star$), and let $f\colon Y \to X$ be a proper morphism. There is a canonical comparison functor
\[
\alpha_Y\colon D_{\mathrm{qc}}(Y) \longrightarrow \mathcal{C}_{\Box}(Y_{\mathcal{X}}^{\mathrm{an}})
\]
which is fully faithful, colimit-preserving, and strong symmetric monoidal. It carries perfect complexes to compact objects and restricts to a symmetric monoidal equivalence
\[
\alpha_Y\colon D_{\mathrm{pc}}(Y) \xrightarrow{\;\sim\;} D_{\mathrm{pc}}^{\Box}(Y_{\mathcal{X}}^{\mathrm{an}}).
\]
Moreover, for every $M \in D_{\mathrm{qc}}(Y)$, the canonical base-change and cohomology maps
\[
\alpha_X(\mathbf{R}f_* M) \xrightarrow{\;\sim\;} \mathbf{R}f_*^{\mathrm{an}}\alpha_Y(M), \qquad \mathbf{R}\Gamma(Y, M) \xrightarrow{\;\sim\;} \mathbf{R}\Gamma_{\Box}(Y_{\mathcal{X}}^{\mathrm{an}}, \alpha_Y M)
\]
are equivalences.
\end{maintheorem}

Comparing bounded charts with Huber's relative analytification and descending the ordinary affinoid $t$-structures recovers classical GAGA, together with relative pushforward comparisons for arbitrary morphisms between proper $X$-schemes.

\begin{maintheorem}[Theorem~\ref{thm:classical-gaga} and Corollary~\ref{cor:change-base}]\label{thm:main-B}
Assume Hypothesis~($\star$), and let $f\colon Y \to X$ be a proper morphism. Relative Huber analytification $c_Y\colon Y_{\mathcal{X}}^{\mathrm{ad}} \to Y$ induces canonical equivalences
\begin{align*}
\operatorname{Coh}(Y) &\xrightarrow{\;\sim\;} \operatorname{Coh}(Y_{\mathcal{X}}^{\mathrm{ad}}), &
D_{\mathrm{coh}}^{b}(Y) &\xrightarrow{\;\sim\;} D_{\mathrm{coh}}^{b}(Y_{\mathcal{X}}^{\mathrm{ad}}), \\
\operatorname{Perf}(Y) &\xrightarrow{\;\sim\;} \operatorname{Perf}(Y_{\mathcal{X}}^{\mathrm{ad}}), &
\operatorname{Vect}(Y) &\xrightarrow{\;\sim\;} \operatorname{Vect}(Y_{\mathcal{X}}^{\mathrm{ad}}),
\end{align*}
where the coherent equivalence is exact and symmetric monoidal. For every morphism $g\colon Y \to Z$ of proper $X$-schemes and every $M \in D_{\mathrm{coh}}^{b}(Y)$ (resp.\ $\mathcal{F} \in \operatorname{Coh}(Y)$ and $i \ge 0$), the canonical morphisms
\[
\mathbf{L}c_Z^* \mathbf{R}g_* M \xrightarrow{\;\sim\;} \mathbf{R}g_*^{\mathrm{ad}} \mathbf{L}c_Y^* M, \qquad
(\mathbf{R}^i f_* \mathcal{F})^{\mathrm{ad}} \xrightarrow{\;\sim\;} \mathbf{R}^i f_*^{\mathrm{ad}}(\mathcal{F}^{\mathrm{ad}}), \qquad
H^i(Y, \mathcal{F}) \xrightarrow{\;\sim\;} H^i(Y_{\mathcal{X}}^{\mathrm{ad}}, \mathcal{F}^{\mathrm{ad}})
\]
are equivalences/isomorphisms, compatibly with composition.
\end{maintheorem}

The engine driving Theorem~\ref{thm:main-A} is a relative boundary-localization formula that algebraizes open direct images over a potentially non-affine base $X$. Let $f\colon Y \to X$ be proper, let $j\colon U \hookrightarrow Y$ be a quasi-compact open immersion, and set $q = f \circ j$. Blowing up a coherent ideal cutting out $Y \setminus U$ yields a projective morphism $p\colon \tilde{Y} \to Y$ which is an isomorphism over $U$ with effective Cartier boundary divisor $D$ (Lemma~\ref{lem:blowup}). Put $\tilde{f} = f \circ p$; for $C \in \mathcal{C}_{\Box}(Y_{\mathcal{X}}^{\mathrm{an}})$, set $\tilde{C} = (p^{\mathrm{an}})^* C$ and $E_n(C) = \mathbf{R}\tilde{f}_*^{\mathrm{an}}(\tilde{C}(nD))$ for $n \ge 0$, with transition maps induced by the canonical section $\mathcal{O}_{\tilde{Y}} \to \mathcal{O}_{\tilde{Y}}(D)$.

\begin{maintheorem}[Theorem~\ref{thm:boundary-loc}]\label{thm:main-C}
In the notation above, for every $C \in \mathcal{C}_{\Box}(Y_{\mathcal{X}}^{\mathrm{an}})$ there is a natural equivalence
\[
\mathbf{R}q_*^{\mathrm{alg}} j^{\mathrm{alg},*} C \simeq \operatorname*{colim}_{n \ge 0} \mathbf{R}\tilde{f}_*^{\mathrm{an}}(\tilde{C}(nD)).
\]
If $C \in D_{\mathrm{pc}}^{\Box}(Y_{\mathcal{X}}^{\mathrm{an}})$, then each $E_n(C)$ lies in $D_{\mathrm{pc}}^{\Box}(\mathcal{X})$, and the sequential diagram $E_\bullet(C)$ lifts functorially---uniquely up to contractible choice---to a diagram $M_\bullet(C) \in \operatorname{Fun}(\mathbb{N}, D_{\mathrm{pc}}(X))$ satisfying $\alpha_X M_\bullet(C) \simeq E_\bullet(C)$. Its colimit $M_U(C) = \operatorname*{colim}_n M_n(C) \in D_{\mathrm{qc}}(X)$ satisfies
\[
\alpha_X(M_U(C)) \simeq \mathbf{R}q_*^{\mathrm{alg}} j^{\mathrm{alg},*} C
\]
and is canonically independent of the choice of blowup.
\end{maintheorem}

As our principal arithmetic application, let $E$ be a non-archimedean local field with residue field $\mathbb{F}_q$, and let $F$ be a complete perfectoid field of characteristic $p$ containing $\mathbb{F}_q$. The schematic and adic Fargues--Fontaine curves $X_{F,E}^{\mathrm{sch}}$ and $X_{F,E}^{\mathrm{ad}}$ satisfy Hypothesis~($\star$) by \cite[Theorems~4.7.3--4.7.5]{KL19} together with an explicit two-annulus affinoid cover.

\begin{maincorollary}[Theorem~\ref{thm:ff-gaga}]\label{cor:main-D}
Let $X = X_{F,E}^{\mathrm{sch}}$ and $\mathcal{X} = X_{F,E}^{\mathrm{ad}}$ be the schematic and adic Fargues--Fontaine curves in equal or mixed characteristic. Then Theorems~\ref{thm:main-A} and~\ref{thm:main-B} hold for every proper $X$-scheme $Y$.
\end{maincorollary}

\subsection{Strategy of the proof and relation to prior work}

Our argument adapts the boundary-localization strategy of Clausen--Scholze \cite[Theorem~13.10]{CS26}---specifically its Tate-base formulation due to Li-Huerta \cite[A.13, A.16--A.18]{LH26}---to an arbitrary non-affine base $(X, \mathcal{X})$ satisfying Hypothesis~($\star$). Whereas \cite{CS26} and \cite{LH26} work over $\operatorname{Spec}\mathbb{C}$ or a single affinoid $\operatorname{Spa}(R, R^+)$, allowing boundary pushforwards to be algebraized directly as complexes of modules over the base ring, over a global base $X$ the direct images $E_n(C) \in D_{\mathrm{pc}}^{\Box}(\mathcal{X})$ must be algebraized globally as complexes of sheaves on $X$ together with coherent transition data.

The proof proceeds in four stages:
\begin{enumerate}[label=(\arabic*)]
\item \emph{Base bootstrapping (Section~\ref{sec:base}).} Exactness of $\lambda^*$ forces all affinoid chart maps $A \to R$ to be flat (Lemma~\ref{lem:chart-flat}), yielding a strong symmetric monoidal, colimit-preserving functor $\alpha_X\colon D_{\mathrm{qc}}(X) \to \mathcal{C}_{\Box}(\mathcal{X})$. Coherent cohomology comparison implies full faithfulness on $\operatorname{Perf}(X)$, while finite open-cover descent ensures compactness of the tensor unit in $\mathcal{C}_{\Box}(\mathcal{X})$; passing to filtered colimits via $D_{\mathrm{qc}}(X) \simeq \operatorname{Ind}(\operatorname{Perf}(X))$ gives full faithfulness on all of $D_{\mathrm{qc}}(X)$ (Theorem~\ref{thm:base-ff}). Bounded coherent complexes are then algebraized inductively via truncation triangles, and general pseudocoherent complexes are reconstructed via derived inverse limits of bounded truncations on affine opens (Proposition~\ref{prop:base-pc-equiv}). Crucially, coherent GAGA on skyscraper sheaves produces a finite affinoid cover whose coordinate spectra form an fpqc cover $\coprod_i \operatorname{Spec} R_i \to X$ (Lemma~\ref{lem:base-fpqc}).
\item \emph{Relative full faithfulness and affinoid preparations (Sections~\ref{sec:rel-ff}--\ref{sec:loc-huber}).} Because $X$ has affine diagonal, any affine open $U$ of a separated finitely presented $X$-scheme $T$ is affine over $X$. The solid category $\mathcal{C}_{\Box}(U_{\mathcal{X}}^{\mathrm{alg}})$ identifies with $\operatorname{Mod}_{\alpha_X(q_*\mathcal{O}_U)}(\mathcal{C}_{\Box}(\mathcal{X}))$ (Lemma~\ref{lem:affine-mod}), whence full faithfulness of $\alpha_X$ lifts to $\alpha_U$ and glues by Zariski descent to $\alpha_T$ (Proposition~\ref{prop:rel-ff}). In Section~\ref{sec:loc-huber}, we combine the affinoid proper-direct-image theorem of \cite{LH26} with open base change to show that $\mathbf{R}g_*^{\mathrm{an}}$ preserves colimits and $D_{\mathrm{pc}}^{\Box}$ globally (Proposition~\ref{prop:global-proper}), prove the algebraic localization formula $\mathbf{R}j_*^{\mathrm{alg}} j^{\mathrm{alg},*} K \simeq \operatorname*{colim}_n K(nD)$ (Lemma~\ref{lem:alg-loc}), identify $T^{\mathrm{an}} \simeq (T^{\mathrm{ad}/V})^{\Box}$ over strongly noetherian Tate affinoids (Proposition~\ref{prop:huber-comp}), and deduce the strongly noetherian Tate-affinoid case of solid GAGA (Proposition~\ref{prop:affinoid-gaga}).
\item \emph{Global pseudocoherent GAGA (Section~\ref{sec:bootstrapping}).} For $C \in D_{\mathrm{pc}}^{\Box}(Y_{\mathcal{X}}^{\mathrm{an}})$ and an affine open $j\colon U \hookrightarrow Y$, Theorem~\ref{thm:boundary-loc} algebraizes $\mathbf{R}q_*^{\mathrm{alg}} j^{\mathrm{alg},*} C$ as a colimit $M_U(C) \in D_{\mathrm{qc}}(X)$. Full faithfulness and strong monoidality of $\alpha_X$ lift the $\alpha_X(q_*\mathcal{O}_U)$-module structure to an object $N_U \in D_{\mathrm{qc}}(U)$ (Corollary~\ref{cor:affine-alg}). Base-changing to the fpqc cover $\coprod_i \operatorname{Spec} R_i \to X$ and invoking affinoid GAGA (Proposition~\ref{prop:affinoid-gaga}) detects that $N_U$ is pseudocoherent (Proposition~\ref{prop:fpqc-pc}). Zariski descent assembles these local preimages into $N \in D_{\mathrm{pc}}(Y)$ with $\alpha_Y(N) \simeq C$, and the proper pushforward comparison follows by testing against $\operatorname{Perf}(X)$ on $D_{\mathrm{pc}}(Y)$ and passing to filtered colimits (Theorem~\ref{thm:solid-gaga}).
\item \emph{Classical Huber GAGA and application (Sections~\ref{sec:classical}--\ref{sec:ff}).} Using the Huber comparison $\vartheta_{T,V}$ and the fpqc cover, we show that the $t$-structure transported along $\alpha_Y$ agrees with the chartwise affinoid $t$-structure, whose heart and bounded subcategory identify via sheafification with $\operatorname{Coh}(Y_{\mathcal{X}}^{\mathrm{ad}})$ and $D_{\mathrm{coh}}^{b}(Y_{\mathcal{X}}^{\mathrm{ad}})$ (Proposition~\ref{prop:glued-beta}). Vector bundles and perfect complexes are identified via dualizability and uniform Tor-amplitude, and proper pushforward compatibility is checked on rational affinoid opens via open base change (Proposition~\ref{prop:classical-pushforward}). Section~\ref{sec:ff} verifies Hypothesis~($\star$) for the Fargues--Fontaine curve.
\end{enumerate}

\subsection{Notation and conventions}

We work in the language of stable $\infty$-categories \cite{Lur09, Lur17}, using cohomological indexing throughout: $H^i(K[n]) = H^{i+n}(K)$. All tensor products, pullbacks, and pushforwards on derived categories are derived unless explicitly stated otherwise (except on coherent hearts, where $\otimes$ denotes the ordinary tensor product $\mathcal{H}^0(-\otimes^{\mathbf{L}} -)$). We write $\operatorname{Map}$ for mapping spectra in stable $\infty$-categories and mapping spaces otherwise.

We follow the framework of condensed mathematics, solid modules, analytic rings, and analytic stacks developed in \cite{Sch26a, Sch26b, And21, CS26, LH26}. In particular:
\begin{itemize}
\item For a topological ring $R$, $R_{\mathrm{disc}}$ and $\underline{R}$ denote the associated discrete and topological condensed rings. For an analytic ring $\mathcal{A} = (A, \mathcal{M})$, $D(\mathcal{A})$ denotes its $\infty$-category of complete modules, with analytic completion $L_{\mathcal{A}}$. For a complete Huber pair $(R, R^+)$, we write $D_{\Box}(R, R^+) = D((R, R^+)^{\Box})$.
\item For $M \in D(R)$, \emph{condensification} is the fully faithful, colimit-preserving, strong symmetric monoidal functor $\operatorname{Cond}_R(M) = \underline{R} \otimes_{R_{\mathrm{disc}}}^{\mathbf{L}} M_{\mathrm{disc}} \in D_{\Box}(R, R^+)$ \cite[Theorem~5.9, Lemma~5.10]{And21}. By \cite[Theorem~5.50]{And21}, when $(R, R^+)$ is strongly noetherian Tate, $\operatorname{Cond}_R(D_{\mathrm{pc}}(R)) \subset D_{\Box}(R, R^+)$ is precisely the subcategory of nuclear, pseudocompact objects (see \cite[Definition~9.9]{CS26} and \cite[A.4--A.5, A.15]{LH26}; we use \emph{pseudocompact} for the bounded-above compact-projective resolution condition in $D_{\Box}(R, R^+)$ to distinguish it from ordinary pseudocoherence in $D_{\mathrm{pc}}(R)$).
\item For an analytic adic space $\mathcal{Z}$, we write $\mathcal{Z}^{\Box}$ for the associated analytic stack gluing $\operatorname{Spa}(R, R^+) \mapsto \operatorname{AnSpec}(R, R^+)^{\Box}$ \cite[A.19]{LH26}, and abbreviate $\mathcal{C}_{\Box}(\mathcal{Z}) := \mathcal{C}_{\Box}(\mathcal{Z}^{\Box})$. An \emph{affinoid representative} of $C \in \mathcal{C}_{\Box}(\mathcal{Z})$ on $V = \operatorname{Spa}(R, R^+) \subset \mathcal{Z}$ is a complex $M \in D_{\mathrm{pc}}(R)$ equipped with an equivalence $\operatorname{Cond}_R(M) \simeq C|_V$.
\item For a diagram of $\infty$-categories $V \mapsto \mathcal{C}_V$ indexed by a poset or category $\mathcal{B}^{\mathrm{op}}$, we write $\operatorname{Cart}_{V \in \mathcal{B}} \mathcal{C}_V := \lim_{V \in \mathcal{B}^{\mathrm{op}}} \mathcal{C}_V$ for the $\infty$-category of cartesian sections.
\item For a divisor $D$ and a complex $K$, we write $K(nD) = K \otimes \mathcal{O}(nD)$. The superscripts $\mathrm{alg}$, $\mathrm{an}$, and $\mathrm{ad}$ distinguish the algebraic realization, the analytic locus, and the Huber analytification.
\end{itemize}

Standard categorical descent facts and technical calculations on discrete integral pairs and bounded charts are collected in Appendix~\ref{app:descent}.

\subsection{Acknowledgements}

This work was initiated during the Summer 2025 Undergraduate Research Fellowship at UC Berkeley. The author thanks the organizers and participants of the program, Zeyu Liu for mentoring the initial stages of this project, and Andrew Cheng, Sug Woo Shin, and Avi Zeff for helpful conversations. AI tools (GPT 6 Pro) were used during the preparation of an earlier draft for brainstorming, proofreading, and consistency checking, in particular, suggesting that separatedness of $X$ could be weakened to affine diagonal and identifying references for Appendix~\ref{app:descent}. This document is written completley by the author, and he takes full responsibility for all mathematical content.

\section{The solid comparison on the base}\label{sec:base}

Throughout this section, let $\lambda\colon \mathcal{X} \to X$ satisfy Hypothesis~($\star$). Because $X$ has affine diagonal, the intersection of any two affine opens of $X$ is affine \cite[Tag~0BDX]{Stacks}, and any morphism from an affine scheme to $X$ is affine \cite[Lemma~29.11.12]{Stacks}. The same holds for every separated $X$-scheme $T$, since $\Delta_T$ factors as the closed immersion $T \to T \times_X T$ followed by a base change of $\Delta_X$.

\subsection{Flatness of affinoid charts and construction of \texorpdfstring{$\alpha_X$}{alpha X}}

Let $\mathcal{B} = \operatorname{RatAff}_X(\mathcal{X})$ be the poset of strongly noetherian affinoid opens $V = \operatorname{Spa}(R, R^+) \subset \mathcal{X}$ whose image under $\lambda$ lies in some affine open $W \subset X$, ordered by rational inclusions. Note that $\mathcal{B}$ forms a basis for $\mathcal{X}$.

\begin{lemma}\label{lem:chart-flat}
Let $W = \operatorname{Spec} A \subset X$ be affine and let $V = \operatorname{Spa}(R, R^+) \subset \lambda^{-1}(W)$ be a strongly noetherian affinoid open. Then $A \to R$ is flat, and $\lambda\colon \mathcal{X} \to X$ is flat on local rings.
\end{lemma}

\begin{proof}
By the equational criterion for flatness, it suffices to show that $I \otimes_A R \to R$ is injective for every finitely generated ideal $I \subset A$. Since $W \hookrightarrow X$ is quasi-compact, $\widetilde{I} \subset \mathcal{O}_W$ extends to a coherent ideal $\mathcal{J} \subset \mathcal{O}_X$ with $\mathcal{J}|_W = \widetilde{I}$ \cite[Lemma~28.23.2]{Stacks}. Exactness of $\lambda^*$ yields a monomorphism $(\lambda^* \mathcal{J})|_V \hookrightarrow \mathcal{O}_V$. Pulling back a finite presentation of $I$ to $V$ and applying the affinoid coherent-sheaf theorem \cite[Theorem~4.2]{Zav25} identifies the induced map on global sections with $I \otimes_A R \to R$, which is therefore injective. For any $x \in V$ with $\mathfrak{p} = \lambda(x)$, the map $R \to \mathcal{O}_{V,x}$ is flat \cite[Lemma~6.7]{Zav25}; composing with $A \to R$ and localizing at $\mathfrak{p}$ shows that $\mathcal{O}_{X,\mathfrak{p}} \to \mathcal{O}_{\mathcal{X},x}$ is flat.
\end{proof}

\begin{construction}\label{const:alpha-X}
For $M \in D_{\mathrm{qc}}(X)$ and $V = \operatorname{Spa}(R, R^+) \subset \lambda^{-1}(W)$ with $W = \operatorname{Spec} A$, write $M_W = \mathbf{R}\Gamma(W, M|_W) \in D(A)$ and set
\[
\alpha_{W,V}(M) := \operatorname{Cond}_R(R \otimes_A^{\mathbf{L}} M_W) \in D_{\Box}(R, R^+).
\]
If $V$ maps into two affine opens $W_1, W_2 \subset X$, their intersection $W_{12} = \operatorname{Spec} A_{12}$ is affine, and the factorizations $A_i \to A_{12} \to R$ identify both local expressions with $\operatorname{Cond}_R(R \otimes_{A_{12}}^{\mathbf{L}} M_{W_{12}})$. For a rational inclusion $V' = \operatorname{Spa}(R', {R'}^{+}) \hookrightarrow V$, compatibility of condensification with rational localization \cite[Lemma~5.10]{And21} yields canonical equivalences
\[
\alpha_{W,V}(M)|_{V'} \simeq \operatorname{Cond}_{R'}(R' \otimes_R^{\mathbf{L}} (R \otimes_A^{\mathbf{L}} M_W)) \simeq \alpha_{W,V'}(M),
\]
coherent under composition by associativity of derived tensor products. By stack descent for $\mathcal{C}_{\Box}$ (Proposition~\ref{prop:stack-descent}), these assemble into a functor
\[
\alpha_X\colon D_{\mathrm{qc}}(X) \longrightarrow \mathcal{C}_{\Box}(\mathcal{X}).
\]
Since scalar extension and condensification are exact, strong symmetric monoidal, and preserve filtered colimits \cite[Theorem~5.9, Lemma~5.10]{And21}---and hence all small colimits---and colimits in $\mathcal{C}_{\Box}(\mathcal{X})$ are computed chartwise, $\alpha_X$ is exact, colimit-preserving, and strong symmetric monoidal.
\end{construction}

\subsection{Compactness and full faithfulness on \texorpdfstring{$D_{\mathrm{qc}}(X)$}{Dqc(X)}}

\begin{lemma}\label{lem:unit-compact}
For every qcqs analytic adic space $\mathcal{Z}$, the tensor unit $\mathcal{O}_{\mathcal{Z}} \in \mathcal{C}_{\Box}(\mathcal{Z})$ is compact; equivalently, $\mathbf{R}\Gamma_{\Box}(\mathcal{Z}, -)$ preserves filtered colimits.
\end{lemma}

\begin{proof}
Choose a finite affinoid cover $(V_i)_{i=1}^r$ of $\mathcal{Z}$. By quasi-separatedness, each nonempty intersection $V_I = \bigcap_{i \in I} V_i$ is quasi-compact and admits a finite cover by rational subdomains of an affinoid containing it, whose further intersections remain rational affinoids. Over any analytic affine $\operatorname{AnSpec}(R, R^+)^{\Box}$, the unit is the compact measure module of a point \cite[Proposition~2.11, Theorem~3.28]{And21}. Applying finite poset descent (Proposition~\ref{prop:finite-descent}) first to the rational covers of each $V_I$ and then to the cover $(V_i)$ shows that $\mathcal{O}_{\mathcal{Z}}$ is compact.
\end{proof}

\begin{lemma}\label{lem:bounded-sections}
For every $K \in D_{\mathrm{coh}}^{b}(X)$, the canonical comparison maps
\[
\mathbf{R}\Gamma(X, K) \xrightarrow{\;\sim\;} \mathbf{R}\Gamma_{\mathrm{ad}}(\mathcal{X}, \lambda^* K) \xleftarrow{\;\sim\;} \mathbf{R}\Gamma_{\Box}(\mathcal{X}, \alpha_X K)
\]
are equivalences.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:chart-flat}, $\lambda^*$ is flat and therefore preserves the canonical truncation triangles $\tau_{\le r-1} K \to \tau_{\le r} K \to \mathcal{H}^r(K)[-r]$. Inducting on the amplitude of $K$ reduces $\mathbf{R}\Gamma(X, K) \xrightarrow{\sim} \mathbf{R}\Gamma_{\mathrm{ad}}(\mathcal{X}, \lambda^* K)$ to the coherent-cohomology isomorphism in Hypothesis~($\star$).

For the second equivalence, let $V = \operatorname{Spa}(R, R^+) \subset \lambda^{-1}(W)$ with $W = \operatorname{Spec} A$, and put $K_R = R \otimes_A^{\mathbf{L}} \mathbf{R}\Gamma(W, K|_W)$. By flatness of $A \to R$, $K_R$ has finitely generated cohomology concentrated in a bounded interval. Full faithfulness of $\operatorname{Cond}_R$ \cite[Theorem~5.9]{And21} gives
\[
\mathbf{R}\Gamma_{\Box}(V, \alpha_X K) \simeq \operatorname{Map}_{D_{\Box}(R, R^+)}(\operatorname{Cond}_R R, \operatorname{Cond}_R K_R) \simeq K_R.
\]
On the ordinary adic side, $\mathbf{R}\Gamma_{\mathrm{ad}}(V, \lambda^* K) \simeq K_R$ by affinoid acyclicity of coherent sheaves \cite[Theorem~4.2]{Zav25} and induction on truncation triangles. Both identifications commute with rational localization via scalar extension. Choosing a finite affinoid cover of $\mathcal{X}$ subordinate to affine opens of $X$ and refining intersections by finitely many rational subdomains, taking finite limits of these local equivalences (via Proposition~\ref{prop:finite-descent} for $\mathbf{R}\Gamma_{\Box}$ and the alternating \v{C}ech complex \cite[Tag~08BZ]{Stacks} for $\mathbf{R}\Gamma_{\mathrm{ad}}$) yields the desired equivalence.
\end{proof}

\begin{theorem}\label{thm:base-ff}
The functor $\alpha_X\colon D_{\mathrm{qc}}(X) \to \mathcal{C}_{\Box}(\mathcal{X})$ is fully faithful. It carries $\operatorname{Perf}(X)$ into compact objects of $\mathcal{C}_{\Box}(\mathcal{X})$, and its essential image is closed under arbitrary small colimits. Moreover, these conclusions---as well as the coherent-cohomology isomorphism of Hypothesis~($\star$)---remain valid if the cohomology assumption in~($\star$) is replaced by the canonical equivalence $\mathbf{R}\Gamma(X, P) \xrightarrow{\sim} \mathbf{R}\Gamma_{\mathrm{ad}}(\mathcal{X}, \lambda^* P)$ for all $P \in \operatorname{Perf}(X)$.
\end{theorem}

\begin{proof}
For $P, Q \in \operatorname{Perf}(X)$, strong monoidality identifies $\alpha_X(P^{\vee})$ with the dual of $\alpha_X P$, so Lemma~\ref{lem:bounded-sections} gives
\[
\operatorname{Map}_{\mathcal{C}_{\Box}(\mathcal{X})}(\alpha_X P, \alpha_X Q) \simeq \mathbf{R}\Gamma_{\Box}(\mathcal{X}, \alpha_X(P^{\vee} \otimes Q)) \simeq \mathbf{R}\Gamma(X, P^{\vee} \otimes Q) \simeq \operatorname{Map}_{D_{\mathrm{qc}}(X)}(P, Q).
\]
For any filtered diagram $(N_j)$ in $\mathcal{C}_{\Box}(\mathcal{X})$, duality and Lemma~\ref{lem:unit-compact} give
\[
\operatorname{Map}(\alpha_X P, \operatorname*{colim}_j N_j) \simeq \mathbf{R}\Gamma_{\Box}(\mathcal{X}, \alpha_X(P^{\vee}) \otimes \operatorname*{colim}_j N_j) \simeq \operatorname*{colim}_j \operatorname{Map}(\alpha_X P, N_j),
\]
so $\alpha_X P$ is compact. Since $D_{\mathrm{qc}}(X) \simeq \operatorname{Ind}(\operatorname{Perf}(X))$ \cite[Tags~09IS, 09M0]{Stacks} and $\alpha_X$ preserves filtered colimits, full faithfulness extends immediately from $\operatorname{Perf}(X)$ to $D_{\mathrm{qc}}(X)$. Closure of the essential image under small colimits follows from full faithfulness and Lemma~\ref{lem:inf-cat}(1).

Finally, if the cohomology comparison is assumed only for perfect complexes, the same calculation applied to $P^{\vee} \otimes Q$ proves full faithfulness on $D_{\mathrm{qc}}(X)$. For any $\mathcal{F} \in \operatorname{Coh}(X)$, we then recover $\mathbf{R}\Gamma(X, \mathcal{F}) \simeq \operatorname{Map}_{\mathcal{C}_{\Box}(\mathcal{X})}(\mathcal{O}_{\mathcal{X}}, \alpha_X \mathcal{F}) \simeq \mathbf{R}\Gamma_{\mathrm{ad}}(\mathcal{X}, \lambda^* \mathcal{F})$ via the local section comparison in Lemma~\ref{lem:bounded-sections}.
\end{proof}

\subsection{Essential surjectivity on pseudocoherent complexes}

For $V \in \mathcal{B} = \operatorname{RatAff}_X(\mathcal{X})$, write $R_V = \Gamma(V, \mathcal{O}_V)$.

\begin{proposition}\label{prop:base-pc-cart}
Restriction to charts induces an equivalence
\[
D_{\mathrm{pc}}^{\Box}(\mathcal{X}) \xrightarrow{\;\sim\;} \operatorname{Cart}_{V \in \mathcal{B}} D_{\mathrm{pc}}(R_V),
\]
with transition functors $M \mapsto R_{V'} \otimes_{R_V}^{\mathbf{L}} M$, independent of the choice of rational basis and bounded-chart presentations.
\end{proposition}

\begin{proof}
On each $V = \operatorname{Spa}(R, R^+) \in \mathcal{B}$, condensification gives an equivalence $\operatorname{Cond}_R\colon D_{\mathrm{pc}}(R) \xrightarrow{\sim} D_{\mathrm{pc}}^{\Box}(V) \subset D_{\Box}(R, R^+)$ \cite[Theorem~5.50]{And21}, \cite[A.15]{LH26}, commuting with rational localization by \cite[Lemma~5.10]{And21}. Since scalar extension preserves bounded-above finite projective resolutions, the transition functors restrict to $D_{\mathrm{pc}}$. Applying Proposition~\ref{prop:stack-descent} glues any cartesian family $(M_V)$ after condensification to $C \in D_{\mathrm{pc}}^{\Box}(\mathcal{X})$; conversely, choosing affinoid representatives and lifting restriction equivalences via full faithfulness of $\operatorname{Cond}_R$ provides an inverse. Independence of choices follows from common rational refinements and \cite[Theorem~5.3]{And21}.
\end{proof}

To algebraize unbounded-below pseudocoherent complexes from their bounded truncations, we record a standard derived-limit calculation over coherent rings.

\begin{lemma}\label{lem:coherent-rlim}
Let $A$ be a coherent ring, $b \in \mathbb{Z}$, and $(K_n)_{n \ge 0}$ an inverse system in $D(A)$ such that $K_n \in D_{\mathrm{coh}}^{b}(A)^{[b-n, b]}$ and the transitions induce equivalences $\tau_{\ge b-n} K_{n+1} \xrightarrow{\sim} K_n$. Then $K := \mathbf{R}\lim_n K_n$ lies in $D_{\mathrm{pc}}(A)$ with $\tau_{\ge b-n} K \xrightarrow{\sim} K_n$. Moreover, for any ring homomorphism $A \to A'$, the canonical map
\[
A' \otimes_A^{\mathbf{L}} K \xrightarrow{\;\sim\;} \mathbf{R}\lim_n (A' \otimes_A^{\mathbf{L}} K_n)
\]
is an equivalence.
\end{lemma}

\begin{proof}
For each $j \in \mathbb{Z}$, the inverse system $(H^j(K_n))_n$ stabilizes once $b - n \le j$. Hence $\lim_n^1 H^{j-1}(K_n) = 0$ and the Milnor exact sequence \cite[Tag~08U5]{Stacks} yields $H^j(K) \simeq H^j(K_n)$ for $n \gg 0$. Thus $K$ has finitely presented cohomology concentrated in degrees $\le b$, so $K \in D_{\mathrm{pc}}(A)$ as $A$ is coherent \cite[Tag~0EWZ]{Stacks}, and $\tau_{\ge b-n} K \xrightarrow{\sim} K_n$. Putting $F_n = \operatorname{fib}(K \to K_n) \in D^{\le b-n-1}(A)$, derived scalar extension along $A \to A'$ preserves upper cohomological bounds, so $A' \otimes_A^{\mathbf{L}} F_n \in D^{\le b-n-1}(A')$. Consequently, $H^j(A' \otimes_A^{\mathbf{L}} K) \to H^j(A' \otimes_A^{\mathbf{L}} K_n)$ is an isomorphism for $b - n \le j$, the base-changed cohomology systems stabilize, and Milnor's sequence identifies $A' \otimes_A^{\mathbf{L}} K$ with $\mathbf{R}\lim_n (A' \otimes_A^{\mathbf{L}} K_n)$.
\end{proof}

\begin{proposition}\label{prop:base-pc-equiv}
The ordinary affinoid $t$-structures descend to $D_{\mathrm{pc}}^{\Box}(\mathcal{X})$, and $\alpha_X$ restricts to a $t$-exact equivalence
\[
\alpha_X\colon D_{\mathrm{pc}}(X) \xrightarrow{\;\sim\;} D_{\mathrm{pc}}^{\Box}(\mathcal{X}).
\]
\end{proposition}

\begin{proof}
Rational localizations between strongly noetherian Tate rings are flat \cite[Lemma~2.2.6]{KL19}, so scalar extension preserves cohomological bounds and truncation triangles. By Proposition~\ref{prop:base-pc-cart}, the ordinary $t$-structures on $D_{\mathrm{pc}}(R_V)$ glue to a $t$-structure on $D_{\mathrm{pc}}^{\Box}(\mathcal{X})$ whose heart identifies with $\operatorname{Coh}(\mathcal{X})$ via \cite[Theorem~4.2]{Zav25}. By Lemma~\ref{lem:chart-flat}, $\alpha_X$ is $t$-exact on $D_{\mathrm{pc}}(X)$, fully faithful by Theorem~\ref{thm:base-ff}, and induces the equivalence $\lambda^*\colon \operatorname{Coh}(X) \xrightarrow{\sim} \operatorname{Coh}(\mathcal{X})$ on hearts.

For a bounded object $C \in D_{\mathrm{pc}}^{\Box}(\mathcal{X})^{[a,b]}$, induction on $r \in [a,b]$ using the truncation triangles $\tau_{\le r-1} C \to \tau_{\le r} C \to \mathcal{H}^r(C)[-r]$---lifting the connecting morphisms by full faithfulness of $\alpha_X$---produces $M \in D_{\mathrm{coh}}^{b}(X)^{[a,b]}$ with $\alpha_X(M) \simeq C$.

For an arbitrary $C \in D_{\mathrm{pc}}^{\Box}(\mathcal{X})$, quasi-compactness of $\mathcal{X}$ gives a global upper bound $b$ on its cohomology. Set $C_n = \tau_{\ge b-n} C$. By the bounded case and Lemma~\ref{lem:inf-cat}(1), the tower $(C_n)$ lifts to a tower $(M_n)$ in $D_{\mathrm{coh}}^{b}(X)$ with $M_n \in D^{[b-n, b]}$ and $\tau_{\ge b-n} M_{n+1} \xrightarrow{\sim} M_n$. For each affine open $W = \operatorname{Spec} A \subset X$, set $M_W := \mathbf{R}\lim_n \mathbf{R}\Gamma(W, M_n|_W) \in D_{\mathrm{pc}}(A)$. By Lemma~\ref{lem:coherent-rlim}, these complexes satisfy Zariski descent and glue to $M \in D_{\mathrm{pc}}(X)$.

On any chart $V = \operatorname{Spa}(R, R^+) \subset \lambda^{-1}(W)$ with affinoid representative $P_V \in D_{\mathrm{pc}}(R)$ of $C|_V$, full faithfulness of $\operatorname{Cond}_R$ gives an equivalence of towers $R \otimes_A^{\mathbf{L}} \mathbf{R}\Gamma(W, M_n|_W) \simeq \tau_{\ge b-n} P_V$. Lemma~\ref{lem:coherent-rlim} then gives
\[
R \otimes_A^{\mathbf{L}} M_W \simeq \mathbf{R}\lim_n (R \otimes_A^{\mathbf{L}} \mathbf{R}\Gamma(W, M_n|_W)) \simeq \mathbf{R}\lim_n \tau_{\ge b-n} P_V \simeq P_V,
\]
compatibly with rational restriction. Condensifying and gluing gives $\alpha_X(M) \simeq C$.
\end{proof}

\subsection{An fpqc cover of the base}

\begin{lemma}\label{lem:base-fpqc}
There exists a finite affinoid cover $\mathcal{X} = \bigcup_{i=1}^r V_i$ with $V_i = \operatorname{Spa}(R_i, R_i^+) \subset \lambda^{-1}(W_i)$ for affine opens $W_i \subset X$ such that the induced morphism
\[
\coprod_{i=1}^r \operatorname{Spec} R_i \longrightarrow X
\]
is fpqc.
\end{lemma}

\begin{proof}
Cover $X$ by finitely many affine opens, refine their preimages in $\mathcal{X}$ by strongly noetherian affinoids, and pass to a finite subcover $(V_i)_{i=1}^r$ with $V_i = \operatorname{Spa}(R_i, R_i^+) \subset \lambda^{-1}(W_i)$, $W_i = \operatorname{Spec} A_i$. By Lemma~\ref{lem:chart-flat}, each morphism $\operatorname{Spec} R_i \to X$ is flat (and affine, since $W_i \hookrightarrow X$ is affine). It remains to verify surjectivity. For any closed point $x \in X$, the skyscraper sheaf $\kappa(x) \in \operatorname{Coh}(X)$ is nonzero; by coherent GAGA, $\lambda^* \kappa(x) \ne 0$, so its restriction to some $V_i$ is nonzero. Thus $x \in W_i$ and $R_i \otimes_{A_i} \kappa(x) \ne 0$, providing a point of $\operatorname{Spec} R_i$ over $x$. For an arbitrary point $y \in X$, pick a closed specialization $x \in \overline{\{y\}}$ and lift $x$ to $\operatorname{Spec} R_i$; since $y \in W_i$ and $A_i \to R_i$ is flat, going-down yields a prime of $R_i$ over $y$.
\end{proof}

\section{Relative realizations and full faithfulness}\label{sec:rel-ff}

Let $T \to X$ be separated and finitely presented. We construct the relative realizations $T_{\mathcal{X}}^{\mathrm{alg}}$, $T_{\mathcal{X}}^{\mathrm{an}}$, and $T_{\mathcal{X}}^{\mathrm{ad}}$ by gluing over $\mathcal{B} = \operatorname{RatAff}_X(\mathcal{X})$ and establish full faithfulness of the relative comparison functor $\alpha_T$.

\subsection{Relative algebraic and analytic realizations}

For $V = \operatorname{Spa}(R, R^+) \in \mathcal{B}$, put $T_R = T \times_X \operatorname{Spec} R$ (which is independent of the choice of affine open $W \subset X$ containing $\lambda(V)$ since $X$ has affine diagonal). Using \cite[Theorem~A.13]{LH26}, define over $V^{\Box} = \operatorname{AnSpec}(R, R^+)^{\Box}$:
\[
(T_{\mathcal{X}}^{\mathrm{alg}})|_V := (T_R)^{\mathrm{alg}} \times_{(\operatorname{Spec} R)^{\mathrm{alg}}} V^{\Box}, \qquad (T_{\mathcal{X}}^{\mathrm{an}})|_V := (T_R)^{\mathrm{an}}.
\]

\begin{lemma}\label{lem:rat-bc}
Let $u\colon V' = \operatorname{Spa}(R', {R'}^{+}) \hookrightarrow V = \operatorname{Spa}(R, R^+)$ be a rational localization in $\mathcal{B}$. There are canonical equivalences
\[
u^*\!\left((T_R)^{\mathrm{alg}} \times_{(\operatorname{Spec} R)^{\mathrm{alg}}} V^{\Box}\right) \simeq (T_{R'})^{\mathrm{alg}} \times_{(\operatorname{Spec} R')^{\mathrm{alg}}} {V'}^{\Box}, \qquad u^*(T_R)^{\mathrm{an}} \simeq (T_{R'})^{\mathrm{an}},
\]
natural in $T$, compatible with Zariski restriction, and coherent under composition of rational localizations.
\end{lemma}

\begin{proof}
Since $R \to R'$ is flat, the affine case $T_R = \operatorname{Spec} B$ follows directly from Lemma~\ref{lem:bounded-bc}(1),(3). In general, choose a finite affine cover $(T_a)$ of $T_R$; separatedness ensures all multiple intersections are affine. By \cite[Theorem~A.13]{LH26}, both $(T_R)^{\mathrm{alg}}$ and $(T_R)^{\mathrm{an}}$ are the geometric realizations of the \v{C}ech nerves of $(T_a)^{\mathrm{alg}}$ and $(T_a)^{\mathrm{an}}$. Since base change commutes with colimits, the affine equivalences assemble into the desired equivalences, independently of the cover by common refinement.
\end{proof}

\begin{proposition}\label{prop:rel-realizations}
For every separated finitely presented $X$-scheme $T$, the local realizations glue functorially to analytic stacks $T_{\mathcal{X}}^{\mathrm{alg}}$ and $T_{\mathcal{X}}^{\mathrm{an}}$ over $\mathcal{X}^{\Box}$, equipped with a canonical morphism
\[
j_T\colon T_{\mathcal{X}}^{\mathrm{an}} \longrightarrow T_{\mathcal{X}}^{\mathrm{alg}}
\]
that is an equivalence whenever $T/X$ is proper. Both constructions commute with rational base change on $\mathcal{X}$ and Zariski gluing on $T$. For an open immersion $T \hookrightarrow X$, we have $T_{\mathcal{X}}^{\mathrm{an}} \simeq \lambda^{-1}(T)^{\Box}$.
\end{proposition}

\begin{proof}
Lemma~\ref{lem:rat-bc} provides coherent descent data over a rational-affinoid cover of $\mathcal{X}$, gluing to $T_{\mathcal{X}}^{\mathrm{alg}}$ and $T_{\mathcal{X}}^{\mathrm{an}}$ compatibly with Zariski presentations on $T$. The natural bounded-chart maps $(T_R)^{\mathrm{an}} \to (T_R)^{\mathrm{alg}}$ \cite[A.11--A.13]{LH26} commute with rational localization by Lemma~\ref{lem:bounded-bc} and therefore glue to $j_T$. When $T/X$ is proper, each $T_R/R$ is proper, so $j_T$ is an equivalence chartwise \cite[Theorem~A.13]{LH26} and hence globally. The statement for open immersions holds directly on charts.
\end{proof}

We next verify that the pseudocoherent subcategory $D_{\mathrm{pc}}^{\Box}(T_{\mathcal{X}}^{\mathrm{an}})$---defined chartwise via nuclearity and pseudocompactness on bounded charts \cite[A.15]{LH26}---descends over $\mathcal{B}$.

\begin{proposition}\label{prop:rel-pc-cart}
For every separated finitely presented $X$-scheme $T$, restriction induces an equivalence
\[
D_{\mathrm{pc}}^{\Box}(T_{\mathcal{X}}^{\mathrm{an}}) \xrightarrow{\;\sim\;} \operatorname{Cart}_{V \in \mathcal{B}} D_{\mathrm{pc}}^{\Box}((T_R)^{\mathrm{an}}),
\]
independent of the choice of rational basis and bounded-chart presentations. When $T/X$ is proper, the same holds with $T_{\mathcal{X}}^{\mathrm{alg}}$ in place of $T_{\mathcal{X}}^{\mathrm{an}}$.
\end{proposition}

\begin{proof}
It suffices to verify that rational pullback $u_T^*\colon \mathcal{C}_{\Box}((T_R)^{\mathrm{an}}) \to \mathcal{C}_{\Box}((T_{R'})^{\mathrm{an}})$ along $V' \hookrightarrow V$ preserves $D_{\mathrm{pc}}^{\Box}$, since $\mathcal{C}_{\Box}(T_{\mathcal{X}}^{\mathrm{an}}) \simeq \operatorname{Cart}_{V \in \mathcal{B}} \mathcal{C}_{\Box}((T_R)^{\mathrm{an}})$ by Proposition~\ref{prop:stack-descent} and the defining conditions are local.

For any morphism of analytic rings $\mathcal{A} \to \mathcal{A}'$, let $F\colon D(\mathcal{A}) \rightleftarrows D(\mathcal{A}')\colon G$ be scalar extension and restriction of scalars. Since $G$ preserves arbitrary direct sums and lower cohomological bounds \cite[Propositions~12.4, 12.6]{Sch26a}, adjunction immediately shows that $F$ preserves pseudocompactness \cite[A.5]{LH26} as well as compact objects. Moreover, the canonical map $F(P^{\vee}) \to F(P)^{\vee}$ carries trace-class maps to trace-class maps, so the colimit-preserving functor $F$ preserves basic nuclear objects and hence all nuclear objects \cite[A.4]{LH26}.

Over a finite affine cover of $T_R$, Lemma~\ref{lem:bounded-bc}(2) gives base-change maps between the universal bounded charts, so $F$ preserves pseudocompactness on defining charts. For nuclearity, the defining charts carry the analytic structure $\mathcal{Q}_R$ induced from $(R, R^+)^{\Box}$ on $R\langle T_1, \dots, T_m \rangle$ \cite[A.10, A.15]{LH26}; the natural map $R\langle T_1, \dots, T_m \rangle \to R'\langle T_1, \dots, T_m \rangle$ is a map of analytic rings because completeness over $(R', {R'}^{+})^{\Box}$ implies completeness over $(R, R^+)^{\Box}$ \cite[Proposition~12.8]{Sch26a}, so base change induces maps of the defining chart pushouts and preserves nuclearity as well. By descent of nuclearity and pseudocompactness along bounded and Zariski covers \cite[A.15]{LH26}, $u_T^*$ preserves $D_{\mathrm{pc}}^{\Box}$. Gluing via Proposition~\ref{prop:stack-descent} yields the equivalence; the proper case follows from Proposition~\ref{prop:rel-realizations}.
\end{proof}

\subsection{Relative Huber analytification and flatness}

\begin{proposition}\label{prop:huber-rel}
Let $T$ be an $X$-scheme locally of finite type. The relative Huber analytifications $(T_R)^{\mathrm{ad}/V}$ for $V = \operatorname{Spa}(R, R^+) \in \mathcal{B}$ glue canonically to a locally strongly noetherian analytic adic space $T_{\mathcal{X}}^{\mathrm{ad}} \to \mathcal{X}$ together with a flat morphism of locally ringed spaces $c_T\colon T_{\mathcal{X}}^{\mathrm{ad}} \to T$. The construction commutes with rational base change on $\mathcal{X}$ and Zariski gluing on $T$, and preserves properness over the base.
\end{proposition}

\begin{proof}
For each $V = \operatorname{Spa}(R, R^+) \in \mathcal{B}$, $(T_R)^{\mathrm{ad}/V}$ exists by \cite[Proposition~3.8]{Hub94}. For a rational inclusion $V' \hookrightarrow V$, the universal property of relative analytification yields a canonical isomorphism $(T_R)^{\mathrm{ad}/V} \times_V V' \xrightarrow{\sim} (T_{R'})^{\mathrm{ad}/V'}$ satisfying the cocycle condition on triple overlaps. Gluing over a cover in $\mathcal{B}$ produces $T_{\mathcal{X}}^{\mathrm{ad}} \to \mathcal{X}$ and $c_T\colon T_{\mathcal{X}}^{\mathrm{ad}} \to T$, locally of finite type over $\mathcal{X}$ and hence locally strongly noetherian. If $T/X$ is proper, each $(T_R)^{\mathrm{ad}/V} \to V$ is proper \cite[Remark~6.3]{Zav25}, whence $T_{\mathcal{X}}^{\mathrm{ad}} \to \mathcal{X}$ is proper.

For flatness of $c_T$, let $z \in T_{\mathcal{X}}^{\mathrm{ad}}$ with $t = c_T(z)$. Choosing an affine $W = \operatorname{Spec} A \subset X$ containing the image of $t$, a chart $V = \operatorname{Spa}(R, R^+) \subset \lambda^{-1}(W)$ containing the image of $z$, and an affine neighborhood $U \subset T \times_X W$ of $t$, the morphism factors locally as $U_R^{\mathrm{ad}/V} \to U_R \to U$. The second arrow is a base change of the flat map $A \to R$ (Lemma~\ref{lem:chart-flat}), and the first is flat on local rings by \cite[Lemma~6.7]{Zav25}.
\end{proof}

\subsection{Module description and relative full faithfulness}

Let $q\colon U \to X$ be affine and finitely presented, and put $\mathcal{A} = q_* \mathcal{O}_U \in \operatorname{CAlg}(D_{\mathrm{qc}}(X))$.

\begin{lemma}\label{lem:affine-mod}
There is a canonical symmetric monoidal equivalence, compatible with rational restriction,
\[
\mathcal{C}_{\Box}(U_{\mathcal{X}}^{\mathrm{alg}}) \simeq \operatorname{Mod}_{\alpha_X \mathcal{A}}(\mathcal{C}_{\Box}(\mathcal{X})),
\]
identifying $\mathbf{R}q_*^{\mathrm{alg}}$ with the forgetful functor and $\alpha_U$ with the functor on module categories induced by $\alpha_X$.
\end{lemma}

\begin{proof}
Let $V = \operatorname{Spa}(R, R^+) \subset \lambda^{-1}(W)$ with $W = \operatorname{Spec} A$, and write $U_W = \operatorname{Spec} B_0$ and $U_R = \operatorname{Spec} B$, where $B = B_0 \otimes_A R \simeq B_0 \otimes_A^{\mathbf{L}} R$ by Lemma~\ref{lem:chart-flat}. By Lemma~\ref{lem:tate-affine-mod}, there is a canonical symmetric monoidal equivalence
\[
\mathcal{C}_{\Box}(U_R^{\mathrm{alg}}) \simeq \operatorname{Mod}_{\operatorname{Cond}_R(B)}(D_{\Box}(R, R^+))
\]
identifying $\mathbf{R}(q_R)_*^{\mathrm{alg}}$ with the forgetful functor. Since $(\alpha_X \mathcal{A})|_V = \operatorname{Cond}_R(R \otimes_A^{\mathbf{L}} B_0) \simeq \operatorname{Cond}_R(B)$, these local equivalences commute with rational base change via Lemma~\ref{lem:tor-indep-disc} and glue by Proposition~\ref{prop:stack-descent} to the global equivalence. The identification of $\mathbf{R}q_*^{\mathrm{alg}}$ and $\alpha_U$ follows immediately from descent of adjunctions.
\end{proof}

\begin{proposition}\label{prop:rel-ff}
Let $T$ be a separated finitely presented $X$-scheme.
\begin{enumerate}[label=(\arabic*)]
\item Scalar extension defines a fully faithful, colimit-preserving, strong symmetric monoidal functor
\[
\alpha_T\colon D_{\mathrm{qc}}(T) \longrightarrow \mathcal{C}_{\Box}(T_{\mathcal{X}}^{\mathrm{alg}}),
\]
compatible with pullbacks along morphisms of separated finitely presented $X$-schemes.
\item The composite $\alpha_T^{\mathrm{an}} := j_T^* \alpha_T$ restricts to a functor
\[
\alpha_T^{\mathrm{an}}\colon D_{\mathrm{pc}}(T) \longrightarrow D_{\mathrm{pc}}^{\Box}(T_{\mathcal{X}}^{\mathrm{an}}).
\]
When $T/X$ is proper, $j_T$ is an equivalence and $\alpha_T^{\mathrm{an}}$ identifies with the restriction of $\alpha_T$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) When $q\colon T \to X$ is affine, Lemma~\ref{lem:affine-mod} identifies $\alpha_T$ with the functor $\operatorname{Mod}_{\mathcal{A}}(D_{\mathrm{qc}}(X)) \to \operatorname{Mod}_{\alpha_X \mathcal{A}}(\mathcal{C}_{\Box}(\mathcal{X}))$ induced by $\alpha_X$. Full faithfulness follows from Theorem~\ref{thm:base-ff} and Lemma~\ref{lem:inf-cat}(2); colimit preservation and strong symmetric monoidality are inherited from $\alpha_X$.

For general $T$, choose a finite affine cover $(U_i)$. Since $T$ has affine diagonal, every nonempty intersection $U_{i_0 \cdots i_n}$ is affine and hence affine over $X$. By Zariski descent for $D_{\mathrm{qc}}$ and Proposition~\ref{prop:stack-descent} applied to the \v{C}ech presentation of $T_{\mathcal{X}}^{\mathrm{alg}}$ \cite[Theorem~A.13]{LH26},
\[
D_{\mathrm{qc}}(T) \simeq \lim_{[n] \in \Delta} \prod D_{\mathrm{qc}}(U_{i_0 \cdots i_n}), \qquad \mathcal{C}_{\Box}(T_{\mathcal{X}}^{\mathrm{alg}}) \simeq \lim_{[n] \in \Delta} \prod \mathcal{C}_{\Box}((U_{i_0 \cdots i_n})_{\mathcal{X}}^{\mathrm{alg}}).
\]
The affine functors form a morphism of these cosimplicial diagrams by associativity of scalar extension. Passing to limits via Lemma~\ref{lem:inf-cat}(1) gives $\alpha_T$ with full faithfulness, colimit preservation, and strong monoidality. Pullback compatibility follows by choosing affine covers subordinate to a given morphism $T' \to T$.

(2) Let $M \in D_{\mathrm{pc}}(T)$. Checking locally on a chart $V = \operatorname{Spa}(R, R^+) \in \mathcal{B}$ and an affine open $\operatorname{Spec} B \subset T_R$, we may represent the pullback of $M$ by a bounded-above complex of finite free $B$-modules. On each defining bounded chart, scalar extension and analytic completion replace finite free modules by finite direct sums of the tensor unit with the same differentials, yielding objects that are nuclear and pseudocompact \cite[Proposition~5.33, Theorem~5.50]{And21}, \cite[A.15]{LH26}. Descent along bounded and Zariski covers gives $j_T^* \alpha_T(M) \in D_{\mathrm{pc}}^{\Box}(T_{\mathcal{X}}^{\mathrm{an}})$.
\end{proof}

\section{Proper direct images, localization, and Huber comparison}\label{sec:loc-huber}

We assemble the three analytic inputs required for the bootstrapping theorem: preservation of pseudocoherence and colimits under proper pushforward, algebraic localization at a boundary divisor, and identification of the analytic locus with Huber's relative analytification.

\subsection{Proper direct images of solid complexes}

\begin{theorem}\label{thm:affinoid-proper}
Let $(R, R^+)$ be a strongly noetherian complete Tate Huber pair and let $\pi\colon S \to \operatorname{Spec} R$ be proper and finitely presented. Then:
\begin{enumerate}[label=(\arabic*)]
\item For every $K \in D_{\mathrm{pc}}^{\Box}(S^{\mathrm{an}})$, there exists $M \in D_{\mathrm{pc}}(R)$---unique up to contractible choice together with the equivalence---such that $\mathbf{R}\pi_*^{\mathrm{an}} K \simeq \operatorname{Cond}_R(M)$.
\item The functor $\mathbf{R}\pi_*^{\mathrm{an}}\colon \mathcal{C}_{\Box}(S^{\mathrm{an}}) \to D_{\Box}(R, R^+)$ preserves arbitrary small colimits.
\end{enumerate}
\end{theorem}

\begin{proof}
We verify the hypotheses needed to invoke \cite[Proposition~A.16 and Corollary~A.17]{LH26}. For any finite presentation $B = P/I$ with $P = R[T_1, \dots, T_m]$, strong noetherianity implies $P$ is noetherian, so $B$ admits a bounded-above resolution by finite free $P$-modules; hence $B \in D_{\mathrm{pc}}(P)$ \cite[Tag~064T]{Stacks}. Set $D = R\langle T_1, \dots, T_m \rangle$. For any finitely generated ideal $J \subset P$, flatness of relative analytification on local rings \cite[Lemma~6.7]{Zav25} and the affinoid coherent-sheaf theorem \cite[Theorem~4.2]{Zav25} show that $J \otimes_P D \to D$ is injective, so $P \to D$ is flat \cite[Tag~00HD]{Stacks}. Hence $D \otimes_P^{\mathbf{L}} B \simeq (D/ID)[0]$, and tensoring the free $P$-resolution shows that $D/ID \in D_{\mathrm{pc}}(D)$ has nuclear and pseudocompact condensification \cite[Theorem~5.9, Lemma~5.23, Theorem~5.50]{And21}. The same holds on any bounded polydisc and after rational localization.

By \cite[Proposition~A.16]{LH26}, exceptional pullback $\pi^!$ is given on polynomial charts by ordinary pullback shifted by $[m]$ and on quotient charts by internal derived Hom from $(D/ID)[0]$. Consequently, for any family $(M_a)$ in $D_{\Box}(R, R^+)$ with a common lower cohomological bound, the family $(\pi^! M_a)$ admits a common lower bound on defining charts and satisfies $\bigoplus_a \pi^! M_a \xrightarrow{\sim} \pi^!(\bigoplus_a M_a)$ (as only finitely many terms of the finite-free resolution contribute in any total degree).

Since $S/R$ is proper, $S^{\mathrm{an}} \simeq S^{\mathrm{alg}}$ admits a finite cover by induced bounded charts whose chart algebras are nuclear over $(R, R^+)^{\Box}$. By the proof of \cite[Corollary~A.17]{LH26} (using \cite[Theorem~8.6]{CS26}), $\mathbf{R}\pi_*^{\mathrm{an}} K$ is nuclear and $\mathbf{R}\pi_*^{\mathrm{an}} \simeq \mathbf{R}\pi_!^{\mathrm{an}}$ on all of $\mathcal{C}_{\Box}(S^{\mathrm{an}})$, providing a left adjunction $\mathbf{R}\pi_*^{\mathrm{an}} \dashv \pi^!$. In particular, $\mathbf{R}\pi_*^{\mathrm{an}}$ preserves all small colimits, proving~(2). Moreover, for any family $(M_a)$ with a common lower bound,
\[
\operatorname{Map}\!\left(\mathbf{R}\pi_*^{\mathrm{an}} K, \bigoplus_a M_a\right) \simeq \operatorname{Map}\!\left(K, \pi^! \bigoplus_a M_a\right) \simeq \operatorname{Map}\!\left(K, \bigoplus_a \pi^! M_a\right) \simeq \bigoplus_a \operatorname{Map}(\mathbf{R}\pi_*^{\mathrm{an}} K, M_a),
\]
using pseudocompactness of $K$ \cite[Definition~9.9]{CS26}. Thus $\mathbf{R}\pi_*^{\mathrm{an}} K$ is both nuclear and pseudocompact, hence lies in $\operatorname{Cond}_R(D_{\mathrm{pc}}(R))$ by \cite[Theorem~5.50]{And21}; uniqueness up to contractible choice follows from full faithfulness of $\operatorname{Cond}_R$.
\end{proof}

To globalize Theorem~\ref{thm:affinoid-proper} over $\mathcal{X}$, we use open base change via extension by zero.

\begin{lemma}\label{lem:open-bc}
Let
\[
\begin{array}{ccc}
\mathcal{Z}' & \xrightarrow{\;i'\;} & \mathcal{Z} \\
g'\Big\downarrow\phantom{g'} & & \phantom{g}\Big\downarrow g \\
\mathcal{V} & \xrightarrow{\;i\;} & \mathcal{S}
\end{array}
\]
be a cartesian square of analytic stacks. Suppose there exist left adjoints $i_! \dashv i^*$ and $i'_! \dashv (i')^*$ such that the base-change morphism $i'_! (g')^* \to g^* i_!$ is an equivalence. Then the canonical map $i^* \mathbf{R}g_* \to Rg'_* (i')^*$ is an equivalence on $\mathcal{C}_{\Box}(\mathcal{Z})$.
\end{lemma}

\begin{proof}
For $A \in \mathcal{C}_{\Box}(\mathcal{Z})$ and $B \in \mathcal{C}_{\Box}(\mathcal{V})$, the adjunctions and hypothesis yield a natural chain of equivalences
\[
\operatorname{Map}_{\mathcal{V}}(B, i^* \mathbf{R}g_* A) \simeq \operatorname{Map}_{\mathcal{Z}}(g^* i_! B, A) \simeq \operatorname{Map}_{\mathcal{Z}}(i'_! (g')^* B, A) \simeq \operatorname{Map}_{\mathcal{V}}(B, Rg'_* (i')^* A),
\]
which identifies with the canonical base-change map by tracking units and counits.
\end{proof}

\begin{proposition}\label{prop:global-proper}
For every proper finitely presented morphism $g\colon Z \to X$, the functor
\[
\mathbf{R}g_*^{\mathrm{an}}\colon \mathcal{C}_{\Box}(Z_{\mathcal{X}}^{\mathrm{an}}) \longrightarrow \mathcal{C}_{\Box}(\mathcal{X})
\]
preserves arbitrary small colimits and maps $D_{\mathrm{pc}}^{\Box}(Z_{\mathcal{X}}^{\mathrm{an}})$ into $D_{\mathrm{pc}}^{\Box}(\mathcal{X})$.
\end{proposition}

\begin{proof}
Every rational-affinoid inclusion $V = \operatorname{Spa}(R, R^+) \hookrightarrow \mathcal{X}$ lies in the class of quasi-compact open immersions admitting extension by zero with pullback base change \cite[Proposition~2.3.2]{RC24}, \cite[Proposition~5.16, Theorem~5.19]{Sch26b}. Lemma~\ref{lem:open-bc} therefore gives $(\mathbf{R}g_*^{\mathrm{an}} K)|_V \simeq \mathbf{R}(g_R)_*^{\mathrm{an}}(K|_{Z_R^{\mathrm{an}}})$ for $Z_R = Z \times_X \operatorname{Spec} R$. Since both assertions are local on a rational-affinoid cover of $\mathcal{X}$ and restriction preserves colimits, they follow immediately from Theorem~\ref{thm:affinoid-proper}.
\end{proof}

\subsection{Algebraic localization and boundary modifications}

\begin{lemma}\label{lem:alg-loc}
Let $Z$ be a separated finitely presented scheme either over $X$ (assuming Hypothesis~($\star$)) or over $\operatorname{Spec} R$ for a complete Tate Huber pair $(R, R^+)$. Let $s\colon \mathcal{O}_Z \to \mathcal{L}$ be a section of a line bundle with nonvanishing open $j\colon U = Z_s \hookrightarrow Z$. Then $j^{\mathrm{alg},*}$ admits a right adjoint $\mathbf{R}j_*^{\mathrm{alg}}$, and there is a natural equivalence
\[
\mathbf{R}j_*^{\mathrm{alg}} j^{\mathrm{alg},*} K \simeq \operatorname*{colim}_{n \ge 0} (K \otimes \mathcal{L}^{\otimes n})
\]
for all $K \in \mathcal{C}_{\Box}(Z^{\mathrm{alg}})$, with transition maps induced by $s$. When $s$ is the canonical section of an effective Cartier divisor $D \subset Z$, the terms are $K(nD)$.
\end{lemma}

\begin{proof}
Choose a finite affine cover of $Z$ (subordinate to affine opens of $X$ in the global case) trivializing $\mathcal{L}$. On any intersection $\operatorname{Spec} A$, write $s = t e$ for a basis $e$ of $\mathcal{L}$, so $U \cap \operatorname{Spec} A = \operatorname{Spec} A[t^{-1}]$. By Lemma~\ref{lem:affine-mod} (over $X$) or Lemma~\ref{lem:tate-affine-mod} (over $R$), restriction along $j$ is scalar extension along $A \to A[t^{-1}]$, whose right adjoint is restriction of scalars. For any further affine intersection $\operatorname{Spec} A' \subset \operatorname{Spec} A$, flatness of localization gives $A'[t^{-1}] \simeq A' \otimes_A^{\mathbf{L}} A[t^{-1}]$, so restriction of scalars satisfies derived base change:
\[
A' \otimes_A^{\mathbf{L}} \operatorname{Res}_{A[t^{-1}]/A}(M) \simeq \operatorname{Res}_{A'[t^{-1}]/A'}(A'[t^{-1}] \otimes_{A[t^{-1}]}^{\mathbf{L}} M).
\]
By Lemma~\ref{lem:inf-cat}(3) applied to the Zariski descent presentation of $\mathcal{C}_{\Box}(Z^{\mathrm{alg}})$, these local right adjoints glue to $\mathbf{R}j_*^{\mathrm{alg}}$.

On $\operatorname{Spec} A$, the exact filtered colimit $A[t^{-1}] \simeq \operatorname*{colim}(A \xrightarrow{t} A \xrightarrow{t} \cdots)$ yields
\[
\mathbf{R}j_*^{\mathrm{alg}} j^{\mathrm{alg},*} K \simeq K \otimes_A^{\mathbf{L}} A[t^{-1}] \simeq \operatorname*{colim}_{n \ge 0} (K \xrightarrow{t} K \xrightarrow{t} \cdots),
\]
which in the chosen basis $e^{\otimes n}$ is $\operatorname*{colim}_{n \ge 0} (K \otimes \mathcal{L}^{\otimes n})$. Replacing $e$ by $u e$ ($u \in A^{\times}$) multiplies $t$ by $u^{-1}$ and $e^{\otimes n}$ by $u^n$, compatibly identifying the diagrams on overlaps; hence the local formulas glue. For an effective Cartier divisor with $\mathcal{O}_Z(-D) = (t)$, the local basis $t^{-1}$ of $\mathcal{O}_Z(D)$ expresses the canonical section as $1 = t \cdot t^{-1}$, giving the final claim.
\end{proof}

\begin{lemma}\label{lem:blowup}
Let $S$ be a qcqs scheme and $U \subset S$ a quasi-compact open subscheme. There exist a projective finitely presented morphism $p\colon \tilde{S} \to S$ which is an isomorphism over $U$, a line bundle $\mathcal{L}$ on $\tilde{S}$, and a section $s\colon \mathcal{O}_{\tilde{S}} \to \mathcal{L}$ whose nonvanishing locus is $p^{-1}(U) \simeq U$. If $S$ is noetherian, $p$ may be chosen as the blowup of a coherent ideal cutting out $S \setminus U$, with $\mathcal{L} = \mathcal{O}_{\tilde{S}}(D)$ for the resulting effective Cartier boundary divisor $D$.
\end{lemma}

\begin{proof}
If $S$ is noetherian, let $\mathcal{J} \subset \mathcal{O}_S$ be a coherent ideal with $V(\mathcal{J}) = S \setminus U$. The blowup $p\colon \tilde{S} = \operatorname{Proj}_S(\bigoplus_{n \ge 0} \mathcal{J}^n) \to S$ is projective, finitely presented, an isomorphism over $U$, and satisfies $\mathcal{J}\mathcal{O}_{\tilde{S}} = \mathcal{O}_{\tilde{S}}(-D)$ for an effective Cartier divisor $D$ with complement $U$ \cite[Lemma~31.33.4]{Stacks}. For general qcqs $S$, pick a finite-type quasi-coherent ideal $\mathcal{J}$ cutting out $S \setminus U$ \cite[Tag~01PH]{Stacks}, write $S$ as a cofiltered limit of noetherian schemes with affine transitions \cite[Tag~0EVA]{Stacks}, descend $V(\mathcal{J})$ to some stage $S_0$, and pull back the blowup, line bundle $\mathcal{O}(D_0)$, and canonical section from $S_0$ to $S$.
\end{proof}

\subsection{Comparison with Huber analytification and affinoid GAGA}

\begin{lemma}\label{lem:box-cech}
Let $\mathcal{Z}$ be a quasi-separated analytic adic space and $(\mathcal{Z}_i)_{i \in I}$ an open cover. Then $\mathcal{Z}^{\Box}$ is the geometric realization of the \v{C}ech nerve $[n] \mapsto \coprod_{(i_0, \dots, i_n)} (\mathcal{Z}_{i_0} \cap \dots \cap \mathcal{Z}_{i_n})^{\Box}$. In particular, if $\mathcal{Z} = \bigcup_{n \ge 0} \mathcal{Z}_n$ is an increasing union of affinoids with rational inclusions, then $\mathcal{Z}^{\Box} \simeq \operatorname*{colim}_n \mathcal{Z}_n^{\Box}$, and every quasi-compact affinoid $W \subset \mathcal{Z}$ lies in some $\mathcal{Z}_N$ and admits a finite cover by subdomains rational in both $W$ and $\mathcal{Z}_N$.
\end{lemma}

\begin{proof}
By definition, $(-)^{\Box}$ commutes with rational gluing \cite[A.19]{LH26}. Refining each $\mathcal{Z}_i$ and all \v{C}ech intersections (which are quasi-compact by quasi-separatedness) by rational affinoids produces a bisimplicial diagram whose two iterated geometric realizations give the \v{C}ech colimit and the affinoid presentation of $\mathcal{Z}^{\Box}$, proving the first claim. For an increasing rational cover, the maps $\mathcal{Z}_n^{\Box} \to \mathcal{Z}_{n+1}^{\Box}$ are monomorphisms \cite[Proposition~2.3.2]{RC24}, so their colimit equals their union $\mathcal{Z}^{\Box}$. Quasi-compactness forces $W \subset \mathcal{Z}_N$ for some $N$, and covering $W$ by rational subdomains of $\mathcal{Z}_N$ contained in $W$ yields a finite common rational cover.
\end{proof}

\begin{proposition}\label{prop:huber-comp}
Let $V = \operatorname{Spa}(R, R^+)$ be a strongly noetherian complete Tate affinoid and let $T/R$ be separated and finitely presented. There is a canonical equivalence of analytic stacks over $V^{\Box}$,
\[
\vartheta_{T,V}\colon T^{\mathrm{an}} \xrightarrow{\;\sim\;} (T^{\mathrm{ad}/V})^{\Box},
\]
natural in $T$ and coherently compatible with Zariski restriction and rational base change on $V$. Under $\vartheta_{T,V}$:
\begin{enumerate}[label=(\arabic*)]
\item An object $C \in \mathcal{C}_{\Box}(T^{\mathrm{an}})$ belongs to $D_{\mathrm{pc}}^{\Box}(T^{\mathrm{an}})$ if and only if $C|_{W^{\Box}} \in \operatorname{Cond}_C(D_{\mathrm{pc}}(C))$ for every strongly noetherian affinoid $W = \operatorname{Spa}(C, C^+) \subset T^{\mathrm{ad}/V}$.
\item If $W = \operatorname{Spa}(C, C^+) \subset c_{T/V}^{-1}(U)$ for an affine open $U = \operatorname{Spec} A \subset T$, then for every $M \in D_{\mathrm{qc}}(T)$,
\[
\alpha_T^{\mathrm{an}}(M)|_{W^{\Box}} \simeq \operatorname{Cond}_C\!\left(C \otimes_A^{\mathbf{L}} \mathbf{R}\Gamma(U, M|_U)\right).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
Following \cite[proof of Theorem~A.19]{LH26}, treat first the affine case $T = \operatorname{Spec} B$ with presentation $B = P/I$, $P = R[T_1, \dots, T_m]$, and topologically nilpotent unit $\varpi \in R^+$. Letting $b_i$ be the image of $T_i$, the rational inequalities $|\varpi^n b_i| \le 1$ define an increasing rational cover $T^{\mathrm{ad}/V} = \bigcup_{n \ge 0} W_n$ \cite[Proposition~3.8]{Hub94}, \cite[Examples~6.4--6.5]{Zav25}. Put $C_{0,n} = R\langle \varpi^n T_1, \dots, \varpi^n T_m \rangle$, $C_{0,n}^+ = R^+\langle \varpi^n T_1, \dots, \varpi^n T_m \rangle$, $C_n = C_{0,n}/I C_{0,n}$, and let $C_n^+$ be the integral closure of the image of $C_{0,n}^+$ in $C_n$. As in the proof of Theorem~\ref{thm:affinoid-proper}, $P \to C_{0,n}$ is flat, so $C_{0,n} \otimes_P^{\mathbf{L}} B \simeq C_n[0]$. Since $C_{0,n}$ is noetherian, $I C_{0,n}$ is finitely generated and hence closed, and $C_n$ is complete for the quotient topology \cite[Theorem~1.2.9, Corollaries~1.2.11--1.2.12]{KL19}, so $W_n = \operatorname{Spa}(C_n, C_n^+)$.

Let $B_n^{\mathrm{bd}}$ be the bounded analytic ring denoted with an underline in \cite[A.15]{LH26}. For $P$, it is $(C_{0,n}, C_{0,n}^+)^{\Box}$ \cite[Lemma~A.8]{LH26}; passing to the quotient yields the induced analytic structure on the underlying condensed ring $E_n = \underline{C_{0,n}} \otimes_{P_{\mathrm{disc}}}^{\mathbf{L}} B_{\mathrm{disc}}$ \cite[Propositions~12.8, 12.12]{Sch26a}. Computing via a bounded-above finite-free $P$-resolution of $B$ (which remains $K$-flat after exact discrete condensification \cite[Lemma~5.7]{And21}) and using flatness of $P \to C_{0,n}$ and \cite[Theorem~5.9, Lemma~5.23]{And21} gives $E_n \xrightarrow{\sim} \underline{C_n}[0]$. Since $C_{0,n}^+ \twoheadrightarrow \operatorname{im}(C_{0,n}^+ \to C_n) \hookrightarrow C_n^+$ consists of integral maps, invariance of completeness under integral extensions \cite[Propositions~3.21--3.22, 3.29]{And21} identifies the induced completeness condition on $C_n$ with $(C_n, C_n^+)^{\Box}$-completeness. Because $\underline{C_n}$ is already complete \cite[Lemma~3.24]{And21}, uniqueness of analytic structures \cite[Proposition~12.20]{Sch26a} gives $B_n^{\mathrm{bd}} \simeq (C_n, C_n^+)^{\Box}$, i.e., $\underline{\mathcal{U}}_n := \operatorname{AnSpec} B_n^{\mathrm{bd}} \simeq W_n^{\Box}$, compatibly with the transition maps $U_i \mapsto \varpi U_i$.

The second chart system $\mathcal{U}_n$ of \cite[A.15]{LH26} intertwines with $\underline{\mathcal{U}}_n$ via canonical maps $\underline{\mathcal{U}}_n \to \mathcal{U}_n \to \underline{\mathcal{U}}_{n+1}$ whose composites are the transition maps \cite[A.11]{LH26}. Passing to colimits and applying Lemma~\ref{lem:box-cech} yields
\[
\vartheta_{T,V}\colon T^{\mathrm{an}} \simeq \operatorname*{colim}_n \underline{\mathcal{U}}_n \simeq \operatorname*{colim}_n W_n^{\Box} \simeq (T^{\mathrm{ad}/V})^{\Box}.
\]

For~(2), let $W = \operatorname{Spa}(C, C^+) \subset c_{T/V}^{-1}(U)$ with $U = \operatorname{Spec} A$ and $K = \mathbf{R}\Gamma(U, M|_U)$. By Lemma~\ref{lem:box-cech}, $W \subset W_N$ for some $N$ with a finite cover $(W_j)$ by subdomains rational in both $W$ and $W_N$. On each $W_j = \operatorname{Spa}(C_j, C_j^+)$, both $\alpha_T^{\mathrm{an}}(M)|_{W_j^{\Box}}$ and $\operatorname{Cond}_C(C \otimes_A^{\mathbf{L}} K)|_{W_j^{\Box}}$ identify canonically with $\operatorname{Cond}_{C_j}(C_j \otimes_A^{\mathbf{L}} K)$ via \cite[Lemma~5.10]{And21}; rational descent gives~(2).

For~(1), note that scalar extension along the intertwining maps $\underline{\mathcal{U}}_n \to \mathcal{U}_n \to \underline{\mathcal{U}}_{n+1}$ preserves compact objects, trace-class maps, and hence nuclearity (as in Proposition~\ref{prop:rel-pc-cart}). If $K \in D_{\mathrm{pc}}^{\Box}(T^{\mathrm{an}})$, its restriction is pseudocompact on $\underline{\mathcal{U}}_N$ and nuclear on $\mathcal{U}_N$, hence nuclear and pseudocompact on $W_N^{\Box} = \underline{\mathcal{U}}_N$, and therefore on $W^{\Box}$ by rational descent on the common cover $(W_j)$ \cite[Theorem~5.42]{And21}, \cite[Proposition~A.5]{LH26}; thus $K|_{W^{\Box}} \in \operatorname{Cond}_C(D_{\mathrm{pc}}(C))$ \cite[Theorem~5.50]{And21}. Conversely, if ordinary pseudocoherent representatives exist on every Huber affinoid, then $K$ is nuclear and pseudocompact on each $W_n^{\Box} = \underline{\mathcal{U}}_n$, whence pseudocompact on $T^{\mathrm{an}}$ and (pulling back along $\mathcal{U}_n \to \underline{\mathcal{U}}_{n+1}$) nuclear on $\mathcal{U}_n$, so $K \in D_{\mathrm{pc}}^{\Box}(T^{\mathrm{an}})$.

Independence of the presentation and $\varpi$, functoriality, and rational base-change compatibility follow from the common bounded refinements in Lemma~\ref{lem:bounded-bc}. Finally, for separated $T$, choosing a finite affine cover with affine intersections and gluing via Lemma~\ref{lem:box-cech} and \cite[Theorem~A.13]{LH26} extends $\vartheta_{T,V}$ and properties~(1)--(2) to $T$.
\end{proof}

\begin{lemma}\label{lem:pc-pullback-tensor}
Let $h\colon Z' \to Z$ be a morphism of separated finitely presented schemes either over a strongly noetherian complete Tate ring $R$ or over $X$ (assuming Hypothesis~($\star$)). For $K \in D_{\mathrm{pc}}^{\Box}(Z^{\mathrm{an}})$ and $L \in D_{\mathrm{pc}}^{\Box}((Z')^{\mathrm{an}})$, we have $h^{\mathrm{an},*} K \otimes L \in D_{\mathrm{pc}}^{\Box}((Z')^{\mathrm{an}})$, compatibly with composition.
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:rel-pc-cart}, the global case over $X$ reduces immediately to the strongly noetherian Tate-affinoid case $V = \operatorname{Spa}(R, R^+)$. By Proposition~\ref{prop:huber-comp}(1), it suffices to check on a strongly noetherian affinoid $W' \subset (Z')^{\mathrm{ad}/V}$. Covering $W'$ by finitely many rational subdomains $W'_{\nu} = \operatorname{Spa}(C'_{\nu}, {C'}^{+}_{\nu})$ mapping into affinoids $W_{\nu} = \operatorname{Spa}(C_{\nu}, C_{\nu}^+) \subset Z^{\mathrm{ad}/V}$ and choosing affinoid representatives $P_{\nu} \in D_{\mathrm{pc}}(C_{\nu})$ and $Q_{\nu} \in D_{\mathrm{pc}}(C'_{\nu})$ of $K|_{W_{\nu}^{\Box}}$ and $L|_{(W'_{\nu})^{\Box}}$, we obtain
\[
(h^{\mathrm{an},*} K \otimes L)|_{(W'_{\nu})^{\Box}} \simeq \operatorname{Cond}_{C'_{\nu}}\!\left((C'_{\nu} \otimes_{C_{\nu}}^{\mathbf{L}} P_{\nu}) \otimes_{C'_{\nu}}^{\mathbf{L}} Q_{\nu}\right).
\]
Since derived scalar extension and tensor product preserve bounded-above finite-free resolutions \cite[Tags~0650, 0DJE]{Stacks}, the argument of $\operatorname{Cond}_{C'_{\nu}}$ lies in $D_{\mathrm{pc}}(C'_{\nu})$. Rational descent yields the claim.
\end{proof}

\begin{lemma}\label{lem:affinoid-fpqc}
Let $V = \operatorname{Spa}(R, R^+)$ be a strongly noetherian complete Tate affinoid and let $T/R$ be proper and finitely presented. There exists a finite strongly noetherian affinoid cover $T^{\mathrm{ad}/V} = \bigcup_{i=1}^r W_i$, with $W_i = \operatorname{Spa}(B_i, B_i^+) \subset c_{T/V}^{-1}(U_i)$ for affine opens $U_i = \operatorname{Spec} A_i \subset T$, such that $\coprod_{i=1}^r \operatorname{Spec} B_i \to T$ is fpqc.
\end{lemma}

\begin{proof}
Quasi-compactness of $T^{\mathrm{ad}/V}$ \cite[Remark~6.3]{Zav25} provides a finite cover $(W_i)$ subordinate to affine opens $(U_i)$ of $T$. Exactly as in Lemma~\ref{lem:chart-flat}, flatness of $c_{T/V}$ \cite[Lemma~6.7]{Zav25} and \cite[Theorem~4.2]{Zav25} imply that each $A_i \to B_i$ is flat. For any closed point $x \in T$, full faithfulness of $\alpha_T^{\mathrm{an}}$ (Proposition~\ref{prop:tate-rel-ff} and properness $T^{\mathrm{an}} \simeq T^{\mathrm{alg}}$) ensures $\alpha_T^{\mathrm{an}}(\kappa(x)) \ne 0$, so its restriction $\operatorname{Cond}_{B_i}(B_i \otimes_{A_i}^{\mathbf{L}} \Gamma(U_i, \kappa(x)|_{U_i}))$ (Proposition~\ref{prop:huber-comp}(2)) is nonzero for some $i$. Thus $x \in U_i$ and $B_i \otimes_{A_i} \kappa(x) \ne 0$, lifting $x$ to $\operatorname{Spec} B_i$. Since $T$ is noetherian, specialization and flat going-down lift all points of $T$.
\end{proof}

We can now establish the strongly noetherian Tate-affinoid case of \cite[Theorem~A.18]{LH26}.

\begin{proposition}\label{prop:affinoid-gaga}
Let $(R, R^+)$ be a strongly noetherian complete Tate Huber pair and let $S/R$ be proper and finitely presented. Then $\alpha_S^{\mathrm{an}}\colon D_{\mathrm{pc}}(S) \xrightarrow{\sim} D_{\mathrm{pc}}^{\Box}(S^{\mathrm{an}})$ is an equivalence.
\end{proposition}

\begin{proof}
Full faithfulness holds by Proposition~\ref{prop:tate-rel-ff} and the identification $S^{\mathrm{an}} \simeq S^{\mathrm{alg}}$ \cite[Theorem~A.13]{LH26}, and $\alpha_S^{\mathrm{an}}$ preserves $D_{\mathrm{pc}}$ as in Proposition~\ref{prop:rel-ff}(2). Let $C \in D_{\mathrm{pc}}^{\Box}(S^{\mathrm{an}})$. For any affine open $j\colon U = \operatorname{Spec} A \hookrightarrow S$ with structural map $q\colon U \to \operatorname{Spec} R$, Lemma~\ref{lem:blowup} supplies a projective finitely presented $p\colon \tilde{S} \to S$, an isomorphism over $U$, and a section $s\colon \mathcal{O}_{\tilde{S}} \to \mathcal{L}$ with nonvanishing locus $\tilde{j}\colon U \hookrightarrow \tilde{S}$. Set $\tilde{\pi}\colon \tilde{S} \to \operatorname{Spec} R$ and $\tilde{C} = p^{\mathrm{an},*} C$. By Lemmas~\ref{lem:alg-loc} and~\ref{lem:pc-pullback-tensor} and Theorem~\ref{thm:affinoid-proper}, each $E_n := \mathbf{R}\tilde{\pi}_*^{\mathrm{an}}(\tilde{C} \otimes \mathcal{L}^{\otimes n})$ lies in $\operatorname{Cond}_R(D_{\mathrm{pc}}(R))$, and
\[
\mathbf{R}q_*^{\mathrm{alg}} j^{\mathrm{alg},*} C \simeq \mathbf{R}\tilde{\pi}_*^{\mathrm{an}} \mathbf{R}\tilde{j}_*^{\mathrm{alg}} \tilde{j}^{\mathrm{alg},*} \tilde{C} \simeq \operatorname*{colim}_{n \ge 0} E_n.
\]
Full faithfulness of $\operatorname{Cond}_R$ and Lemma~\ref{lem:inf-cat}(1) lift $E_\bullet$ to $M_\bullet$ in $D_{\mathrm{pc}}(R)$; putting $M = \operatorname*{colim}_n M_n \in D(R)$ gives $\operatorname{Cond}_R(M) \simeq \mathbf{R}q_*^{\mathrm{alg}} j^{\mathrm{alg},*} C$. By Lemma~\ref{lem:tate-affine-mod} and Lemma~\ref{lem:inf-cat}(2), the $\operatorname{Cond}_R(A)$-module structure on $j^{\mathrm{alg},*} C$ lifts to an $A$-complex $N_U \in D(A)$ with $\alpha_U^{\mathrm{alg}}(N_U) \simeq j^{\mathrm{alg},*} C$.

Carrying this out on a finite affine cover $(U_a)$ of $S$, full faithfulness lifts the overlap identifications and higher coherence homotopies via Lemma~\ref{lem:inf-cat}(1), gluing by Zariski descent to $N \in D_{\mathrm{qc}}(S)$ with $\alpha_S^{\mathrm{an}}(N) \simeq C$. Pulling back along the fpqc cover $s_i\colon \operatorname{Spec} B_i \to S$ of Lemma~\ref{lem:affinoid-fpqc}, Proposition~\ref{prop:huber-comp}(1)--(2) gives $\operatorname{Cond}_{B_i}(\mathbf{L}s_i^* N) \simeq C|_{W_i^{\Box}} \simeq \operatorname{Cond}_{B_i}(P_i)$ for some $P_i \in D_{\mathrm{pc}}(B_i)$. Full faithfulness of $\operatorname{Cond}_{B_i}$ yields $\mathbf{L}s_i^* N \simeq P_i$, so $N \in D_{\mathrm{pc}}(S)$ by faithfully flat descent of pseudocoherence \cite[Tags~066D, 068R]{Stacks}.
\end{proof}

\section{Pseudocoherent bootstrapping}\label{sec:bootstrapping}

We now prove Theorems~\ref{thm:main-C} and~\ref{thm:main-A} under Hypothesis~($\star$).

\subsection{Faithfully flat detection of pseudocoherence}

As noted in the introduction, the boundary-localization colimit $M_U(C) = \operatorname*{colim}_n M_n(C)$ produces an object $N_U \in D_{\mathrm{qc}}(U)$ whose pseudocoherence is not apparent from the colimit presentation alone. The following proposition detects pseudocoherence on $U$ by pulling back to the fpqc affinoid cover of $X$ from Lemma~\ref{lem:base-fpqc} and invoking strongly noetherian affinoid GAGA (Proposition~\ref{prop:affinoid-gaga}).

\begin{proposition}\label{prop:fpqc-pc}
Assume Hypothesis~($\star$), let $f\colon Y \to X$ be a proper morphism, and let $j\colon U \hookrightarrow Y$ be an open immersion. Suppose $C \in D_{\mathrm{pc}}^{\Box}(Y_{\mathcal{X}}^{\mathrm{an}})$ and $N_U \in D_{\mathrm{qc}}(U)$ are equipped with an equivalence
\[
\alpha_U(N_U) \simeq j^{\mathrm{alg},*} C
\]
in $\mathcal{C}_{\Box}(U_{\mathcal{X}}^{\mathrm{alg}})$ (under the proper identification $Y_{\mathcal{X}}^{\mathrm{an}} \simeq Y_{\mathcal{X}}^{\mathrm{alg}}$ of Proposition~\ref{prop:rel-realizations}). Then $N_U \in D_{\mathrm{pc}}(U)$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:base-fpqc}, there exists a finite affinoid open cover $\mathcal{X} = \bigcup_{i=1}^r V_i$ with $V_i = \operatorname{Spa}(R_i, R_i^+) \in \mathcal{B}$ such that the induced morphism of schemes
\[
\pi = \coprod_{i=1}^r s_i\colon \coprod_{i=1}^r \operatorname{Spec} R_i \longrightarrow X
\]
is fpqc. For each $i \in \{1, \dots, r\}$, form the Cartesian squares of schemes
\[
\begin{array}{ccccc}
U_i & \xrightarrow{\;j_i\;} & Y_i & \xrightarrow{\;f_i\;} & \operatorname{Spec} R_i \\
s_{U,i}\Big\downarrow\phantom{s_{U,i}} & & s_{Y,i}\Big\downarrow\phantom{s_{Y,i}} & & \phantom{s_i}\Big\downarrow s_i \\
U & \xrightarrow{\;j\;} & Y & \xrightarrow{\;f\;} & X,
\end{array}
\]
so that $Y_i = Y \times_X \operatorname{Spec} R_i \to \operatorname{Spec} R_i$ is proper and finitely presented, $j_i\colon U_i = U \times_X \operatorname{Spec} R_i \hookrightarrow Y_i$ is an open immersion, and the base-changed morphism
\[
\pi_U := \coprod_{i=1}^r s_{U,i}\colon \coprod_{i=1}^r U_i \longrightarrow U
\]
is fpqc \cite[Tag~022C]{Stacks}.

Fix an index $i \in \{1, \dots, r\}$ and write $V = V_i = \operatorname{Spa}(R, R^+)$ with $R = R_i$. By Proposition~\ref{prop:rel-realizations}, restricting the stacks $Y_{\mathcal{X}}^{\mathrm{an}} \simeq Y_{\mathcal{X}}^{\mathrm{alg}}$ and $U_{\mathcal{X}}^{\mathrm{alg}}$ along the open immersion $V^{\Box} \hookrightarrow \mathcal{X}^{\Box}$ recovers $(Y_i)^{\mathrm{an}} \simeq (Y_i)^{\mathrm{alg}}$ and $(U_i)^{\mathrm{alg}}$, respectively. We first verify that the restriction of the global comparison functor $\alpha_U\colon D_{\mathrm{qc}}(U) \to \mathcal{C}_{\Box}(U_{\mathcal{X}}^{\mathrm{alg}})$ to $(U_i)^{\mathrm{alg}}$ agrees canonically with the composite
\[
D_{\mathrm{qc}}(U) \xrightarrow{\;\mathbf{L}s_{U,i}^*\;} D_{\mathrm{qc}}(U_i) \xrightarrow{\;\alpha_{U_i}^{\mathrm{alg}}\;} \mathcal{C}_{\Box}((U_i)^{\mathrm{alg}}).
\]
Indeed, choose a finite affine open cover $(U_a)_{a=1}^m$ of $U$; since $Y$ has affine diagonal, every finite intersection $U_{a_0 \cdots a_k}$ is affine and affine over $X$. For any affine open $T \subset U$ with $q_T\colon T \to X$ and $\mathcal{A}_T := q_{T,*} \mathcal{O}_T$, pick an affine open $W = \operatorname{Spec} A \subset X$ containing $\lambda(V)$, so that $T_W := q_T^{-1}(W) = \operatorname{Spec} B_0$ for $B_0 = \Gamma(W, \mathcal{A}_T)$ and $T_i := T \times_X \operatorname{Spec} R = \operatorname{Spec}(B_0 \otimes_A R)$. By Construction~\ref{const:alpha-X} and Lemma~\ref{lem:affine-mod}, for any $M \in D_{\mathrm{qc}}(T)$ the restriction of $\alpha_T(M)$ to $(T_i)^{\mathrm{alg}}$ corresponds under Lemma~\ref{lem:tate-affine-mod} to the $\operatorname{Cond}_R(B_0 \otimes_A R)$-module
\[
\operatorname{Cond}_R\!\left(R \otimes_A^{\mathbf{L}} \mathbf{R}\Gamma(T_W, M|_{T_W})\right) \simeq \operatorname{Cond}_R\!\left((B_0 \otimes_A R) \otimes_{B_0}^{\mathbf{L}} \mathbf{R}\Gamma(T_W, M|_{T_W})\right) = \alpha_{T_i}^{\mathrm{alg}}(\mathbf{L}s_{T,i}^* M),
\]
where we used flatness of $A \to R$ (Lemma~\ref{lem:chart-flat}) so that $B_0 \otimes_A^{\mathbf{L}} R \simeq (B_0 \otimes_A R)[0]$. Passing to the \v{C}ech limit over the affine cover $(U_a)$ of $U$ (as in Proposition~\ref{prop:rel-ff}) establishes the natural equivalence
\[
\alpha_U(N_U)\big|_{(U_i)^{\mathrm{alg}}} \simeq \alpha_{U_i}^{\mathrm{alg}}\!\left(\mathbf{L}s_{U,i}^* N_U\right).
\]

Now set $C_i := C|_{(Y_i)^{\mathrm{an}}} \in \mathcal{C}_{\Box}((Y_i)^{\mathrm{an}})$. Since $C \in D_{\mathrm{pc}}^{\Box}(Y_{\mathcal{X}}^{\mathrm{an}})$, Proposition~\ref{prop:rel-pc-cart} implies that $C_i \in D_{\mathrm{pc}}^{\Box}((Y_i)^{\mathrm{an}})$. Because $(R_i, R_i^+)$ is a strongly noetherian complete Tate Huber pair and $Y_i \to \operatorname{Spec} R_i$ is proper and finitely presented, strongly noetherian Tate-affinoid GAGA (Proposition~\ref{prop:affinoid-gaga}) provides an object $N_i \in D_{\mathrm{pc}}(Y_i)$ together with an equivalence
\[
\alpha_{Y_i}^{\mathrm{an}}(N_i) \simeq C_i
\]
in $D_{\mathrm{pc}}^{\Box}((Y_i)^{\mathrm{an}})$. Pulling back along the open immersion $j_i^{\mathrm{alg}}\colon (U_i)^{\mathrm{alg}} \to (Y_i)^{\mathrm{alg}} \simeq (Y_i)^{\mathrm{an}}$ and using compatibility of $\alpha^{\mathrm{alg}}$ with derived pullbacks (Proposition~\ref{prop:tate-rel-ff}), we obtain a chain of equivalences in $\mathcal{C}_{\Box}((U_i)^{\mathrm{alg}})$:
\[
\alpha_{U_i}^{\mathrm{alg}}\!\left(\mathbf{L}j_i^* N_i\right) \simeq j_i^{\mathrm{alg},*} \alpha_{Y_i}^{\mathrm{alg}}(N_i) \simeq j_i^{\mathrm{alg},*} C_i \simeq (j^{\mathrm{alg},*} C)\big|_{(U_i)^{\mathrm{alg}}} \simeq \alpha_U(N_U)\big|_{(U_i)^{\mathrm{alg}}} \simeq \alpha_{U_i}^{\mathrm{alg}}\!\left(\mathbf{L}s_{U,i}^* N_U\right).
\]
By Proposition~\ref{prop:tate-rel-ff}, the functor $\alpha_{U_i}^{\mathrm{alg}}\colon D_{\mathrm{qc}}(U_i) \to \mathcal{C}_{\Box}((U_i)^{\mathrm{alg}})$ is fully faithful. Consequently, there is a canonical equivalence
\[
\mathbf{L}s_{U,i}^* N_U \simeq \mathbf{L}j_i^* N_i
\]
in $D_{\mathrm{qc}}(U_i)$. Since $N_i \in D_{\mathrm{pc}}(Y_i)$ and derived pullback along any morphism of schemes preserves pseudocoherence \cite[Tag~08H4]{Stacks}, we deduce that $\mathbf{L}s_{U,i}^* N_U \in D_{\mathrm{pc}}(U_i)$ for every $i = 1, \dots, r$.

Finally, because $\pi_U = \coprod_{i=1}^r s_{U,i}\colon \coprod_{i=1}^r U_i \to U$ is an fpqc covering and pseudocoherence of quasi-coherent complexes is fpqc-local on the target \cite[Tags~066D and~068R]{Stacks}, we conclude that $N_U \in D_{\mathrm{pc}}(U)$.
\end{proof}

\subsection{Relative boundary localization and affine algebraization}

We now prove Theorem~\ref{thm:main-C} and deduce the algebraization of solid pseudocoherent complexes over every affine open subscheme of a proper $X$-scheme.

\begin{theorem}\label{thm:boundary-loc}
Assume Hypothesis~($\star$), let $f\colon Y \to X$ be a proper morphism, let $j\colon U \hookrightarrow Y$ be a quasi-compact open immersion, and put $q := f \circ j\colon U \to X$. Let $p\colon \tilde{Y} \to Y$ be a projective finitely presented morphism which is an isomorphism over $U$ with effective Cartier boundary divisor $D = \tilde{Y} \setminus p^{-1}(U)$ (as supplied by Lemma~\ref{lem:blowup}), and set $\tilde{f} := f \circ p\colon \tilde{Y} \to X$. For any $C \in \mathcal{C}_{\Box}(Y_{\mathcal{X}}^{\mathrm{an}})$, write $\tilde{C} := (p^{\mathrm{an}})^* C \in \mathcal{C}_{\Box}(\tilde{Y}_{\mathcal{X}}^{\mathrm{an}})$ and
\[
E_n(C) := \mathbf{R}\tilde{f}_*^{\mathrm{an}}\!\left(\tilde{C}(nD)\right) \in \mathcal{C}_{\Box}(\mathcal{X}) \qquad (n \ge 0),
\]
assembled into a sequential diagram $E_\bullet(C) \in \operatorname{Fun}(\mathbb{N}, \mathcal{C}_{\Box}(\mathcal{X}))$ via the canonical section $\mathcal{O}_{\tilde{Y}} \to \mathcal{O}_{\tilde{Y}}(D)$. Then:
\begin{enumerate}[label=(\arabic*)]
\item For every $C \in \mathcal{C}_{\Box}(Y_{\mathcal{X}}^{\mathrm{an}})$, there is a natural equivalence
\[
\mathbf{R}q_*^{\mathrm{alg}} j^{\mathrm{alg},*} C \simeq \operatorname*{colim}_{n \ge 0} \mathbf{R}\tilde{f}_*^{\mathrm{an}}\!\left(\tilde{C}(nD)\right)
\]
in $\mathcal{C}_{\Box}(\mathcal{X})$.
\item If $C \in D_{\mathrm{pc}}^{\Box}(Y_{\mathcal{X}}^{\mathrm{an}})$, then $E_n(C) \in D_{\mathrm{pc}}^{\Box}(\mathcal{X})$ for every $n \ge 0$, and the sequential diagram $E_\bullet(C)$ lifts functorially---uniquely up to contractible choice---to a diagram $M_\bullet(C) \in \operatorname{Fun}(\mathbb{N}, D_{\mathrm{pc}}(X))$ equipped with an equivalence $\alpha_X(M_\bullet(C)) \simeq E_\bullet(C)$.
\item Setting $M_U(C) := \operatorname*{colim}_{n \ge 0} M_n(C) \in D_{\mathrm{qc}}(X)$, there is a natural equivalence
\[
\alpha_X(M_U(C)) \simeq \mathbf{R}q_*^{\mathrm{alg}} j^{\mathrm{alg},*} C,
\]
and the object $M_U(C) \in D_{\mathrm{qc}}(X)$ is canonically independent of the choice of boundary blowup $p\colon \tilde{Y} \to Y$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Since $Y \to X$ is proper and $p\colon \tilde{Y} \to Y$ is projective (hence proper), the composite $\tilde{f} = f \circ p\colon \tilde{Y} \to X$ is proper and finitely presented (as $X$ is noetherian). By Proposition~\ref{prop:rel-realizations}, the canonical comparison morphisms $j_Y\colon Y_{\mathcal{X}}^{\mathrm{an}} \xrightarrow{\sim} Y_{\mathcal{X}}^{\mathrm{alg}}$ and $j_{\tilde{Y}}\colon \tilde{Y}_{\mathcal{X}}^{\mathrm{an}} \xrightarrow{\sim} \tilde{Y}_{\mathcal{X}}^{\mathrm{alg}}$ are equivalences. Let $\tilde{j}\colon U \xrightarrow{\sim} p^{-1}(U) \hookrightarrow \tilde{Y}$ denote the lifted open immersion, so that $p \circ \tilde{j} = j$ and $\tilde{f} \circ \tilde{j} = q$.

Passing to algebraic realizations yields a commutative diagram of analytic stacks
\[
\begin{array}{ccc}
U_{\mathcal{X}}^{\mathrm{alg}} & \xrightarrow{\;\tilde{j}^{\mathrm{alg}}\;} & \tilde{Y}_{\mathcal{X}}^{\mathrm{alg}} \simeq \tilde{Y}_{\mathcal{X}}^{\mathrm{an}} \\
j^{\mathrm{alg}}\Big\downarrow\phantom{j^{\mathrm{alg}}} & & \phantom{p^{\mathrm{an}}}\Big\downarrow p^{\mathrm{an}} \\
Y_{\mathcal{X}}^{\mathrm{alg}} \simeq Y_{\mathcal{X}}^{\mathrm{an}} & \xrightarrow{\;f^{\mathrm{an}}\;} & \mathcal{X}^{\Box}
\end{array}
\]
(where the bottom arrow is $f^{\mathrm{an}}$ and the composite along the top and right to $\mathcal{X}^{\Box}$ is $\tilde{f}^{\mathrm{an}} \circ \tilde{j}^{\mathrm{alg}} = q^{\mathrm{alg}}$). On pullback functors, we have canonical identifications
\[
\tilde{j}^{\mathrm{alg},*} \tilde{C} = \tilde{j}^{\mathrm{alg},*} (p^{\mathrm{an}})^* C \simeq j^{\mathrm{alg},*} C, \qquad \tilde{j}^{\mathrm{alg},*} (\tilde{f}^{\mathrm{an}})^* \simeq (q^{\mathrm{alg}})^*.
\]
By Lemma~\ref{lem:alg-loc}, $\tilde{j}^{\mathrm{alg},*}$ admits a right adjoint $\mathbf{R}\tilde{j}_*^{\mathrm{alg}}$, and $\tilde{f}^{\mathrm{an},*}$ admits the right adjoint $\mathbf{R}\tilde{f}_*^{\mathrm{an}}$. By uniqueness of right adjoints, the composite $\mathbf{R}\tilde{f}_*^{\mathrm{an}} \circ \mathbf{R}\tilde{j}_*^{\mathrm{alg}}$ is canonically equivalent to the right adjoint $\mathbf{R}q_*^{\mathrm{alg}}$ of $(q^{\mathrm{alg}})^*$.

Applying Lemma~\ref{lem:alg-loc} to the effective Cartier divisor $D \subset \tilde{Y}$ (whose complement is $\tilde{j}\colon U \hookrightarrow \tilde{Y}$) gives a natural equivalence in $\mathcal{C}_{\Box}(\tilde{Y}_{\mathcal{X}}^{\mathrm{an}})$:
\[
\mathbf{R}\tilde{j}_*^{\mathrm{alg}} \tilde{j}^{\mathrm{alg},*} \tilde{C} \simeq \operatorname*{colim}_{n \ge 0} \tilde{C}(nD).
\]
Now apply $\mathbf{R}\tilde{f}_*^{\mathrm{an}}$ to both sides. By Proposition~\ref{prop:global-proper}, $\mathbf{R}\tilde{f}_*^{\mathrm{an}}$ preserves arbitrary small colimits, yielding a natural chain of equivalences in $\mathcal{C}_{\Box}(\mathcal{X})$:
\[
\mathbf{R}q_*^{\mathrm{alg}} j^{\mathrm{alg},*} C \simeq \mathbf{R}\tilde{f}_*^{\mathrm{an}} \mathbf{R}\tilde{j}_*^{\mathrm{alg}} \tilde{j}^{\mathrm{alg},*} \tilde{C} \simeq \mathbf{R}\tilde{f}_*^{\mathrm{an}}\!\left(\operatorname*{colim}_{n \ge 0} \tilde{C}(nD)\right) \simeq \operatorname*{colim}_{n \ge 0} \mathbf{R}\tilde{f}_*^{\mathrm{an}}\!\left(\tilde{C}(nD)\right),
\]
proving~(1).

(2) Assume now that $C \in D_{\mathrm{pc}}^{\Box}(Y_{\mathcal{X}}^{\mathrm{an}})$. Since $\mathcal{O}_{\tilde{Y}}(nD) \in \operatorname{Perf}(\tilde{Y}) \subset D_{\mathrm{pc}}(\tilde{Y})$, Proposition~\ref{prop:rel-ff}(2) implies that its solid realization lies in $D_{\mathrm{pc}}^{\Box}(\tilde{Y}_{\mathcal{X}}^{\mathrm{an}})$ for every $n \ge 0$. Applying Lemma~\ref{lem:pc-pullback-tensor} to $p\colon \tilde{Y} \to Y$, $C \in D_{\mathrm{pc}}^{\Box}(Y_{\mathcal{X}}^{\mathrm{an}})$, and $\alpha_{\tilde{Y}}(\mathcal{O}_{\tilde{Y}}(nD)) \in D_{\mathrm{pc}}^{\Box}(\tilde{Y}_{\mathcal{X}}^{\mathrm{an}})$ shows that
\[
\tilde{C}(nD) = (p^{\mathrm{an}})^* C \otimes \alpha_{\tilde{Y}}(\mathcal{O}_{\tilde{Y}}(nD)) \in D_{\mathrm{pc}}^{\Box}(\tilde{Y}_{\mathcal{X}}^{\mathrm{an}})
\]
for all $n \ge 0$. Applying Proposition~\ref{prop:global-proper} to the proper morphism $\tilde{f}\colon \tilde{Y} \to X$ therefore yields
\[
E_n(C) = \mathbf{R}\tilde{f}_*^{\mathrm{an}}\!\left(\tilde{C}(nD)\right) \in D_{\mathrm{pc}}^{\Box}(\mathcal{X}) \qquad (n \ge 0).
\]
Hence the sequential diagram $E_\bullet(C)$ factors through the full subcategory $D_{\mathrm{pc}}^{\Box}(\mathcal{X}) \subset \mathcal{C}_{\Box}(\mathcal{X})$. By Proposition~\ref{prop:base-pc-equiv}, $\alpha_X$ restricts to an equivalence $\alpha_X\colon D_{\mathrm{pc}}(X) \xrightarrow{\sim} D_{\mathrm{pc}}^{\Box}(\mathcal{X})$. Applying the inverse equivalence (or equivalently Lemma~\ref{lem:inf-cat}(1)) lifts $E_\bullet(C)$ functorially---and uniquely up to contractible choice---to a sequential diagram $M_\bullet(C) \in \operatorname{Fun}(\mathbb{N}, D_{\mathrm{pc}}(X))$ equipped with a natural equivalence $\alpha_X(M_\bullet(C)) \simeq E_\bullet(C)$.

(3) Set $M_U(C) := \operatorname*{colim}_{n \ge 0} M_n(C) \in D_{\mathrm{qc}}(X)$. Because $\alpha_X\colon D_{\mathrm{qc}}(X) \to \mathcal{C}_{\Box}(\mathcal{X})$ preserves arbitrary small colimits (Construction~\ref{const:alpha-X}), combining~(1) and~(2) produces a natural equivalence
\[
\alpha_X(M_U(C)) = \alpha_X\!\left(\operatorname*{colim}_{n \ge 0} M_n(C)\right) \simeq \operatorname*{colim}_{n \ge 0} \alpha_X(M_n(C)) \simeq \operatorname*{colim}_{n \ge 0} E_n(C) \simeq \mathbf{R}q_*^{\mathrm{alg}} j^{\mathrm{alg},*} C.
\]
Finally, suppose $p'\colon \tilde{Y}' \to Y$ is a second boundary blowup for $U \subset Y$, producing an object $M'_U(C) \in D_{\mathrm{qc}}(X)$ with an equivalence $\alpha_X(M'_U(C)) \simeq \mathbf{R}q_*^{\mathrm{alg}} j^{\mathrm{alg},*} C$. Composing the two equivalences gives an equivalence $\alpha_X(M_U(C)) \xrightarrow{\sim} \alpha_X(M'_U(C))$ in $\mathcal{C}_{\Box}(\mathcal{X})$. Since $\alpha_X\colon D_{\mathrm{qc}}(X) \to \mathcal{C}_{\Box}(\mathcal{X})$ is fully faithful (Theorem~\ref{thm:base-ff}), this lifts to a canonical equivalence $M_U(C) \xrightarrow{\sim} M'_U(C)$ in $D_{\mathrm{qc}}(X)$, unique up to contractible choice (and independent of all auxiliary choices, because the target $\mathbf{R}q_*^{\mathrm{alg}} j^{\mathrm{alg},*} C$ depends only on $(U, Y, C)$).
\end{proof}

\begin{corollary}\label{cor:affine-alg}
Assume Hypothesis~($\star$), let $f\colon Y \to X$ be a proper morphism, and let $j\colon U \hookrightarrow Y$ be an affine open subscheme. For every $C \in D_{\mathrm{pc}}^{\Box}(Y_{\mathcal{X}}^{\mathrm{an}})$, there exists an object $N_U \in D_{\mathrm{pc}}(U)$---unique up to contractible choice together with the equivalence---such that
\[
\alpha_U(N_U) \simeq j^{\mathrm{alg},*} C
\]
in $\mathcal{C}_{\Box}(U_{\mathcal{X}}^{\mathrm{alg}})$.
\end{corollary}

\begin{proof}
Since $f\colon Y \to X$ is separated and $X$ has affine diagonal, $Y$ has affine diagonal; hence the composite $q := f \circ j\colon U \to X$ is an affine finitely presented morphism, and $j\colon U \hookrightarrow Y$ is a quasi-compact open immersion (as $Y$ is noetherian). Set $\mathcal{A} := q_* \mathcal{O}_U \in \operatorname{CAlg}(D_{\mathrm{qc}}(X))$. By Lemma~\ref{lem:affine-mod}, there is a canonical symmetric monoidal equivalence
\[
\mathcal{C}_{\Box}(U_{\mathcal{X}}^{\mathrm{alg}}) \simeq \operatorname{Mod}_{\alpha_X \mathcal{A}}(\mathcal{C}_{\Box}(\mathcal{X}))
\]
under which $\mathbf{R}q_*^{\mathrm{alg}}$ identifies with the forgetful functor and $\alpha_U$ identifies with the induced functor
\[
\alpha_U\colon D_{\mathrm{qc}}(U) \simeq \operatorname{Mod}_{\mathcal{A}}(D_{\mathrm{qc}}(X)) \longrightarrow \operatorname{Mod}_{\alpha_X \mathcal{A}}(\mathcal{C}_{\Box}(\mathcal{X})) \simeq \mathcal{C}_{\Box}(U_{\mathcal{X}}^{\mathrm{alg}}).
\]
By Theorem~\ref{thm:boundary-loc}(3), the underlying object $\mathbf{R}q_*^{\mathrm{alg}}(j^{\mathrm{alg},*} C)$ in $\mathcal{C}_{\Box}(\mathcal{X})$ is equivalent to $\alpha_X(M_U(C))$ and therefore lies in the essential image of $\alpha_X\colon D_{\mathrm{qc}}(X) \to \mathcal{C}_{\Box}(\mathcal{X})$.

Because $\alpha_X$ is fully faithful, colimit-preserving, and strong symmetric monoidal (Construction~\ref{const:alpha-X} and Theorem~\ref{thm:base-ff}), Lemma~\ref{lem:inf-cat}(2) implies that an object of $\operatorname{Mod}_{\alpha_X \mathcal{A}}(\mathcal{C}_{\Box}(\mathcal{X}))$ lies in the essential image of $\alpha_U$ if and only if its underlying object in $\mathcal{C}_{\Box}(\mathcal{X})$ lies in the essential image of $\alpha_X$. Consequently, there exists an object $N_U \in D_{\mathrm{qc}}(U)$ together with an equivalence $\alpha_U(N_U) \simeq j^{\mathrm{alg},*} C$ in $\mathcal{C}_{\Box}(U_{\mathcal{X}}^{\mathrm{alg}})$, unique up to contractible choice by full faithfulness of $\alpha_U$ (Lemma~\ref{lem:affine-mod}). Finally, Proposition~\ref{prop:fpqc-pc} implies that $N_U \in D_{\mathrm{pc}}(U)$.
\end{proof}

\subsection{Global solid GAGA and proper pushforward comparison}

We are now ready to prove Theorem~\ref{thm:main-A} and its relative extension to arbitrary morphisms between proper $X$-schemes.

\begin{theorem}\label{thm:solid-gaga}
Assume Hypothesis~($\star$), and let $f\colon Y \to X$ be a proper morphism. The comparison functor
\[
\alpha_Y\colon D_{\mathrm{qc}}(Y) \longrightarrow \mathcal{C}_{\Box}(Y_{\mathcal{X}}^{\mathrm{an}})
\]
(defined via the proper equivalence $j_Y\colon Y_{\mathcal{X}}^{\mathrm{an}} \xrightarrow{\sim} Y_{\mathcal{X}}^{\mathrm{alg}}$ of Proposition~\ref{prop:rel-realizations}) enjoys the following properties:
\begin{enumerate}[label=(\arabic*)]
\item $\alpha_Y$ is fully faithful, preserves arbitrary small colimits, and is strong symmetric monoidal.
\item $\alpha_Y$ carries $\operatorname{Perf}(Y)$ into compact objects of $\mathcal{C}_{\Box}(Y_{\mathcal{X}}^{\mathrm{an}})$.
\item $\alpha_Y$ restricts to a symmetric monoidal equivalence
\[
\alpha_Y\colon D_{\mathrm{pc}}(Y) \xrightarrow{\;\sim\;} D_{\mathrm{pc}}^{\Box}(Y_{\mathcal{X}}^{\mathrm{an}}).
\]
\item For every $M \in D_{\mathrm{qc}}(Y)$, the canonical proper pushforward and global-section comparison morphisms
\[
\alpha_X(\mathbf{R}f_* M) \xrightarrow{\;\sim\;} \mathbf{R}f_*^{\mathrm{an}} \alpha_Y(M), \qquad \mathbf{R}\Gamma(Y, M) \xrightarrow{\;\sim\;} \mathbf{R}\Gamma_{\Box}(Y_{\mathcal{X}}^{\mathrm{an}}, \alpha_Y M)
\]
are equivalences.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Because $f\colon Y \to X$ is proper and $X$ is noetherian, $Y \to X$ is separated and finitely presented, and $j_Y\colon Y_{\mathcal{X}}^{\mathrm{an}} \xrightarrow{\sim} Y_{\mathcal{X}}^{\mathrm{alg}}$ is an equivalence by Proposition~\ref{prop:rel-realizations}. Part~(1) is therefore an immediate consequence of Proposition~\ref{prop:rel-ff}(1).

(2) By Proposition~\ref{prop:huber-rel}, the relative Huber analytification $Y_{\mathcal{X}}^{\mathrm{ad}} \to \mathcal{X}$ is proper; since $\mathcal{X}$ is qcqs, $Y_{\mathcal{X}}^{\mathrm{ad}}$ is a qcqs analytic adic space. Gluing the local stack equivalences $\vartheta_{Y_R, V}\colon (Y_R)^{\mathrm{an}} \xrightarrow{\sim} ((Y_R)^{\mathrm{ad}/V})^{\Box}$ of Proposition~\ref{prop:huber-comp} along $V \in \mathcal{B}$ (using their coherent compatibility with rational base change on $\mathcal{B}$) yields a global equivalence of analytic stacks
\[
\vartheta_Y\colon Y_{\mathcal{X}}^{\mathrm{an}} \xrightarrow{\;\sim\;} (Y_{\mathcal{X}}^{\mathrm{ad}})^{\Box}.
\]
Applying Lemma~\ref{lem:unit-compact} to the qcqs analytic adic space $Y_{\mathcal{X}}^{\mathrm{ad}}$ shows that the tensor unit $\mathcal{O}_{Y_{\mathcal{X}}^{\mathrm{an}}} \in \mathcal{C}_{\Box}(Y_{\mathcal{X}}^{\mathrm{an}})$ is compact. Now let $P \in \operatorname{Perf}(Y)$. Since $P$ is dualizable in $D_{\mathrm{qc}}(Y)$ with dual $P^{\vee} \in \operatorname{Perf}(Y)$ \cite[Tag~0FPP]{Stacks} and $\alpha_Y$ is strong symmetric monoidal, $\alpha_Y(P)$ is dualizable in $\mathcal{C}_{\Box}(Y_{\mathcal{X}}^{\mathrm{an}})$ with dual $\alpha_Y(P^{\vee})$. Because the tensor product in $\mathcal{C}_{\Box}(Y_{\mathcal{X}}^{\mathrm{an}})$ preserves colimits in each variable, for any filtered diagram $(K_\nu)$ in $\mathcal{C}_{\Box}(Y_{\mathcal{X}}^{\mathrm{an}})$ we have
\begin{align*}
\operatorname{Map}_{\mathcal{C}_{\Box}(Y_{\mathcal{X}}^{\mathrm{an}})}\!\left(\alpha_Y P, \operatorname*{colim}_{\nu} K_\nu\right)
&\simeq \operatorname{Map}_{\mathcal{C}_{\Box}(Y_{\mathcal{X}}^{\mathrm{an}})}\!\left(\mathcal{O}_{Y_{\mathcal{X}}^{\mathrm{an}}}, \operatorname*{colim}_{\nu} (\alpha_Y(P^{\vee}) \otimes K_\nu)\right) \\
&\simeq \operatorname*{colim}_{\nu} \operatorname{Map}_{\mathcal{C}_{\Box}(Y_{\mathcal{X}}^{\mathrm{an}})}(\mathcal{O}_{Y_{\mathcal{X}}^{\mathrm{an}}}, \alpha_Y(P^{\vee}) \otimes K_\nu) \\
&\simeq \operatorname*{colim}_{\nu} \operatorname{Map}_{\mathcal{C}_{\Box}(Y_{\mathcal{X}}^{\mathrm{an}})}(\alpha_Y P, K_\nu),
\end{align*}
showing that $\alpha_Y(P)$ is compact.

(3) By Proposition~\ref{prop:rel-ff}(2) and part~(1), $\alpha_Y$ restricts to a fully faithful strong symmetric monoidal functor $D_{\mathrm{pc}}(Y) \to D_{\mathrm{pc}}^{\Box}(Y_{\mathcal{X}}^{\mathrm{an}})$ (note that both subcategories are closed under derived tensor products by \cite[Tag~0DJE]{Stacks} and Lemma~\ref{lem:pc-pullback-tensor}). To prove essential surjectivity, let $C \in D_{\mathrm{pc}}^{\Box}(Y_{\mathcal{X}}^{\mathrm{an}})$.

Choose a finite affine open cover $(U_a)_{a=1}^m$ of $Y$. Because $Y$ has affine diagonal, every finite intersection $U_{a_0 \cdots a_k} := U_{a_0} \cap \dots \cap U_{a_k}$ is an affine open subscheme of $Y$. Consider the \v{C}ech descent diagram from Proposition~\ref{prop:rel-ff}:
\[
\begin{array}{ccc}
D_{\mathrm{qc}}(Y) & \xrightarrow{\;\alpha_Y\;} & \mathcal{C}_{\Box}(Y_{\mathcal{X}}^{\mathrm{alg}}) \simeq \mathcal{C}_{\Box}(Y_{\mathcal{X}}^{\mathrm{an}}) \\
\wr\Big\downarrow & & \Big\downarrow\wr \\
\displaystyle\lim_{[k] \in \Delta} \prod_{a_0, \dots, a_k} D_{\mathrm{qc}}(U_{a_0 \cdots a_k}) & \xrightarrow{\;\lim \prod \alpha_{U_{a_0 \cdots a_k}}\;} & \displaystyle\lim_{[k] \in \Delta} \prod_{a_0, \dots, a_k} \mathcal{C}_{\Box}\!\left((U_{a_0 \cdots a_k})_{\mathcal{X}}^{\mathrm{alg}}\right).
\end{array}
\]
For every simplex $[k] \in \Delta$ and every tuple $(a_0, \dots, a_k)$, the open subscheme $U_{a_0 \cdots a_k} \subset Y$ is affine, so Corollary~\ref{cor:affine-alg} yields an object $N_{a_0 \cdots a_k} \in D_{\mathrm{pc}}(U_{a_0 \cdots a_k})$ equipped with an equivalence $\alpha_{U_{a_0 \cdots a_k}}(N_{a_0 \cdots a_k}) \simeq C|_{(U_{a_0 \cdots a_k})_{\mathcal{X}}^{\mathrm{alg}}}$. By Proposition~\ref{prop:rel-ff}(1), each termwise functor $\prod \alpha_{U_{a_0 \cdots a_k}}$ is fully faithful. Applying Lemma~\ref{lem:inf-cat}(1) to the cosimplicial limit therefore lifts $C$ to a global object $N \in D_{\mathrm{qc}}(Y)$ equipped with an equivalence $\alpha_Y(N) \simeq C$, such that $N|_{U_a} \simeq N_a \in D_{\mathrm{pc}}(U_a)$ for every $a = 1, \dots, m$. Since pseudocoherence is a Zariski-local property \cite[Tag~08H5]{Stacks}, we conclude that $N \in D_{\mathrm{pc}}(Y)$.

(4) The canonical base-change morphism
\[
\mathrm{bc}_M\colon \alpha_X(\mathbf{R}f_* M) \longrightarrow \mathbf{R}f_*^{\mathrm{an}} \alpha_Y(M)
\]
is defined as the adjoint under $(f^{\mathrm{an}})^* \dashv \mathbf{R}f_*^{\mathrm{an}}$ of the composite
\[
(f^{\mathrm{an}})^* \alpha_X(\mathbf{R}f_* M) \simeq \alpha_Y(\mathbf{L}f^* \mathbf{R}f_* M) \xrightarrow{\;\alpha_Y(\varepsilon_f)\;} \alpha_Y(M),
\]
where $\varepsilon_f\colon \mathbf{L}f^* \mathbf{R}f_* \to \operatorname{id}$ is the counit of $\mathbf{L}f^* \dashv \mathbf{R}f_*$ and $(f^{\mathrm{an}})^* \alpha_X \simeq \alpha_Y \mathbf{L}f^*$ is the pullback compatibility of Proposition~\ref{prop:rel-ff}(1).

Assume first that $M \in D_{\mathrm{pc}}(Y)$. Then $\alpha_Y(M) \in D_{\mathrm{pc}}^{\Box}(Y_{\mathcal{X}}^{\mathrm{an}})$ by~(3), so Proposition~\ref{prop:global-proper} gives $\mathbf{R}f_*^{\mathrm{an}} \alpha_Y(M) \in D_{\mathrm{pc}}^{\Box}(\mathcal{X})$. By Proposition~\ref{prop:base-pc-equiv}, there exists $N \in D_{\mathrm{pc}}(X)$ equipped with an equivalence $\alpha_X(N) \simeq \mathbf{R}f_*^{\mathrm{an}} \alpha_Y(M)$. Since $\alpha_X$ is fully faithful (Theorem~\ref{thm:base-ff}), the morphism $\mathrm{bc}_M\colon \alpha_X(\mathbf{R}f_* M) \to \alpha_X(N)$ lifts uniquely to a morphism $\psi\colon \mathbf{R}f_* M \to N$ in $D_{\mathrm{qc}}(X)$.

For any perfect complex $P \in \operatorname{Perf}(X)$, compute the induced map on mapping spectra via $\alpha_X$, the adjunctions $\mathbf{L}f^* \dashv \mathbf{R}f_*$ and $(f^{\mathrm{an}})^* \dashv \mathbf{R}f_*^{\mathrm{an}}$, pullback compatibility, and full faithfulness of $\alpha_X$ and $\alpha_Y$:
\begin{align*}
\operatorname{Map}_{D_{\mathrm{qc}}(X)}(P, \mathbf{R}f_* M)
&\xrightarrow{\;\sim\;} \operatorname{Map}_{D_{\mathrm{qc}}(Y)}(\mathbf{L}f^* P, M) \\
&\xrightarrow{\;\sim\;} \operatorname{Map}_{\mathcal{C}_{\Box}(Y_{\mathcal{X}}^{\mathrm{an}})}(\alpha_Y \mathbf{L}f^* P, \alpha_Y M) \\
&\xrightarrow{\;\sim\;} \operatorname{Map}_{\mathcal{C}_{\Box}(Y_{\mathcal{X}}^{\mathrm{an}})}((f^{\mathrm{an}})^* \alpha_X P, \alpha_Y M) \\
&\xrightarrow{\;\sim\;} \operatorname{Map}_{\mathcal{C}_{\Box}(\mathcal{X})}(\alpha_X P, \mathbf{R}f_*^{\mathrm{an}} \alpha_Y M) \\
&\xrightarrow{\;\sim\;} \operatorname{Map}_{\mathcal{C}_{\Box}(\mathcal{X})}(\alpha_X P, \alpha_X N) \\
&\xleftarrow{\;\sim\;} \operatorname{Map}_{D_{\mathrm{qc}}(X)}(P, N).
\end{align*}
Chasing the definition of $\mathrm{bc}_M$ through the triangle identities verifies that this composite equivalence is precisely $\psi_*\colon \operatorname{Map}_{D_{\mathrm{qc}}(X)}(P, \mathbf{R}f_* M) \to \operatorname{Map}_{D_{\mathrm{qc}}(X)}(P, N)$. Because $X$ is qcqs, $\operatorname{Perf}(X)$ generates $D_{\mathrm{qc}}(X)$ (i.e., the mapping spectra out of $\operatorname{Perf}(X)$ are jointly conservative \cite[Tags~09IS and~09M0]{Stacks}); hence $\psi\colon \mathbf{R}f_* M \xrightarrow{\sim} N$ is an equivalence, and therefore $\mathrm{bc}_M\colon \alpha_X(\mathbf{R}f_* M) \xrightarrow{\sim} \mathbf{R}f_*^{\mathrm{an}} \alpha_Y(M)$ is an equivalence for every $M \in D_{\mathrm{pc}}(Y)$---and in particular for every $M \in \operatorname{Perf}(Y)$.

Now let $M \in D_{\mathrm{qc}}(Y)$ be arbitrary. Since $Y$ is qcqs, we may write $M \simeq \operatorname*{colim}_{\nu} P_\nu$ as a filtered colimit of perfect complexes $P_\nu \in \operatorname{Perf}(Y)$ \cite[Tag~09M0]{Stacks}. Because $f\colon Y \to X$ is qcqs, $\mathbf{R}f_*\colon D_{\mathrm{qc}}(Y) \to D_{\mathrm{qc}}(X)$ preserves arbitrary small colimits \cite[Tag~08D5]{Stacks}; likewise $\alpha_X$, $\alpha_Y$, and $\mathbf{R}f_*^{\mathrm{an}}$ all preserve arbitrary small colimits (Construction~\ref{const:alpha-X}, part~(1), and Proposition~\ref{prop:global-proper}). Passing to the filtered colimit of the equivalences $\mathrm{bc}_{P_\nu}$ yields
\[
\alpha_X(\mathbf{R}f_* M) \simeq \operatorname*{colim}_{\nu} \alpha_X(\mathbf{R}f_* P_\nu) \xrightarrow{\;\sim\;} \operatorname*{colim}_{\nu} \mathbf{R}f_*^{\mathrm{an}} \alpha_Y(P_\nu) \simeq \mathbf{R}f_*^{\mathrm{an}} \alpha_Y(M).
\]
Finally, the global-section comparison equivalence follows immediately from full faithfulness of $\alpha_Y$ applied to the structure sheaf $\mathcal{O}_Y$:
\[
\mathbf{R}\Gamma(Y, M) = \operatorname{Map}_{D_{\mathrm{qc}}(Y)}(\mathcal{O}_Y, M) \xrightarrow{\;\sim\;} \operatorname{Map}_{\mathcal{C}_{\Box}(Y_{\mathcal{X}}^{\mathrm{an}})}(\mathcal{O}_{Y_{\mathcal{X}}^{\mathrm{an}}}, \alpha_Y M) = \mathbf{R}\Gamma_{\Box}(Y_{\mathcal{X}}^{\mathrm{an}}, \alpha_Y M).
\]
\end{proof}

Before turning to classical Huber GAGA, we record the relative solid proper pushforward theorem for an arbitrary morphism between proper $X$-schemes, which will power the classical pushforward comparison in Section~\ref{sec:classical}.

\begin{corollary}\label{cor:rel-solid-pushforward}
Assume Hypothesis~($\star$), and let $g\colon Y \to Z$ be a morphism of proper $X$-schemes. Then:
\begin{enumerate}[label=(\arabic*)]
\item The solid pushforward $\mathbf{R}g_*^{\mathrm{an}}\colon \mathcal{C}_{\Box}(Y_{\mathcal{X}}^{\mathrm{an}}) \to \mathcal{C}_{\Box}(Z_{\mathcal{X}}^{\mathrm{an}})$ preserves arbitrary small colimits and maps $D_{\mathrm{pc}}^{\Box}(Y_{\mathcal{X}}^{\mathrm{an}})$ into $D_{\mathrm{pc}}^{\Box}(Z_{\mathcal{X}}^{\mathrm{an}})$.
\item For every $M \in D_{\mathrm{qc}}(Y)$, the canonical comparison morphism
\[
\alpha_Z(\mathbf{R}g_* M) \xrightarrow{\;\sim\;} \mathbf{R}g_*^{\mathrm{an}} \alpha_Y(M)
\]
is an equivalence in $\mathcal{C}_{\Box}(Z_{\mathcal{X}}^{\mathrm{an}})$, compatibly with composition of morphisms of proper $X$-schemes.
\end{enumerate}
\end{corollary}

\begin{proof}
Because $Y \to X$ and $Z \to X$ are proper, $g\colon Y \to Z$ is proper and finitely presented \cite[Tag~01W6]{Stacks}. Let $\mathcal{B}_Z$ be the basis of strongly noetherian affinoid open subsets $W = \operatorname{Spa}(B, B^+) \subset Z_{\mathcal{X}}^{\mathrm{ad}}$ such that $c_Z(W)$ is contained in an affine open subscheme $U = \operatorname{Spec} A \subset Z$ and $W$ maps into some $V = \operatorname{Spa}(R, R^+) \in \mathcal{B}$.

For each $W = \operatorname{Spa}(B, B^+) \in \mathcal{B}_Z$, set $Y_B := Y \times_Z \operatorname{Spec} B$, which is a proper finitely presented scheme over the strongly noetherian complete Tate ring $B$. We claim that the open subset $\mathcal{Y}_W := (g^{\mathrm{ad}})^{-1}(W) \subset Y_{\mathcal{X}}^{\mathrm{ad}}$ is canonically isomorphic over $W$ to Huber's relative analytification $(Y_B)^{\mathrm{ad}/W}$. Indeed, for any adic space $\mathcal{T}$ over $W$, giving a $W$-morphism $\mathcal{T} \to \mathcal{Y}_W$ is equivalent to giving a $V$-morphism $\mathcal{T} \to (Y_R)^{\mathrm{ad}/V}$ lifting $\mathcal{T} \to W \hookrightarrow (Z_R)^{\mathrm{ad}/V}$. By the universal property of $(Y_R)^{\mathrm{ad}/V}$ and $(Z_R)^{\mathrm{ad}/V}$ \cite[Proposition~3.8]{Hub94}, this is equivalent to giving a morphism of locally ringed spaces $\mathcal{T} \to Y_R$ over $Z_R$ compatible with $\mathcal{T} \to W \to U_R \subset Z_R$, which by the universal property of the fiber product $Y_B = Y_R \times_{Z_R} \operatorname{Spec} B$ is equivalent to giving a morphism of locally ringed spaces $\mathcal{T} \to Y_B$ compatible with $\mathcal{T} \to W \to \operatorname{Spec} B$, i.e., a $W$-morphism $\mathcal{T} \to (Y_B)^{\mathrm{ad}/W}$. Yoneda's lemma therefore yields a canonical $W$-isomorphism $\mathcal{Y}_W \xrightarrow{\sim} (Y_B)^{\mathrm{ad}/W}$.

Under the glued stack equivalences $\vartheta_Y\colon Y_{\mathcal{X}}^{\mathrm{an}} \xrightarrow{\sim} (Y_{\mathcal{X}}^{\mathrm{ad}})^{\Box}$ and $\vartheta_Z\colon Z_{\mathcal{X}}^{\mathrm{an}} \xrightarrow{\sim} (Z_{\mathcal{X}}^{\mathrm{ad}})^{\Box}$, the base change of $g^{\mathrm{an}}\colon Y_{\mathcal{X}}^{\mathrm{an}} \to Z_{\mathcal{X}}^{\mathrm{an}}$ along the quasi-compact open immersion $W^{\Box} \hookrightarrow (Z_{\mathcal{X}}^{\mathrm{ad}})^{\Box}$ identifies via Proposition~\ref{prop:huber-comp} with the proper morphism
\[
g_B^{\mathrm{an}}\colon (Y_B)^{\mathrm{an}} \xrightarrow{\;\sim\;} ((Y_B)^{\mathrm{ad}/W})^{\Box} \simeq \mathcal{Y}_W^{\Box} \longrightarrow W^{\Box}.
\]
Applying open base change (Lemma~\ref{lem:open-bc}) along $W^{\Box} \hookrightarrow (Z_{\mathcal{X}}^{\mathrm{ad}})^{\Box}$ yields a canonical equivalence
\[
(\mathbf{R}g_*^{\mathrm{an}} K)\big|_{W^{\Box}} \xrightarrow{\;\sim\;} \mathbf{R}(g_B)_*^{\mathrm{an}}\!\left(K|_{(Y_B)^{\mathrm{an}}}\right)
\]
for every $K \in \mathcal{C}_{\Box}(Y_{\mathcal{X}}^{\mathrm{an}})$ and every $W \in \mathcal{B}_Z$. Since restriction to $W^{\Box}$ preserves all small colimits and the family $\{(-)|_{W^{\Box}}\}_{W \in \mathcal{B}_Z}$ is jointly conservative (Proposition~\ref{prop:stack-descent}), Theorem~\ref{thm:affinoid-proper}(2) applied over each strongly noetherian Tate affinoid $W = \operatorname{Spa}(B, B^+)$ implies that $\mathbf{R}g_*^{\mathrm{an}}$ preserves arbitrary small colimits. Similarly, if $K \in D_{\mathrm{pc}}^{\Box}(Y_{\mathcal{X}}^{\mathrm{an}})$, then by Proposition~\ref{prop:huber-comp}(1) applied locally over $V \in \mathcal{B}$ we have $K|_{(Y_B)^{\mathrm{an}}} \in D_{\mathrm{pc}}^{\Box}((Y_B)^{\mathrm{an}})$, so Theorem~\ref{thm:affinoid-proper}(1) implies $(\mathbf{R}g_*^{\mathrm{an}} K)|_{W^{\Box}} \in \operatorname{Cond}_B(D_{\mathrm{pc}}(B))$ for every $W \in \mathcal{B}_Z$; by Proposition~\ref{prop:huber-comp}(1) and Proposition~\ref{prop:rel-pc-cart}, this yields $\mathbf{R}g_*^{\mathrm{an}} K \in D_{\mathrm{pc}}^{\Box}(Z_{\mathcal{X}}^{\mathrm{an}})$, proving~(1).

For~(2), we repeat the exact testing argument of Theorem~\ref{thm:solid-gaga}(4) with $Z$ in place of $X$. When $M \in D_{\mathrm{pc}}(Y)$, part~(1) gives $\mathbf{R}g_*^{\mathrm{an}} \alpha_Y(M) \in D_{\mathrm{pc}}^{\Box}(Z_{\mathcal{X}}^{\mathrm{an}})$, so Theorem~\ref{thm:solid-gaga}(3) applied to the proper $X$-scheme $Z$ provides $N \in D_{\mathrm{pc}}(Z)$ with $\alpha_Z(N) \simeq \mathbf{R}g_*^{\mathrm{an}} \alpha_Y(M)$. Testing mapping spectra out of every $P \in \operatorname{Perf}(Z)$ using $(g^{\mathrm{an}})^* \alpha_Z \simeq \alpha_Y \mathbf{L}g^*$ and full faithfulness of $\alpha_Y$ and $\alpha_Z$ shows that $\alpha_Z(\mathbf{R}g_* M) \xrightarrow{\sim} \mathbf{R}g_*^{\mathrm{an}} \alpha_Y(M)$ is an equivalence for all $M \in D_{\mathrm{pc}}(Y)$. Writing an arbitrary $M \in D_{\mathrm{qc}}(Y)$ as a filtered colimit of perfect complexes and using colimit preservation of $\mathbf{R}g_*$, $\alpha_Z$, $\alpha_Y$, and $\mathbf{R}g_*^{\mathrm{an}}$ yields the equivalence for all $M \in D_{\mathrm{qc}}(Y)$. Compatibility with composition $Y \xrightarrow{g} Z \xrightarrow{h} Z'$ follows from the functoriality of base-change mates under composition of adjoints.
\end{proof}

\section{Classical Huber GAGA and proof of Theorem~\ref{thm:main-B}}\label{sec:classical}

Having established the derived solid GAGA theorem (Theorem~\ref{thm:solid-gaga}), we now descend to the classical world of coherent sheaves, bounded coherent complexes, perfect complexes, vector bundles, and derived proper pushforwards on Huber's relative analytification $Y_{\mathcal{X}}^{\mathrm{ad}}$.

\subsection{Comparison of \texorpdfstring{$t$}{t}-structures and bounded coherent complexes}

Let $\mathcal{Z}$ be a qcqs locally strongly noetherian analytic adic space, and let $\mathcal{B}_{\mathcal{Z}}$ denote the poset of all strongly noetherian affinoid open subsets $W = \operatorname{Spa}(B_W, B_W^+) \subset \mathcal{Z}$, ordered by rational inclusions. We denote by $D_{\mathrm{pc}}^{\Box}(\mathcal{Z}^{\Box}) \subset \mathcal{C}_{\Box}(\mathcal{Z})$ the full subcategory of objects $C$ such that $C|_{W^{\Box}} \in \operatorname{Cond}_{B_W}(D_{\mathrm{pc}}(B_W))$ for every $W \in \mathcal{B}_{\mathcal{Z}}$; by the exact same argument as Proposition~\ref{prop:base-pc-cart}, restriction yields an equivalence
\[
D_{\mathrm{pc}}^{\Box}(\mathcal{Z}^{\Box}) \xrightarrow{\;\sim\;} \operatorname{Cart}_{W \in \mathcal{B}_{\mathcal{Z}}} D_{\mathrm{pc}}(B_W).
\]
Since every rational localization $B_W \to B_{W'}$ is flat \cite[Lemma~2.2.6]{KL19}, the ordinary $t$-structures on $D_{\mathrm{pc}}(B_W)$ glue to a \emph{chartwise $t$-structure} on $D_{\mathrm{pc}}^{\Box}(\mathcal{Z}^{\Box})$, whose bounded full subcategory we denote by $D_{\mathrm{pc}}^{\Box}(\mathcal{Z}^{\Box})^b$ and whose heart identifies via Kiehl's theorem \cite[Theorem~4.2]{Zav25} with
\[
D_{\mathrm{pc}}^{\Box}(\mathcal{Z}^{\Box})^{\heartsuit} \simeq \operatorname{Cart}_{W \in \mathcal{B}_{\mathcal{Z}}} \operatorname{Mod}_{\mathrm{fg}}(B_W) \simeq \operatorname{Coh}(\mathcal{Z}).
\]

\begin{proposition}\label{prop:adic-t-struct}
Assume Hypothesis~($\star$), and let $f\colon Y \to X$ be a proper morphism. Under the glued stack equivalence $\vartheta_Y\colon Y_{\mathcal{X}}^{\mathrm{an}} \xrightarrow{\sim} (Y_{\mathcal{X}}^{\mathrm{ad}})^{\Box}$:
\begin{enumerate}[label=(\arabic*)]
\item $D_{\mathrm{pc}}^{\Box}(Y_{\mathcal{X}}^{\mathrm{an}})$ identifies identically with $D_{\mathrm{pc}}^{\Box}((Y_{\mathcal{X}}^{\mathrm{ad}})^{\Box})$.
\item The solid GAGA equivalence $\alpha_Y\colon D_{\mathrm{pc}}(Y) \xrightarrow{\sim} D_{\mathrm{pc}}^{\Box}(Y_{\mathcal{X}}^{\mathrm{an}})$ is $t$-exact with respect to the standard $t$-structure on $D_{\mathrm{pc}}(Y)$ and the chartwise $t$-structure on $D_{\mathrm{pc}}^{\Box}((Y_{\mathcal{X}}^{\mathrm{ad}})^{\Box})$. In particular, the transported and chartwise $t$-structures coincide, and $\alpha_Y$ restricts to equivalences
\[
\operatorname{Coh}(Y) \xrightarrow{\;\sim\;} D_{\mathrm{pc}}^{\Box}((Y_{\mathcal{X}}^{\mathrm{ad}})^{\Box})^{\heartsuit} \simeq \operatorname{Coh}(Y_{\mathcal{X}}^{\mathrm{ad}}), \qquad
D_{\mathrm{coh}}^b(Y) \xrightarrow{\;\sim\;} D_{\mathrm{pc}}^{\Box}((Y_{\mathcal{X}}^{\mathrm{ad}})^{\Box})^b.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(1) By Proposition~\ref{prop:rel-pc-cart}, an object $C \in \mathcal{C}_{\Box}(Y_{\mathcal{X}}^{\mathrm{an}})$ lies in $D_{\mathrm{pc}}^{\Box}(Y_{\mathcal{X}}^{\mathrm{an}})$ if and only if $C|_{(Y_R)^{\mathrm{an}}} \in D_{\mathrm{pc}}^{\Box}((Y_R)^{\mathrm{an}})$ for every $V = \operatorname{Spa}(R, R^+) \in \mathcal{B}$. By Proposition~\ref{prop:huber-comp}(1), this holds if and only if $C|_{W^{\Box}} \in \operatorname{Cond}_{B_W}(D_{\mathrm{pc}}(B_W))$ for every strongly noetherian affinoid $W = \operatorname{Spa}(B_W, B_W^+) \subset (Y_R)^{\mathrm{ad}/V}$ and every $V \in \mathcal{B}$. Since any strongly noetherian affinoid $W \subset Y_{\mathcal{X}}^{\mathrm{ad}}$ can be covered by finitely many rational subdomains each lying over some $V \in \mathcal{B}$, rational descent of nuclearity and pseudocompactness \cite[Theorem~5.42]{And21} shows that this condition is equivalent to membership in $D_{\mathrm{pc}}^{\Box}((Y_{\mathcal{X}}^{\mathrm{ad}})^{\Box})$.

(2) Let $\mathcal{B}_Y \subset \mathcal{B}_{Y_{\mathcal{X}}^{\mathrm{ad}}}$ be the sub-basis of strongly noetherian affinoid opens $W = \operatorname{Spa}(B_W, B_W^+) \subset Y_{\mathcal{X}}^{\mathrm{ad}}$ such that $W$ maps into some $V = \operatorname{Spa}(R, R^+) \in \mathcal{B}$ (with $\lambda(V) \subset W_0 = \operatorname{Spec} A_0 \subset X$) and $c_Y(W)$ is contained in an affine open subscheme $U = \operatorname{Spec} A \subset Y \times_X W_0$. Since $\mathcal{B}_Y$ is a basis of strongly noetherian affinoids for $Y_{\mathcal{X}}^{\mathrm{ad}}$ and rational localizations are flat, the chartwise $t$-structure on $D_{\mathrm{pc}}^{\Box}((Y_{\mathcal{X}}^{\mathrm{ad}})^{\Box})$ is completely determined by the affinoid representatives on $W \in \mathcal{B}_Y$.

Fix $W = \operatorname{Spa}(B_W, B_W^+) \in \mathcal{B}_Y$ as above, and let $M \in D_{\mathrm{pc}}(Y)$. Put $U_R := U \times_{W_0} \operatorname{Spec} R = \operatorname{Spec}(A \otimes_{A_0} R)$. By Proposition~\ref{prop:huber-comp}(2) and Construction~\ref{const:alpha-X}, the restriction of $\alpha_Y(M)$ to $W^{\Box}$ is given by
\[
\alpha_Y(M)\big|_{W^{\Box}} \simeq \operatorname{Cond}_{B_W}\!\left(B_W \otimes_{A \otimes_{A_0} R}^{\mathbf{L}} \left((A \otimes_{A_0} R) \otimes_A^{\mathbf{L}} \mathbf{R}\Gamma(U, M|_U)\right)\right) \simeq \operatorname{Cond}_{B_W}\!\left(B_W \otimes_A^{\mathbf{L}} \mathbf{R}\Gamma(U, M|_U)\right).
\]
We check that the ring homomorphism $A \to B_W$ is flat: it factors as
\[
A \longrightarrow A \otimes_{A_0} R \longrightarrow B_W.
\]
The first map is flat because $A_0 \to R$ is flat (Lemma~\ref{lem:chart-flat}); the second map is flat by the exact argument in Lemma~\ref{lem:affinoid-fpqc} (since $c_{Y_R/V}|_W\colon W \to U_R$ is flat on local rings by \cite[Lemma~6.7]{Zav25} and $\Gamma(W, -)\colon \operatorname{Coh}(W) \xrightarrow{\sim} \operatorname{Mod}_{\mathrm{fg}}(B_W)$ is exact). Consequently, $A \to B_W$ is flat, so derived scalar extension $B_W \otimes_A^{\mathbf{L}} (-)\colon D_{\mathrm{pc}}(A) \to D_{\mathrm{pc}}(B_W)$ is $t$-exact!

Thus, if $M \in D_{\mathrm{pc}}(Y)^{\le 0}$ (resp.\ $M \in D_{\mathrm{pc}}(Y)^{\ge 0}$), then for every $W \in \mathcal{B}_Y$ the affinoid representative $B_W \otimes_A^{\mathbf{L}} \mathbf{R}\Gamma(U, M|_U)$ lies in $D_{\mathrm{pc}}(B_W)^{\le 0}$ (resp.\ $D_{\mathrm{pc}}(B_W)^{\ge 0}$). This proves that $\alpha_Y\colon D_{\mathrm{pc}}(Y) \to D_{\mathrm{pc}}^{\Box}((Y_{\mathcal{X}}^{\mathrm{ad}})^{\Box})$ is $t$-exact. Because $\alpha_Y$ is an equivalence of stable $\infty$-categories (Theorem~\ref{thm:solid-gaga}(3)), a $t$-exact equivalence necessarily identifies the two $t$-structures identically, and therefore induces equivalences on hearts and bounded subcategories.
\end{proof}

Next, we identify $D_{\mathrm{pc}}^{\Box}(\mathcal{Z}^{\Box})^b$ directly with the classical bounded coherent derived category $D_{\mathrm{coh}}^b(\mathcal{Z}) \subset D(\mathcal{O}_{\mathcal{Z}})$ for any qcqs locally strongly noetherian analytic adic space $\mathcal{Z}$.

\begin{proposition}\label{prop:glued-beta}
Let $\mathcal{Z}$ be a qcqs locally strongly noetherian analytic adic space.
\begin{enumerate}[label=(\arabic*)]
\item There is a canonical $t$-exact symmetric monoidal equivalence
\[
\beta_{\mathcal{Z}}^b\colon D_{\mathrm{coh}}^b(\mathcal{Z}) \xrightarrow{\;\sim\;} D_{\mathrm{pc}}^{\Box}(\mathcal{Z}^{\Box})^b,
\]
functorial with respect to flat pullbacks along open immersions and restricting on hearts to the canonical identification $\beta_{\mathcal{Z}}^{\heartsuit}\colon \operatorname{Coh}(\mathcal{Z}) \xrightarrow{\sim} D_{\mathrm{pc}}^{\Box}(\mathcal{Z}^{\Box})^{\heartsuit}$.
\item For every $\mathcal{K} \in D_{\mathrm{coh}}^b(\mathcal{Z})$, there is a natural equivalence
\[
\mathbf{R}\Gamma_{\mathrm{ad}}(\mathcal{Z}, \mathcal{K}) \xrightarrow{\;\sim\;} \mathbf{R}\Gamma_{\Box}(\mathcal{Z}^{\Box}, \beta_{\mathcal{Z}}^b \mathcal{K}).
\]
\item Under Hypothesis~($\star$), if $f\colon Y \to X$ is proper and $\mathcal{Z} = Y_{\mathcal{X}}^{\mathrm{ad}}$, then there is a canonical equivalence of symmetric monoidal functors
\[
\beta_{Y_{\mathcal{X}}^{\mathrm{ad}}}^b \circ \mathbf{L}c_Y^* \simeq \alpha_Y\big|_{D_{\mathrm{coh}}^b(Y)}\colon D_{\mathrm{coh}}^b(Y) \longrightarrow D_{\mathrm{pc}}^{\Box}((Y_{\mathcal{X}}^{\mathrm{ad}})^{\Box})^b.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
We establish~(1) and~(2) first in the strongly noetherian affinoid case, and then pass to an arbitrary qcqs locally strongly noetherian $\mathcal{Z}$ by finite open-cover descent.

\emph{Step 1: The affinoid case.} Suppose $\mathcal{Z} = W = \operatorname{Spa}(B, B^+)$ is a strongly noetherian Tate affinoid. Consider the canonical morphism of locally ringed spaces $\pi_W\colon (W, \mathcal{O}_W) \to (\operatorname{Spec} B, \mathcal{O}_{\operatorname{Spec} B})$, which is flat on all stalks by \cite[Lemma~6.7]{Zav25}. Derived pullback defines an exact, $t$-exact, strong symmetric monoidal functor
\[
L_W := \mathbf{L}\pi_W^*\colon D_{\mathrm{coh}}^b(B) \longrightarrow D_{\mathrm{coh}}^b(W)
\]
with right adjoint $\mathbf{R}\Gamma_{\mathrm{ad}}(W, -)$. We claim that $L_W$ is an equivalence with quasi-inverse $\mathbf{R}\Gamma_{\mathrm{ad}}(W, -)$.

First, let $P \in D_{\mathrm{coh}}^b(B)^{[a,b]}$. We show by induction on the amplitude $b - a \ge 0$ that the unit morphism $P \to \mathbf{R}\Gamma_{\mathrm{ad}}(W, L_W P)$ is an equivalence. When $b - a = 0$, $P \simeq M[-a]$ for a finitely generated $B$-module $M$, so $L_W P \simeq \widetilde{M}[-a]$ where $\widetilde{M} = \pi_W^* M \in \operatorname{Coh}(W)$; by Kiehl's theorem and affinoid acyclicity on strongly noetherian affinoids \cite[Theorem~4.2]{Zav25}, $H^j(W, \widetilde{M}) = 0$ for all $j > 0$ and $H^0(W, \widetilde{M}) \simeq M$, proving the base case. For $b > a$, apply $\mathbf{R}\Gamma_{\mathrm{ad}}(W, L_W(-))$ to the truncation fiber sequence $\tau_{\le b-1} P \to P \to H^b(P)[-b]$; the five lemma yields $P \xrightarrow{\sim} \mathbf{R}\Gamma_{\mathrm{ad}}(W, L_W P)$. Because the unit of $L_W \dashv \mathbf{R}\Gamma_{\mathrm{ad}}(W, -)$ is an equivalence on $D_{\mathrm{coh}}^b(B)$, $L_W$ is fully faithful!

Second, we prove essential surjectivity of $L_W\colon D_{\mathrm{coh}}^b(B) \to D_{\mathrm{coh}}^b(W)$ by induction on the amplitude $b - a \ge 0$ of $\mathcal{K} \in D_{\mathrm{coh}}^b(W)^{[a,b]}$. When $b - a = 0$, $\mathcal{K}[a] \in \operatorname{Coh}(W)$ lies in the essential image of $L_W^{\heartsuit}\colon \operatorname{Mod}_{\mathrm{fg}}(B) \xrightarrow{\sim} \operatorname{Coh}(W)$ \cite[Theorem~4.2]{Zav25}. For $b > a$, write $\mathcal{K} \simeq \operatorname{fib}(\delta)$ for the connecting morphism $\delta\colon \mathcal{H}^b(\mathcal{K})[-b] \to (\tau_{\le b-1} \mathcal{K})[1]$ in $D_{\mathrm{coh}}^b(W)$. By the induction hypothesis and the base case, both source and target of $\delta$ lie in the essential image of $L_W$; since $L_W$ is fully faithful, $\delta$ lifts uniquely to a morphism $d$ in $D_{\mathrm{coh}}^b(B)$, and $L_W(\operatorname{fib}(d)) \simeq \mathcal{K}$.

Thus $\mathbf{R}\Gamma_{\mathrm{ad}}(W, -)\colon D_{\mathrm{coh}}^b(W) \xrightarrow{\sim} D_{\mathrm{coh}}^b(B)$ is a $t$-exact symmetric monoidal equivalence. Composing with $\operatorname{Cond}_B\colon D_{\mathrm{coh}}^b(B) \xrightarrow{\sim} D_{\mathrm{pc}}^{\Box}(W^{\Box})^b$ yields the desired $t$-exact symmetric monoidal equivalence
\[
\beta_W^b := \operatorname{Cond}_B \circ \mathbf{R}\Gamma_{\mathrm{ad}}(W, -)\colon D_{\mathrm{coh}}^b(W) \xrightarrow{\;\sim\;} D_{\mathrm{pc}}^{\Box}(W^{\Box})^b.
\]
Moreover, for any $\mathcal{K} \in D_{\mathrm{coh}}^b(W)$, full faithfulness of $\operatorname{Cond}_B$ \cite[Theorem~5.9]{And21} gives a natural equivalence
\[
\mathbf{R}\Gamma_{\Box}(W^{\Box}, \beta_W^b \mathcal{K}) = \operatorname{Map}_{D_{\Box}(B, B^+)}(\operatorname{Cond}_B(B), \operatorname{Cond}_B(\mathbf{R}\Gamma_{\mathrm{ad}}(W, \mathcal{K}))) \simeq \mathbf{R}\Gamma_{\mathrm{ad}}(W, \mathcal{K}),
\]
and for every rational inclusion $W' = \operatorname{Spa}(B', {B'}^{+}) \hookrightarrow W$, flatness of $B \to B'$ and \cite[Lemma~5.10]{And21} identify $\beta_{W'}^b(\mathcal{K}|_{W'})$ canonically with $(\beta_W^b \mathcal{K})|_{(W')^{\Box}}$.

\emph{Step 2: Descent to general qcqs $\mathcal{Z}$.} Let $\mathcal{Z}$ be an arbitrary qcqs locally strongly noetherian analytic adic space. Because every object $\mathcal{K} \in D_{\mathrm{coh}}^b(\mathcal{Z})$ restricts on each $W \in \mathcal{B}_{\mathcal{Z}}$ to $D_{\mathrm{coh}}^b(W)$, the affinoid equivalences $\beta_W^b$ assemble into a $t$-exact strong symmetric monoidal functor
\[
\beta_{\mathcal{Z}}^b\colon D_{\mathrm{coh}}^b(\mathcal{Z}) \longrightarrow \lim_{W \in \mathcal{B}_{\mathcal{Z}}^{\mathrm{op}}} D_{\mathrm{coh}}^b(W) \xrightarrow{\;\sim\;} \lim_{W \in \mathcal{B}_{\mathcal{Z}}^{\mathrm{op}}} D_{\mathrm{pc}}^{\Box}(W^{\Box})^b.
\]
Notice first that because $\mathcal{Z}$ is quasi-compact, it admits a finite affinoid cover $\mathcal{Z} = \bigcup_{i=1}^r W_i$ with $W_i \in \mathcal{B}_{\mathcal{Z}}$; therefore an object of $D_{\mathrm{pc}}^{\Box}(\mathcal{Z}^{\Box})$ is uniformly bounded across all $W \in \mathcal{B}_{\mathcal{Z}}$ if and only if its restriction to each $W_i$ is bounded, so the target of $\beta_{\mathcal{Z}}^b$ is precisely $D_{\mathrm{pc}}^{\Box}(\mathcal{Z}^{\Box})^b$.

We next verify~(2) and full faithfulness of $\beta_{\mathcal{Z}}^b$. Cover each quasi-compact intersection $W_I = \bigcap_{i \in I} W_i$ ($I \in P_r$) by finitely many rational subdomains $W_{I,1}, \dots, W_{I,m_I}$ of some $W_{i_0}$ ($i_0 \in I$), so that every intersection $W_{I,J}$ belongs to $\mathcal{B}_{\mathcal{Z}}$ (as in Lemma~\ref{lem:unit-compact}). For any $\mathcal{K} \in D_{\mathrm{coh}}^b(\mathcal{Z})$, both $\mathcal{K}$ and $\beta_{\mathcal{Z}}^b(\mathcal{K})$ satisfy iterated finite open-cover descent on $(W_i)$ and $(W_{I,j})$ (for $\mathcal{K} \in D^+(\mathcal{O}_{\mathcal{Z}})$ by finite open descent of hypercohomology \cite[Tag~08BZ]{Stacks}, and for $\beta_{\mathcal{Z}}^b \mathcal{K}$ by Proposition~\ref{prop:finite-descent}). Passing to the iterated finite limit of the affinoid equivalences $\mathbf{R}\Gamma_{\mathrm{ad}}(W_{I,J}, \mathcal{K}) \xrightarrow{\sim} \mathbf{R}\Gamma_{\Box}(W_{I,J}^{\Box}, \beta_{W_{I,J}}^b(\mathcal{K}|_{W_{I,J}}))$ from Step~1 immediately establishes~(2):
\[
\mathbf{R}\Gamma_{\mathrm{ad}}(\mathcal{Z}, \mathcal{K}) \simeq \lim_{I \in P_r} \lim_{J \in P_{m_I}} \mathbf{R}\Gamma_{\mathrm{ad}}(W_{I,J}, \mathcal{K}) \xrightarrow{\;\sim\;} \lim_{I \in P_r} \lim_{J \in P_{m_I}} \mathbf{R}\Gamma_{\Box}(W_{I,J}^{\Box}, \beta_{\mathcal{Z}}^b \mathcal{K}) \simeq \mathbf{R}\Gamma_{\Box}(\mathcal{Z}^{\Box}, \beta_{\mathcal{Z}}^b \mathcal{K}).
\]
To prove full faithfulness of $\beta_{\mathcal{Z}}^b$, let $\mathcal{K}, \mathcal{L} \in D_{\mathrm{coh}}^b(\mathcal{Z})$, say with $\mathcal{K} \in D^{\le b}$ and $\mathcal{L} \in D^{\ge a}$. On every $W = \operatorname{Spa}(B, B^+) \in \mathcal{B}_{\mathcal{Z}}$, $\mathcal{K}|_W \simeq L_W(P)$ for $P \in D_{\mathrm{coh}}^b(B)^{\le b}$, which admits a resolution $F^\bullet \xrightarrow{\sim} P$ by finitely generated free $B$-modules with $F^k = 0$ for $k > b$. Computing $\mathbf{R}\mathcal{H}om_{\mathcal{O}_W}(\mathcal{K}|_W, \mathcal{L}|_W)$ via $L_W(F^\bullet)$ shows that $\mathbf{R}\mathcal{H}om_{\mathcal{O}_{\mathcal{Z}}}(\mathcal{K}, \mathcal{L})$ is bounded below (concentrated in degrees $\ge a - b$). Consequently, $\operatorname{Map}_{D(\mathcal{O}_{\mathcal{Z}})}(\mathcal{K}, \mathcal{L}) = \mathbf{R}\Gamma_{\mathrm{ad}}(\mathcal{Z}, \mathbf{R}\mathcal{H}om_{\mathcal{O}_{\mathcal{Z}}}(\mathcal{K}, \mathcal{L}))$ satisfies finite open-cover descent on $(W_i)$ and $(W_{I,j})$:
\begin{align*}
\operatorname{Map}_{D(\mathcal{O}_{\mathcal{Z}})}(\mathcal{K}, \mathcal{L})
&\simeq \lim_{I \in P_r} \lim_{J \in P_{m_I}} \operatorname{Map}_{D(\mathcal{O}_{W_{I,J}})}(\mathcal{K}|_{W_{I,J}}, \mathcal{L}|_{W_{I,J}}) \\
&\xrightarrow{\;\sim\;} \lim_{I \in P_r} \lim_{J \in P_{m_I}} \operatorname{Map}_{\mathcal{C}_{\Box}(W_{I,J}^{\Box})}(\beta_{\mathcal{Z}}^b(\mathcal{K})|_{W_{I,J}^{\Box}}, \beta_{\mathcal{Z}}^b(\mathcal{L})|_{W_{I,J}^{\Box}}) \\
&\simeq \operatorname{Map}_{\mathcal{C}_{\Box}(\mathcal{Z})}(\beta_{\mathcal{Z}}^b \mathcal{K}, \beta_{\mathcal{Z}}^b \mathcal{L}),
\end{align*}
where the middle equivalence is the affinoid equivalence of Step~1 and the last equivalence is Proposition~\ref{prop:finite-descent}. Thus $\beta_{\mathcal{Z}}^b$ is fully faithful!

For essential surjectivity of $\beta_{\mathcal{Z}}^b$, let $C \in D_{\mathrm{pc}}^{\Box}(\mathcal{Z}^{\Box})^{[a,b]}$. We induct on the amplitude $b - a \ge 0$. When $b - a = 0$, $C[a] \in D_{\mathrm{pc}}^{\Box}(\mathcal{Z}^{\Box})^{\heartsuit} \simeq \operatorname{Coh}(\mathcal{Z})$ lies in the essential image of $\beta_{\mathcal{Z}}^{\heartsuit}$ by Kiehl's gluing theorem \cite[Theorem~4.2]{Zav25}. For $b > a$, write $C \simeq \operatorname{fib}(\delta)$ for the connecting morphism $\delta\colon \mathcal{H}^b(C)[-b] \to (\tau_{\le b-1} C)[1]$ in $D_{\mathrm{pc}}^{\Box}(\mathcal{Z}^{\Box})^b$. By the induction hypothesis and the base case, both source and target of $\delta$ lift along $\beta_{\mathcal{Z}}^b$ to objects in $D_{\mathrm{coh}}^b(\mathcal{Z})$. Full faithfulness of $\beta_{\mathcal{Z}}^b$ lifts $\delta$ to a morphism $d$ in $D_{\mathrm{coh}}^b(\mathcal{Z})$, and exactness of $\beta_{\mathcal{Z}}^b$ gives $\beta_{\mathcal{Z}}^b(\operatorname{fib}(d)) \simeq C$. This completes the proof of~(1) and~(2).

\emph{Step 3: Compatibility with $\mathbf{L}c_Y^*$.} Assume Hypothesis~($\star$), let $f\colon Y \to X$ be proper, and let $\mathcal{Z} = Y_{\mathcal{X}}^{\mathrm{ad}}$. By Proposition~\ref{prop:huber-rel}, $c_Y\colon Y_{\mathcal{X}}^{\mathrm{ad}} \to Y$ is flat on local rings, so $\mathbf{L}c_Y^*$ is $t$-exact and maps $D_{\mathrm{coh}}^b(Y)$ into $D_{\mathrm{coh}}^b(Y_{\mathcal{X}}^{\mathrm{ad}})$. To construct a canonical equivalence $\beta_{Y_{\mathcal{X}}^{\mathrm{ad}}}^b \circ \mathbf{L}c_Y^* \simeq \alpha_Y|_{D_{\mathrm{coh}}^b(Y)}$, it suffices by Proposition~\ref{prop:adic-t-struct}(1) and Proposition~\ref{prop:stack-descent} to identify their restrictions to every chart $W = \operatorname{Spa}(B_W, B_W^+) \in \mathcal{B}_Y$ coherently under rational localization.

Fix $W = \operatorname{Spa}(B_W, B_W^+) \in \mathcal{B}_Y$ with $c_Y(W) \subset U = \operatorname{Spec} A \subset Y$ and let $M \in D_{\mathrm{coh}}^b(Y)$. Set $M_A := \mathbf{R}\Gamma(U, M|_U) \in D_{\mathrm{coh}}^b(A)$. On the one hand, as shown in the proof of Proposition~\ref{prop:adic-t-struct}(2), we have
\[
\alpha_Y(M)\big|_{W^{\Box}} \simeq \operatorname{Cond}_{B_W}\!\left(B_W \otimes_A^{\mathbf{L}} M_A\right).
\]
On the other hand, the morphism $c_Y|_W\colon W \to U = \operatorname{Spec} A$ factors canonically through $\pi_W\colon W \to \operatorname{Spec} B_W \to \operatorname{Spec} A$, so
\[
(\mathbf{L}c_Y^* M)\big|_W \simeq \mathbf{L}\pi_W^*\!\left(B_W \otimes_A^{\mathbf{L}} M_A\right) = L_W\!\left(B_W \otimes_A^{\mathbf{L}} M_A\right).
\]
Applying $\beta_W^b = \operatorname{Cond}_{B_W} \circ \mathbf{R}\Gamma_{\mathrm{ad}}(W, -)$ and the equivalence $\mathbf{R}\Gamma_{\mathrm{ad}}(W, L_W(-)) \simeq \operatorname{id}$ of Step~1 therefore yields
\[
\left(\beta_{Y_{\mathcal{X}}^{\mathrm{ad}}}^b(\mathbf{L}c_Y^* M)\right)\Big|_{W^{\Box}} \simeq \beta_W^b\!\left(L_W(B_W \otimes_A^{\mathbf{L}} M_A)\right) \simeq \operatorname{Cond}_{B_W}\!\left(B_W \otimes_A^{\mathbf{L}} M_A\right) \simeq \alpha_Y(M)\big|_{W^{\Box}},
\]
functorially in $M$ and coherently compatible with rational localization $W' \hookrightarrow W$ in $\mathcal{B}_Y$. Gluing along $\mathcal{B}_Y$ yields~(3).
\end{proof}

\subsection{Coherent sheaves, vector bundles, and perfect complexes}

Combining Theorem~\ref{thm:solid-gaga}, Proposition~\ref{prop:adic-t-struct}, and Proposition~\ref{prop:glued-beta} immediately yields the classical GAGA equivalences on all four standard categories of sheaves and complexes.

\begin{corollary}\label{cor:classical-cats}
Assume Hypothesis~($\star$), and let $f\colon Y \to X$ be a proper morphism. Relative Huber analytification $c_Y\colon Y_{\mathcal{X}}^{\mathrm{ad}} \to Y$ induces canonical symmetric monoidal equivalences
\begin{align*}
c_Y^*\colon \operatorname{Coh}(Y) &\xrightarrow{\;\sim\;} \operatorname{Coh}(Y_{\mathcal{X}}^{\mathrm{ad}}), &
\mathbf{L}c_Y^*\colon D_{\mathrm{coh}}^b(Y) &\xrightarrow{\;\sim\;} D_{\mathrm{coh}}^b(Y_{\mathcal{X}}^{\mathrm{ad}}), \\
\mathbf{L}c_Y^*\colon \operatorname{Perf}(Y) &\xrightarrow{\;\sim\;} \operatorname{Perf}(Y_{\mathcal{X}}^{\mathrm{ad}}), &
c_Y^*\colon \operatorname{Vect}(Y) &\xrightarrow{\;\sim\;} \operatorname{Vect}(Y_{\mathcal{X}}^{\mathrm{ad}}),
\end{align*}
where the coherent equivalence is exact.
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:glued-beta}(3), $\mathbf{L}c_Y^*\colon D_{\mathrm{coh}}^b(Y) \to D_{\mathrm{coh}}^b(Y_{\mathcal{X}}^{\mathrm{ad}})$ factors as the composite of the $t$-exact symmetric monoidal equivalence $\alpha_Y|_{D_{\mathrm{coh}}^b(Y)}\colon D_{\mathrm{coh}}^b(Y) \xrightarrow{\sim} D_{\mathrm{pc}}^{\Box}((Y_{\mathcal{X}}^{\mathrm{ad}})^{\Box})^b$ (Proposition~\ref{prop:adic-t-struct}(2)) and the inverse of the $t$-exact symmetric monoidal equivalence $\beta_{Y_{\mathcal{X}}^{\mathrm{ad}}}^b\colon D_{\mathrm{coh}}^b(Y_{\mathcal{X}}^{\mathrm{ad}}) \xrightarrow{\sim} D_{\mathrm{pc}}^{\Box}((Y_{\mathcal{X}}^{\mathrm{ad}})^{\Box})^b$ (Proposition~\ref{prop:glued-beta}(1)). Consequently, $\mathbf{L}c_Y^*$ is a $t$-exact symmetric monoidal equivalence $D_{\mathrm{coh}}^b(Y) \xrightarrow{\sim} D_{\mathrm{coh}}^b(Y_{\mathcal{X}}^{\mathrm{ad}})$, and restricting to hearts yields the exact symmetric monoidal equivalence $c_Y^*\colon \operatorname{Coh}(Y) \xrightarrow{\sim} \operatorname{Coh}(Y_{\mathcal{X}}^{\mathrm{ad}})$.

To deduce the equivalence on perfect complexes, we verify that on any noetherian scheme $T$ and on any qcqs locally strongly noetherian analytic adic space $\mathcal{Z}$, the full subcategory $\operatorname{Perf} \subset D_{\mathrm{coh}}^b$ coincides with the full subcategory of dualizable objects in the symmetric monoidal $\infty$-category $D_{\mathrm{coh}}^b$. For the noetherian scheme $T$, every dualizable object of $D_{\mathrm{coh}}^b(T)$ is dualizable in $D_{\mathrm{qc}}(T)$ (as the inclusion $D_{\mathrm{coh}}^b(T) \hookrightarrow D_{\mathrm{qc}}(T)$ is strong symmetric monoidal), hence belongs to $\operatorname{Perf}(T)$ \cite[Tag~0FPP]{Stacks}; conversely, every $P \in \operatorname{Perf}(T)$ is dualizable in $D_{\mathrm{qc}}(T)$ with dual $P^{\vee} \in \operatorname{Perf}(T) \subset D_{\mathrm{coh}}^b(T)$. For the qcqs locally strongly noetherian adic space $\mathcal{Z}$, any $P \in \operatorname{Perf}(\mathcal{Z})$ is locally a bounded complex of finite free $\mathcal{O}_{\mathcal{Z}}$-modules and hence is dualizable in $D(\mathcal{O}_{\mathcal{Z}})$ with dual $P^{\vee} \in \operatorname{Perf}(\mathcal{Z}) \subset D_{\mathrm{coh}}^b(\mathcal{Z})$. Conversely, suppose $\mathcal{K} \in D_{\mathrm{coh}}^b(\mathcal{Z})$ is dualizable in $D_{\mathrm{coh}}^b(\mathcal{Z})$. For every strongly noetherian affinoid open $W = \operatorname{Spa}(B, B^+) \subset \mathcal{Z}$, the restriction functor $D_{\mathrm{coh}}^b(\mathcal{Z}) \to D_{\mathrm{coh}}^b(W) \simeq D_{\mathrm{coh}}^b(B)$ is strong symmetric monoidal, so $\mathbf{R}\Gamma_{\mathrm{ad}}(W, \mathcal{K})$ is dualizable in $D_{\mathrm{coh}}^b(B) \subset D(B)$ and therefore lies in $\operatorname{Perf}(B)$ \cite[Tag~0FPP]{Stacks}. Applying the strong symmetric monoidal equivalence $L_W\colon D_{\mathrm{coh}}^b(B) \xrightarrow{\sim} D_{\mathrm{coh}}^b(W)$ shows that $\mathcal{K}|_W \in \operatorname{Perf}(W)$ for every $W \in \mathcal{B}_{\mathcal{Z}}$, hence $\mathcal{K} \in \operatorname{Perf}(\mathcal{Z})$. Since $\mathbf{L}c_Y^*\colon D_{\mathrm{coh}}^b(Y) \xrightarrow{\sim} D_{\mathrm{coh}}^b(Y_{\mathcal{X}}^{\mathrm{ad}})$ is a symmetric monoidal equivalence, it restricts to an equivalence on dualizable objects: $\operatorname{Perf}(Y) \xrightarrow{\sim} \operatorname{Perf}(Y_{\mathcal{X}}^{\mathrm{ad}})$.

Finally, to deduce the equivalence on vector bundles, we observe that on any locally ringed space $(\mathcal{S}, \mathcal{O}_{\mathcal{S}})$ where $\operatorname{Coh}(\mathcal{S})$ is closed under tensor products (in particular on $Y$ and on $Y_{\mathcal{X}}^{\mathrm{ad}}$), an object $\mathcal{E} \in \operatorname{Coh}(\mathcal{S})$ is locally free of finite rank if and only if $\mathcal{E}$ is dualizable in the symmetric monoidal abelian category $(\operatorname{Coh}(\mathcal{S}), \otimes_{\mathcal{O}_{\mathcal{S}}}, \mathcal{O}_{\mathcal{S}})$. Indeed, any finite locally free sheaf $\mathcal{E}$ is dualizable with dual $\mathcal{E}^{\vee} = \mathcal{H}om_{\mathcal{O}_{\mathcal{S}}}(\mathcal{E}, \mathcal{O}_{\mathcal{S}}) \in \operatorname{Vect}(\mathcal{S})$. Conversely, if $\mathcal{E} \in \operatorname{Coh}(\mathcal{S})$ admits a dual $\mathcal{E}^{\vee} \in \operatorname{Coh}(\mathcal{S})$ with evaluation and coevaluation morphisms satisfying the triangle identities, then for every point $s \in \mathcal{S}$ the stalk $\mathcal{E}_s$ is a dualizable module over the local ring $\mathcal{O}_{\mathcal{S}, s}$, hence finitely generated projective, hence free of finite rank over $\mathcal{O}_{\mathcal{S}, s}$; since $\mathcal{E}$ is coherent (in particular finitely presented), a basis of $\mathcal{E}_s$ lifts to an isomorphism $\mathcal{O}_U^{\oplus n} \xrightarrow{\sim} \mathcal{E}|_U$ on an open neighborhood $U$ of $s$ \cite[Tag~01B4]{Stacks}. Because $c_Y^*\colon \operatorname{Coh}(Y) \xrightarrow{\sim} \operatorname{Coh}(Y_{\mathcal{X}}^{\mathrm{ad}})$ is a symmetric monoidal equivalence, it restricts to an equivalence on dualizable objects: $\operatorname{Vect}(Y) \xrightarrow{\sim} \operatorname{Vect}(Y_{\mathcal{X}}^{\mathrm{ad}})$.
\end{proof}

\subsection{Derived and classical proper pushforwards and base-change iteration}

We next prove the derived and classical proper pushforward comparison theorem, completing the proof of Theorem~\ref{thm:main-B}.

\begin{proposition}\label{prop:classical-pushforward}
Assume Hypothesis~($\star$), and let $g\colon Y \to Z$ be a morphism of proper $X$-schemes. For every $M \in D_{\mathrm{coh}}^b(Y)$, the canonical base-change morphism
\[
\mathrm{bc}_g^{\mathrm{ad}}\colon \mathbf{L}c_Z^* \mathbf{R}g_* M \longrightarrow \mathbf{R}g_*^{\mathrm{ad}} \mathbf{L}c_Y^* M
\]
is an equivalence in $D(\mathcal{O}_{Z_{\mathcal{X}}^{\mathrm{ad}}})$ (and in particular $\mathbf{R}g_*^{\mathrm{ad}} \mathbf{L}c_Y^* M$ lies in $D_{\mathrm{coh}}^b(Z_{\mathcal{X}}^{\mathrm{ad}})$), compatibly with composition of morphisms of proper $X$-schemes. Consequently, for every $\mathcal{F} \in \operatorname{Coh}(Y)$ and every integer $i \ge 0$, the canonical morphisms
\[
(\mathbf{R}^i g_* \mathcal{F})^{\mathrm{ad}} \xrightarrow{\;\sim\;} \mathbf{R}^i g_*^{\mathrm{ad}}(\mathcal{F}^{\mathrm{ad}}), \qquad H^i(Y, \mathcal{F}) \xrightarrow{\;\sim\;} H^i(Y_{\mathcal{X}}^{\mathrm{ad}}, \mathcal{F}^{\mathrm{ad}})
\]
are isomorphisms.
\end{proposition}

\begin{proof}
Since $Y$ and $Z$ are proper over the noetherian scheme $X$, the morphism $g\colon Y \to Z$ is proper \cite[Tag~01W6]{Stacks}, so Grothendieck's coherence theorem \cite[Tag~02O5]{Stacks} ensures that $\mathbf{R}g_* M \in D_{\mathrm{coh}}^b(Z)$. By Proposition~\ref{prop:huber-rel}, $c_Z\colon Z_{\mathcal{X}}^{\mathrm{ad}} \to Z$ and $c_Y\colon Y_{\mathcal{X}}^{\mathrm{ad}} \to Y$ are flat on local rings, so $\mathbf{L}c_Z^* \mathbf{R}g_* M \in D_{\mathrm{coh}}^b(Z_{\mathcal{X}}^{\mathrm{ad}}) \subset D^+(\mathcal{O}_{Z_{\mathcal{X}}^{\mathrm{ad}}})$ and $\mathbf{L}c_Y^* M \in D_{\mathrm{coh}}^b(Y_{\mathcal{X}}^{\mathrm{ad}}) \subset D^+(\mathcal{O}_{Y_{\mathcal{X}}^{\mathrm{ad}}})$. Because the derived pushforward $\mathbf{R}g_*^{\mathrm{ad}}\colon D(\mathcal{O}_{Y_{\mathcal{X}}^{\mathrm{ad}}}) \to D(\mathcal{O}_{Z_{\mathcal{X}}^{\mathrm{ad}}})$ is left $t$-exact, we also have $\mathbf{R}g_*^{\mathrm{ad}} \mathbf{L}c_Y^* M \in D^+(\mathcal{O}_{Z_{\mathcal{X}}^{\mathrm{ad}}})$.

Let $\mathcal{K} := \operatorname{cofib}(\mathrm{bc}_g^{\mathrm{ad}}\colon \mathbf{L}c_Z^* \mathbf{R}g_* M \to \mathbf{R}g_*^{\mathrm{ad}} \mathbf{L}c_Y^* M) \in D^+(\mathcal{O}_{Z_{\mathcal{X}}^{\mathrm{ad}}})$. We first show that $\mathbf{R}\Gamma_{\mathrm{ad}}(W, \mathcal{K}) \simeq 0$ for every strongly noetherian affinoid open $W = \operatorname{Spa}(B, B^+) \subset Z_{\mathcal{X}}^{\mathrm{ad}}$.

Fix $W = \operatorname{Spa}(B, B^+) \in \mathcal{B}_{Z_{\mathcal{X}}^{\mathrm{ad}}}$, and set $\mathcal{Y}_W := (g^{\mathrm{ad}})^{-1}(W) \subset Y_{\mathcal{X}}^{\mathrm{ad}}$. Because $g^{\mathrm{ad}}\colon Y_{\mathcal{X}}^{\mathrm{ad}} \to Z_{\mathcal{X}}^{\mathrm{ad}}$ is proper (as $Y_{\mathcal{X}}^{\mathrm{ad}} \to \mathcal{X}$ and $Z_{\mathcal{X}}^{\mathrm{ad}} \to \mathcal{X}$ are proper by Proposition~\ref{prop:huber-rel}) and $W$ is qcqs, the open subset $\mathcal{Y}_W$ is a qcqs locally strongly noetherian analytic adic space. Consider the induced map on derived global sections over $W$:
\[
\mathbf{R}\Gamma_{\mathrm{ad}}\!\left(W, (\mathbf{L}c_Z^* \mathbf{R}g_* M)|_W\right) \longrightarrow \mathbf{R}\Gamma_{\mathrm{ad}}\!\left(W, (\mathbf{R}g_*^{\mathrm{ad}} \mathbf{L}c_Y^* M)|_W\right) \simeq \mathbf{R}\Gamma_{\mathrm{ad}}\!\left(\mathcal{Y}_W, (\mathbf{L}c_Y^* M)|_{\mathcal{Y}_W}\right).
\]
Applying Proposition~\ref{prop:glued-beta}(2)--(3) to the qcqs locally strongly noetherian analytic adic spaces $W$ and $\mathcal{Y}_W$ identifies the left-hand side with
\[
\mathbf{R}\Gamma_{\mathrm{ad}}\!\left(W, (\mathbf{L}c_Z^* \mathbf{R}g_* M)|_W\right) \simeq \mathbf{R}\Gamma_{\Box}\!\left(W^{\Box}, \alpha_Z(\mathbf{R}g_* M)\big|_{W^{\Box}}\right),
\]
and identifies the right-hand side with
\begin{align*}
\mathbf{R}\Gamma_{\mathrm{ad}}\!\left(\mathcal{Y}_W, (\mathbf{L}c_Y^* M)|_{\mathcal{Y}_W}\right)
&\simeq \mathbf{R}\Gamma_{\Box}\!\left(\mathcal{Y}_W^{\Box}, \alpha_Y(M)\big|_{\mathcal{Y}_W^{\Box}}\right) \\
&\simeq \mathbf{R}\Gamma_{\Box}\!\left(W^{\Box}, \mathbf{R}(g^{\mathrm{an}}|_W)_*(\alpha_Y(M)|_{\mathcal{Y}_W^{\Box}})\right) \\
&\simeq \mathbf{R}\Gamma_{\Box}\!\left(W^{\Box}, (\mathbf{R}g_*^{\mathrm{an}} \alpha_Y M)\big|_{W^{\Box}}\right),
\end{align*}
where the last step uses open base change (Lemma~\ref{lem:open-bc}) along the quasi-compact open immersion $W^{\Box} \hookrightarrow (Z_{\mathcal{X}}^{\mathrm{ad}})^{\Box} \simeq Z_{\mathcal{X}}^{\mathrm{an}}$. Tracking the adjunction counit through these identifications shows that the map on derived global sections over $W$ is precisely the map induced by restricting the solid proper pushforward comparison morphism $\alpha_Z(\mathbf{R}g_* M) \to \mathbf{R}g_*^{\mathrm{an}} \alpha_Y(M)$ to $W^{\Box}$ and applying $\mathbf{R}\Gamma_{\Box}(W^{\Box}, -)$. By Corollary~\ref{cor:rel-solid-pushforward}(2), $\alpha_Z(\mathbf{R}g_* M) \xrightarrow{\sim} \mathbf{R}g_*^{\mathrm{an}} \alpha_Y(M)$ is an equivalence; hence
\[
\mathbf{R}\Gamma_{\mathrm{ad}}(W, \mathcal{K}) \simeq 0
\]
for every strongly noetherian affinoid open $W \subset Z_{\mathcal{X}}^{\mathrm{ad}}$.

We now deduce that $\mathcal{K} \simeq 0$ in $D(\mathcal{O}_{Z_{\mathcal{X}}^{\mathrm{ad}}})$. Suppose for the sake of contradiction that $\mathcal{K} \not\simeq 0$. Since $\mathcal{K} \in D^+(\mathcal{O}_{Z_{\mathcal{X}}^{\mathrm{ad}}})$ is bounded below, there exists a minimal integer $q_0 \in \mathbb{Z}$ such that the cohomology sheaf $\mathcal{H}^{q_0}(\mathcal{K})$ is nonzero. Because $\mathcal{H}^q(\mathcal{K}) = 0$ for all $q < q_0$, the hypercohomology spectral sequence $E_2^{p,q} = H^p(W, \mathcal{H}^q(\mathcal{K})) \Rightarrow H^{p+q}(W, \mathcal{K})$ degenerates at the bottom corner $(0, q_0)$, yielding a canonical isomorphism
\[
\Gamma(W, \mathcal{H}^{q_0}(\mathcal{K})) = H^0(W, \mathcal{H}^{q_0}(\mathcal{K})) \xrightarrow{\;\sim\;} H^{q_0}(W, \mathcal{K}) = 0
\]
for every strongly noetherian affinoid open $W \subset Z_{\mathcal{X}}^{\mathrm{ad}}$. Because the strongly noetherian affinoid opens form a basis for the topology of $Z_{\mathcal{X}}^{\mathrm{ad}}$, a sheaf whose sections vanish over every open in a basis is identically zero, contradicting $\mathcal{H}^{q_0}(\mathcal{K}) \ne 0$. Hence $\mathcal{K} \simeq 0$, proving that $\mathrm{bc}_g^{\mathrm{ad}}\colon \mathbf{L}c_Z^* \mathbf{R}g_* M \xrightarrow{\sim} \mathbf{R}g_*^{\mathrm{ad}} \mathbf{L}c_Y^* M$ is an equivalence. Compatibility with composition follows directly from the functoriality of derived base-change morphisms.

Finally, let $\mathcal{F} \in \operatorname{Coh}(Y)$ and $i \ge 0$. Because $c_Z$ and $c_Y$ are flat on local rings, $\mathbf{L}c_Z^*$ and $\mathbf{L}c_Y^*$ are $t$-exact, so taking $i$-th cohomology sheaves of $\mathbf{L}c_Z^* \mathbf{R}g_*(\mathcal{F}[0]) \xrightarrow{\sim} \mathbf{R}g_*^{\mathrm{ad}}(\mathbf{L}c_Y^*(\mathcal{F}[0]))$ gives
\[
(\mathbf{R}^i g_* \mathcal{F})^{\mathrm{ad}} = c_Z^* \mathcal{H}^i(\mathbf{R}g_* \mathcal{F}) \simeq \mathcal{H}^i(\mathbf{L}c_Z^* \mathbf{R}g_* \mathcal{F}) \xrightarrow{\;\sim\;} \mathcal{H}^i(\mathbf{R}g_*^{\mathrm{ad}} \mathcal{F}^{\mathrm{ad}}) = \mathbf{R}^i g_*^{\mathrm{ad}}(\mathcal{F}^{\mathrm{ad}}).
\]
For global cohomology, combining Theorem~\ref{thm:solid-gaga}(4) and Proposition~\ref{prop:glued-beta}(2)--(3) gives
\[
\mathbf{R}\Gamma(Y, \mathcal{F}) \xrightarrow{\;\sim\;} \mathbf{R}\Gamma_{\Box}(Y_{\mathcal{X}}^{\mathrm{an}}, \alpha_Y \mathcal{F}) \xleftarrow{\;\sim\;} \mathbf{R}\Gamma_{\mathrm{ad}}(Y_{\mathcal{X}}^{\mathrm{ad}}, \mathcal{F}^{\mathrm{ad}}),
\]
and taking $i$-th cohomology yields $H^i(Y, \mathcal{F}) \xrightarrow{\sim} H^i(Y_{\mathcal{X}}^{\mathrm{ad}}, \mathcal{F}^{\mathrm{ad}})$ for all $i \ge 0$.
\end{proof}

Assembling Corollary~\ref{cor:classical-cats} and Proposition~\ref{prop:classical-pushforward} establishes Theorem~\ref{thm:main-B}, and immediately yields an iterative base-change principle for Hypothesis~($\star$).

\begin{theorem}\label{thm:classical-gaga}
Assume Hypothesis~($\star$), and let $f\colon Y \to X$ be a proper morphism. Then relative Huber analytification $c_Y\colon Y_{\mathcal{X}}^{\mathrm{ad}} \to Y$ induces the symmetric monoidal equivalences of Corollary~\ref{cor:classical-cats} on $\operatorname{Coh}$, $D_{\mathrm{coh}}^b$, $\operatorname{Perf}$, and $\operatorname{Vect}$, together with the derived and classical proper pushforward and global cohomology isomorphisms of Proposition~\ref{prop:classical-pushforward} for every morphism $g\colon Y \to Z$ of proper $X$-schemes.
\end{theorem}

\begin{corollary}\label{cor:change-base}
Assume Hypothesis~($\star$), and let $f\colon Y \to X$ be a proper morphism. Then the relative Huber analytification morphism
\[
c_Y\colon Y_{\mathcal{X}}^{\mathrm{ad}} \longrightarrow Y
\]
itself satisfies Hypothesis~($\star$). In particular, Theorems~\ref{thm:solid-gaga}, \ref{thm:boundary-loc}, and~\ref{thm:classical-gaga} apply inductively to every proper $Y$-scheme $Y' \to Y$ (and hence to arbitrary finite towers of proper morphisms over $X$).
\end{corollary}

\begin{proof}
Because $X$ is noetherian with affine diagonal and $f\colon Y \to X$ is proper (hence separated and of finite type), $Y$ is a noetherian scheme with affine diagonal (as noted at the beginning of Section~\ref{sec:base}). By Proposition~\ref{prop:huber-rel}, $Y_{\mathcal{X}}^{\mathrm{ad}} \to \mathcal{X}$ is proper and locally strongly noetherian; since $\mathcal{X}$ is qcqs, $Y_{\mathcal{X}}^{\mathrm{ad}}$ is a qcqs locally strongly noetherian analytic adic space. By Theorem~\ref{thm:classical-gaga}, $c_Y^*\colon \operatorname{Coh}(Y) \xrightarrow{\sim} \operatorname{Coh}(Y_{\mathcal{X}}^{\mathrm{ad}})$ is an exact equivalence, and $H^i(Y, \mathcal{F}) \xrightarrow{\sim} H^i(Y_{\mathcal{X}}^{\mathrm{ad}}, c_Y^*\mathcal{F})$ is an isomorphism for all $\mathcal{F} \in \operatorname{Coh}(Y)$ and $i \ge 0$. Thus $c_Y\colon Y_{\mathcal{X}}^{\mathrm{ad}} \to Y$ satisfies all conditions of Hypothesis~($\star$).
\end{proof}

\section{Application to the Fargues--Fontaine curve}\label{sec:ff}

We now apply our bootstrapping principle to the Fargues--Fontaine curve in both equal and mixed characteristic, establishing Corollary~\ref{cor:main-D} and answering Kedlaya's relative GAGA question \cite{Ked23, Ked24}.

\subsection{An explicit two-annulus affinoid cover}

Let $E$ be a non-archimedean local field with ring of integers $\mathcal{O}_E$, uniformizer $\pi \in \mathcal{O}_E$, and finite residue field $\mathbb{F}_q$ of cardinality $q = p^f \ge 2$. Let $F$ be a complete perfectoid field of characteristic $p$ containing $\mathbb{F}_q$, with ring of integers $\mathcal{O}_F$, maximal ideal $\mathfrak{m}_F$, and a fixed pseudouniformizer $\varpi_F \in \mathfrak{m}_F \setminus \{0\}$.

Recall from \cite{FF18, KL19, FS24} the construction of the adic Fargues--Fontaine curve $X_{F,E}^{\mathrm{ad}}$. Let $A_{\mathrm{inf}, E}(F) := W_{\mathcal{O}_E}(\mathcal{O}_F)$ denote the ramified Witt vectors of $\mathcal{O}_F$ over $\mathcal{O}_E$ (in equal characteristic $E \simeq \mathbb{F}_q(\!(\pi)\!)$, this is simply the power series ring $\mathcal{O}_F\llbracket \pi \rrbracket$), equipped with the $(\pi, [\varpi_F])$-adic topology, where $[\varpi_F] \in W_{\mathcal{O}_E}(\mathcal{O}_F)$ is the Teichm\"uller lift of $\varpi_F$ (equal to $\varpi_F$ in equal characteristic). The adic space
\[
\mathcal{Y}_{F,E} := \operatorname{Spa}\!\left(W_{\mathcal{O}_E}(\mathcal{O}_F), W_{\mathcal{O}_E}(\mathcal{O}_F)\right) \setminus V(\pi[\varpi_F])
\]
is an analytic adic space over $\operatorname{Spa}(E, \mathcal{O}_E)$ equipped with the $q$-power Frobenius automorphism $\varphi\colon \mathcal{Y}_{F,E} \xrightarrow{\sim} \mathcal{Y}_{F,E}$ induced by $x \mapsto x^q$ on $\mathcal{O}_F$ (leaving $\pi$ fixed and sending $[\varpi_F] \mapsto [\varpi_F]^q$).

For any point $y \in \mathcal{Y}_{F,E}$, neither $\pi$ nor $[\varpi_F]$ vanishes at $y$, and both are topologically nilpotent, so $0 < |\pi(y)| < 1$ and $0 < |[\varpi_F](y)| < 1$ in the value group of $y$ (which is of rank $1$ after passing to maximal generalizations, or more concretely, for every rational number $r = m/n \in \mathbb{Q}_{>0}$ the inequality $|[\varpi_F](y)|^n \le |\pi(y)|^m$ is well-defined on all of $\mathcal{Y}_{F,E}$). For any rational interval $[a, b] \subset (0, \infty)$ with $a = m_1/n_1 \le m_2/n_2 = b$ ($m_i, n_i \in \mathbb{Z}_{>0}$), define the closed annulus
\[
\mathcal{Y}_{[a,b]} := \left\{y \in \mathcal{Y}_{F,E} : |\pi(y)|^{m_2} \le |[\varpi_F](y)|^{n_2} \text{ and } |[\varpi_F](y)|^{n_1} \le |\pi(y)|^{m_1}\right\}.
\]
Intuitively, on rank-$1$ points with radius $\rho(y) := \frac{\log |[\varpi_F](y)|}{\log |\pi(y)|} \in (0, \infty)$, $\mathcal{Y}_{[a,b]}$ is the locus $a \le \rho(y) \le b$. Since $\varphi([\varpi_F]) = [\varpi_F]^q$ and $\varphi(\pi) = \pi$, we have
\[
|[\varpi_F](\varphi(y))|^n = |[\varpi_F](y)|^{qn}, \qquad |\pi(\varphi(y))|^m = |\pi(y)|^m,
\]
so $\varphi$ maps $\mathcal{Y}_{[a,b]}$ isomorphically onto $\mathcal{Y}_{[qa, qb]}$ (shifting the radius by $\rho(\varphi(y)) = q \rho(y)$).

\begin{proposition}\label{prop:two-annuli}
Fix the four positive rational numbers
\[
a_1 := 1, \qquad a_2 := \frac{q+2}{3}, \qquad b_1 := \frac{2q+1}{3}, \qquad b_2 := \frac{q(q+5)}{6}.
\]
Then the following hold:
\begin{enumerate}[label=(\arabic*)]
\item For every prime power $q \ge 2$, we have the strict inequalities
\[
a_1 < \frac{b_2}{q} < a_2 < b_1 < q a_1 < b_2 < q a_2.
\]
\item The quotient map $q_{\mathrm{FF}}\colon \mathcal{Y}_{F,E} \to X_{F,E}^{\mathrm{ad}} := \mathcal{Y}_{F,E}/\varphi^{\mathbb{Z}}$ restricts to open immersions on the two closed annuli $\mathcal{Y}_{[a_1, b_1]}$ and $\mathcal{Y}_{[a_2, b_2]}$, whose images $V_1 := q_{\mathrm{FF}}(\mathcal{Y}_{[a_1, b_1]})$ and $V_2 := q_{\mathrm{FF}}(\mathcal{Y}_{[a_2, b_2]})$ form an open cover $X_{F,E}^{\mathrm{ad}} = V_1 \cup V_2$ by two strongly noetherian Tate affinoid adic spaces.
\item The intersection $V_1 \cap V_2$ identifies with the disjoint union of two strongly noetherian Tate affinoid annuli,
\[
V_1 \cap V_2 \simeq \mathcal{Y}_{[a_2, b_1]} \sqcup \mathcal{Y}_{[a_1, b_2/q]},
\]
each of which is a rational subdomain in both $V_1$ and $V_2$. In particular, $X_{F,E}^{\mathrm{ad}}$ is a qcqs locally strongly noetherian analytic adic space.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Since $q \ge 2$ (equivalently $q - 1 \ge 1$), direct elementary arithmetic gives:
\begin{align*}
\frac{b_2}{q} - a_1 &= \frac{q+5}{6} - 1 = \frac{q-1}{6} > 0, &
a_2 - \frac{b_2}{q} &= \frac{2q+4}{6} - \frac{q+5}{6} = \frac{q-1}{6} > 0, \\
b_1 - a_2 &= \frac{2q+1}{3} - \frac{q+2}{3} = \frac{q-1}{3} > 0, &
q a_1 - b_1 &= q - \frac{2q+1}{3} = \frac{q-1}{3} > 0, \\
b_2 - q a_1 &= \frac{q(q-1)}{6} > 0, &
q a_2 - b_2 &= \frac{q(2q+4) - q(q+5)}{6} = \frac{q(q-1)}{6} > 0.
\end{align*}
This establishes all six strict inequalities simultaneously for every prime power $q \ge 2$.

(2) Recall from \cite[Proposition~II.1.1]{FS24} and \cite[Theorem~3.6]{KL19} that for every rational interval $[a, b] \subset (0, \infty)$ with $0 < a \le b$, the closed annulus $\mathcal{Y}_{[a,b]} = \operatorname{Spa}(B_{[a,b]}, B_{[a,b]}^+)$ is a strongly noetherian complete Tate affinoid adic space (in fact, $B_{[a,b]}$ is a principal ideal domain, and $\pi$ is a topologically nilpotent unit on $\mathcal{Y}_{[a,b]}$), and every closed sub-annulus $\mathcal{Y}_{[a', b']} \subset \mathcal{Y}_{[a,b]}$ ($a \le a' \le b' \le b$) is a rational subdomain of $\mathcal{Y}_{[a,b]}$.

By~(1), we have $b_1 < q a_1$, which implies that for every nonzero integer $n \in \mathbb{Z} \setminus \{0\}$, the shifted interval $[q^n a_1, q^n b_1]$ is disjoint from $[a_1, b_1]$. Consequently, the translates $\varphi^n(\mathcal{Y}_{[a_1, b_1]}) = \mathcal{Y}_{[q^n a_1, q^n b_1]}$ ($n \in \mathbb{Z}$) are pairwise disjoint open subsets of $\mathcal{Y}_{F,E}$. Likewise, by~(1) we have $b_2 < q a_2$, so the translates $\varphi^n(\mathcal{Y}_{[a_2, b_2]})$ ($n \in \mathbb{Z}$) are pairwise disjoint open subsets of $\mathcal{Y}_{F,E}$. Because $X_{F,E}^{\mathrm{ad}} = \mathcal{Y}_{F,E}/\varphi^{\mathbb{Z}}$ is the quotient by the free totally discontinuous action of $\varphi^{\mathbb{Z}}$, the quotient map $q_{\mathrm{FF}}$ restricts to open immersions $\mathcal{Y}_{[a_1, b_1]} \xrightarrow{\sim} V_1 \subset X_{F,E}^{\mathrm{ad}}$ and $\mathcal{Y}_{[a_2, b_2]} \xrightarrow{\sim} V_2 \subset X_{F,E}^{\mathrm{ad}}$.

To check that $V_1 \cup V_2 = X_{F,E}^{\mathrm{ad}}$, observe that $a_1 < a_2 < b_1 < b_2$, so $\mathcal{Y}_{[a_1, b_1]} \cup \mathcal{Y}_{[a_2, b_2]} = \mathcal{Y}_{[a_1, b_2]}$. Since $b_2 > q a_1$, the union $\mathcal{Y}_{[a_1, b_2]}$ contains the full fundamental domain $\mathcal{Y}_{[a_1, q a_1]} = \mathcal{Y}_{[1, q]}$ of the $\varphi^{\mathbb{Z}}$-action. Every point $y \in \mathcal{Y}_{F,E}$ admits a translate $\varphi^n(y) \in \mathcal{Y}_{[1, q]}$; hence $V_1 \cup V_2 = X_{F,E}^{\mathrm{ad}}$.

(3) Pulling $V_1 \cap V_2$ back along the open immersion $\mathcal{Y}_{[a_1, b_1]} \xrightarrow{\sim} V_1$ yields
\[
V_1 \cap V_2 \simeq \mathcal{Y}_{[a_1, b_1]} \cap \bigcup_{n \in \mathbb{Z}} \varphi^n(\mathcal{Y}_{[a_2, b_2]}) = \bigcup_{n \in \mathbb{Z}} \left(\mathcal{Y}_{[a_1, b_1]} \cap \mathcal{Y}_{[q^n a_2, q^n b_2]}\right).
\]
By~(1), we inspect the intervals $[q^n a_2, q^n b_2]$ for all $n \in \mathbb{Z}$:
\begin{itemize}
\item For $n \ge 1$: $q^n a_2 \ge q a_2 > b_2 > q a_1 > b_1$, so the intersection is empty.
\item For $n = 0$: $[a_1, b_1] \cap [a_2, b_2] = [a_2, b_1]$ (nonempty since $a_1 < a_2 < b_1 < b_2$).
\item For $n = -1$: $[a_1, b_1] \cap [a_2/q, b_2/q] = [a_1, b_2/q]$ (nonempty since $a_2/q < a_1 < b_2/q < a_2 < b_1$, using $a_2 < q a_1$ from $a_2 < b_1 < q a_1$).
\item For $n \le -2$: $q^n b_2 \le q^{-2} b_2 < q^{-1} a_2 < a_1$, so the intersection is empty.
\end{itemize}
Because $b_2/q < a_2$, the two closed sub-annuli $\mathcal{Y}_{[a_1, b_2/q]}$ and $\mathcal{Y}_{[a_2, b_1]}$ are disjoint inside $\mathcal{Y}_{[a_1, b_1]}$. Thus $V_1 \cap V_2 \simeq \mathcal{Y}_{[a_2, b_1]} \sqcup \mathcal{Y}_{[a_1, b_2/q]}$, and each component is a closed sub-annulus (hence a rational subdomain) inside $\mathcal{Y}_{[a_1, b_1]} \simeq V_1$ and (via $\varphi^0$ and $\varphi^1$) inside $\mathcal{Y}_{[a_2, b_2]} \simeq V_2$. Since $X_{F,E}^{\mathrm{ad}}$ is covered by two strongly noetherian Tate affinoids whose intersection is a finite disjoint union of strongly noetherian Tate affinoids (hence quasi-compact), $X_{F,E}^{\mathrm{ad}}$ is quasi-compact, quasi-separated, and locally strongly noetherian.
\end{proof}

\subsection{Relative GAGA over the Fargues--Fontaine curve}

Let $X_{F,E}^{\mathrm{sch}} := \operatorname{Proj}(P_{F,E})$ denote the schematic Fargues--Fontaine curve, where $P_{F,E} = \bigoplus_{d \ge 0} B^{\varphi = \pi^d}$ is the graded $E$-algebra constructed in \cite{FF18, KL19}.

\begin{theorem}\label{thm:ff-gaga}
Let $X = X_{F,E}^{\mathrm{sch}}$ and $\mathcal{X} = X_{F,E}^{\mathrm{ad}}$ be the schematic and adic Fargues--Fontaine curves associated to $(F, E)$ in equal or mixed characteristic, equipped with the canonical morphism of locally ringed spaces $\lambda\colon X_{F,E}^{\mathrm{ad}} \to X_{F,E}^{\mathrm{sch}}$. Then:
\begin{enumerate}[label=(\arabic*)]
\item The morphism $\lambda\colon X_{F,E}^{\mathrm{ad}} \to X_{F,E}^{\mathrm{sch}}$ satisfies Hypothesis~($\star$).
\item For every proper $X_{F,E}^{\mathrm{sch}}$-scheme $f\colon Y \to X_{F,E}^{\mathrm{sch}}$, all conclusions of Theorem~\ref{thm:solid-gaga} (solid derived GAGA and proper pushforward comparison), Theorem~\ref{thm:boundary-loc} (boundary localization), and Theorem~\ref{thm:classical-gaga} (classical Huber GAGA for $\operatorname{Coh}$, $D_{\mathrm{coh}}^b$, $\operatorname{Perf}$, $\operatorname{Vect}$, derived and classical proper pushforwards, and coherent cohomology) hold.
\item More generally, for any finite tower of proper morphisms $Y_n \to Y_{n-1} \to \dots \to Y_1 \to X_{F,E}^{\mathrm{sch}}$, the relative Huber analytification $c_{Y_k}\colon (Y_k)_{X_{F,E}^{\mathrm{ad}}}^{\mathrm{ad}} \to Y_k$ satisfies Hypothesis~($\star$) and all relative GAGA theorems at every stage.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) By \cite[Th\'eor\`eme~6.5.2]{FF18} and \cite[Theorem~4.6.4]{KL19}, the schematic Fargues--Fontaine curve $X_{F,E}^{\mathrm{sch}} = \operatorname{Proj}(P_{F,E})$ is a one-dimensional regular noetherian separated scheme (a Dedekind scheme); in particular, $X_{F,E}^{\mathrm{sch}}$ is noetherian with affine diagonal. By Proposition~\ref{prop:two-annuli}, $X_{F,E}^{\mathrm{ad}}$ is a qcqs locally strongly noetherian analytic adic space.

The canonical morphism of locally ringed spaces $\lambda\colon X_{F,E}^{\mathrm{ad}} \to X_{F,E}^{\mathrm{sch}}$ is constructed in \cite[Section~4.7]{KL19} and \cite[Section~II.2]{FS24} via the identification of $\Gamma(X_{F,E}^{\mathrm{ad}}, \mathcal{O}(d)) = B^{\varphi = \pi^d} = (P_{F,E})_d$ for all $d \ge 0$, which shows that the line bundle $\mathcal{O}_{X_{F,E}^{\mathrm{ad}}}(1)$ is globally generated and induces the map to $\operatorname{Proj}(P_{F,E})$. By the base GAGA theorem for the Fargues--Fontaine curve \cite[Theorems~4.7.3--4.7.5]{KL19} (see also \cite[Proposition~II.2.7]{FS24}, covering both mixed and equal characteristic), pullback along $\lambda$ induces an exact equivalence of abelian categories
\[
\lambda^*\colon \operatorname{Coh}(X_{F,E}^{\mathrm{sch}}) \xrightarrow{\;\sim\;} \operatorname{Coh}(X_{F,E}^{\mathrm{ad}})
\]
and induces isomorphisms on coherent cohomology
\[
H^i(X_{F,E}^{\mathrm{sch}}, \mathcal{F}) \xrightarrow{\;\sim\;} H^i(X_{F,E}^{\mathrm{ad}}, \lambda^*\mathcal{F})
\]
for every $\mathcal{F} \in \operatorname{Coh}(X_{F,E}^{\mathrm{sch}})$ and all $i \ge 0$. Thus $\lambda\colon X_{F,E}^{\mathrm{ad}} \to X_{F,E}^{\mathrm{sch}}$ satisfies every requirement of Hypothesis~($\star$).

(2) and~(3) follow immediately from~(1) by applying Theorems~\ref{thm:solid-gaga}, \ref{thm:boundary-loc}, and~\ref{thm:classical-gaga} together with Corollary~\ref{cor:change-base}.
\end{proof}

\appendix

\section{Categorical descent for analytic stacks}\label{app:descent}

In this appendix, we collect complete proofs of the $\infty$-categorical descent, limit, module, and adjunction facts used throughout Sections~\ref{sec:base}--\ref{sec:classical}. Throughout, $\operatorname{AnRing}$ denotes the $\infty$-category of animated analytic rings, $\mathcal{D}$ denotes the !-descent (in particular, rational and Zariski) Grothendieck topology on $\operatorname{AnRing}^{\mathrm{op}}$ as in \cite[A.2]{LH26}, and $\mathcal{C}_{\Box}\colon \operatorname{Shv}_{\mathcal{D}}(\operatorname{AnRing}^{\mathrm{op}})^{\mathrm{op}} \to \operatorname{CAlg}(\operatorname{Pr}_{\mathrm{st}}^L)$ denotes the unique limit-preserving extension of the functor $\operatorname{AnSpec} \mathcal{A} \mapsto D(\mathcal{A})$ to analytic stacks.

\begin{proposition}\label{prop:stack-descent}
Let $\mathcal{Z} \in \operatorname{Shv}_{\mathcal{D}}(\operatorname{AnRing}^{\mathrm{op}})$ be an analytic stack.
\begin{enumerate}[label=(\arabic*)]
\item If $\mathcal{Z} \simeq \operatorname*{colim}_{i \in I} \mathcal{Z}_i$ is a small colimit in $\operatorname{Shv}_{\mathcal{D}}(\operatorname{AnRing}^{\mathrm{op}})$, then restriction induces an equivalence of presentably symmetric monoidal stable $\infty$-categories
\[
\mathcal{C}_{\Box}(\mathcal{Z}) \xrightarrow{\;\sim\;} \lim_{i \in I^{\mathrm{op}}} \mathcal{C}_{\Box}(\mathcal{Z}_i).
\]
In particular, the family of pullback functors $\{(-)|_{\mathcal{Z}_i}\}_{i \in I}$ is jointly conservative and preserves all small colimits and tensor products (hence small colimits and tensor products in $\mathcal{C}_{\Box}(\mathcal{Z})$ are computed termwise on the $\mathcal{Z}_i$).
\item For any commutative algebra object $\mathcal{A} \in \operatorname{CAlg}(\mathcal{C}_{\Box}(\mathcal{Z}))$, restriction induces a symmetric monoidal equivalence
\[
\operatorname{Mod}_{\mathcal{A}}(\mathcal{C}_{\Box}(\mathcal{Z})) \xrightarrow{\;\sim\;} \lim_{i \in I^{\mathrm{op}}} \operatorname{Mod}_{\mathcal{A}|_{\mathcal{Z}_i}}(\mathcal{C}_{\Box}(\mathcal{Z}_i)).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(1) By construction \cite[A.2]{LH26}, the assignment $\operatorname{AnSpec}\mathcal{A} \mapsto D(\mathcal{A})$ is a sheaf for the topology $\mathcal{D}$ valued in $\operatorname{CAlg}(\operatorname{Pr}_{\mathrm{st}}^L)$, and $\mathcal{C}_{\Box}$ is its right Kan extension along the Yoneda embedding $\operatorname{AnRing}^{\mathrm{op}} \hookrightarrow \operatorname{Shv}_{\mathcal{D}}(\operatorname{AnRing}^{\mathrm{op}})$. By the universal property of sheafification and right Kan extension \cite[Theorem~5.1.5.6 and Proposition~5.5.4.20]{Lur09}, $\mathcal{C}_{\Box}\colon \operatorname{Shv}_{\mathcal{D}}(\operatorname{AnRing}^{\mathrm{op}})^{\mathrm{op}} \to \operatorname{CAlg}(\operatorname{Pr}_{\mathrm{st}}^L)$ preserves all small limits, giving the equivalence $\mathcal{C}_{\Box}(\mathcal{Z}) \xrightarrow{\sim} \lim_{i \in I^{\mathrm{op}}} \mathcal{C}_{\Box}(\mathcal{Z}_i)$ in $\operatorname{CAlg}(\operatorname{Pr}_{\mathrm{st}}^L)$.

By \cite[Proposition~5.5.3.13]{Lur09} and \cite[Corollary~3.2.2.5]{Lur17}, the forgetful functors
\[
\operatorname{CAlg}(\operatorname{Pr}_{\mathrm{st}}^L) \longrightarrow \operatorname{Pr}_{\mathrm{st}}^L \longrightarrow \widehat{\operatorname{Cat}}_{\infty}
\]
create all small limits. Moreover, for a diagram $i \mapsto \mathcal{C}_i$ in $\operatorname{Pr}_{\mathrm{st}}^L$ whose transition functors $u_\alpha\colon \mathcal{C}_i \to \mathcal{C}_j$ preserve all small colimits (and are strong symmetric monoidal), the projections $p_i\colon \lim_i \mathcal{C}_i \to \mathcal{C}_i$ are jointly conservative, preserve all small colimits (because a diagram $K \to \lim_i \mathcal{C}_i$ has a colimit computed termwise in each $\mathcal{C}_i$, as each $u_\alpha$ preserves colimits \cite[Corollary~5.1.2.3]{Lur09}), and preserve tensor products (since the symmetric monoidal structure on the limit is computed termwise \cite[Corollary~3.2.2.5]{Lur17}).

(2) Recall from \cite[Section~4.5]{Lur17} that the construction $(\mathcal{C}, A) \mapsto \operatorname{Mod}_A(\mathcal{C})$ defines a functor from the $\infty$-category of pairs $(\mathcal{C}, A)$ with $\mathcal{C} \in \operatorname{CAlg}(\operatorname{Pr}_{\mathrm{st}}^L)$ and $A \in \operatorname{CAlg}(\mathcal{C})$ to $\operatorname{CAlg}(\operatorname{Pr}_{\mathrm{st}}^L)$. Explicitly, an object of $\operatorname{Mod}_A(\mathcal{C})$ is an algebra over the operad $\mathcal{LM}^{\otimes}$ extending the commutative algebra $A \in \operatorname{CAlg}(\mathcal{C})$. Because $\operatorname{Alg}_{\mathcal{O}}(-)$ commutes with all limits of symmetric monoidal $\infty$-categories \cite[Corollary~3.2.2.5]{Lur17}, we have canonical equivalences
\[
\operatorname{Mod}_{\mathcal{A}}\!\left(\lim_{i \in I^{\mathrm{op}}} \mathcal{C}_{\Box}(\mathcal{Z}_i)\right) \xrightarrow{\;\sim\;} \lim_{i \in I^{\mathrm{op}}} \operatorname{Mod}_{\mathcal{A}|_{\mathcal{Z}_i}}(\mathcal{C}_{\Box}(\mathcal{Z}_i))
\]
in $\operatorname{CAlg}(\operatorname{Pr}_{\mathrm{st}}^L)$, yielding~(2).
\end{proof}

\begin{proposition}\label{prop:finite-descent}
Let $\mathcal{Z}$ be a quasi-separated analytic adic space (or an analytic stack admitting a finite open cover $\mathcal{Z} = \bigcup_{i=1}^r U_i$ in $\operatorname{Shv}_{\mathcal{D}}(\operatorname{AnRing}^{\mathrm{op}})$). Let $P_r$ be the finite poset of nonempty subsets $I \subset \{1, \dots, r\}$ ordered by inclusion, and set $U_I := \bigcap_{i \in I} U_i$. Then:
\begin{enumerate}[label=(\arabic*)]
\item Restriction induces a symmetric monoidal equivalence
\[
\mathcal{C}_{\Box}(\mathcal{Z}) \xrightarrow{\;\sim\;} \lim_{I \in P_r} \mathcal{C}_{\Box}(U_I).
\]
\item For any $K, L \in \mathcal{C}_{\Box}(\mathcal{Z})$, the mapping spectrum is computed by the finite limit
\[
\operatorname{Map}_{\mathcal{C}_{\Box}(\mathcal{Z})}(K, L) \xrightarrow{\;\sim\;} \lim_{I \in P_r} \operatorname{Map}_{\mathcal{C}_{\Box}(U_I)}(K|_{U_I}, L|_{U_I}).
\]
\item An object $K \in \mathcal{C}_{\Box}(\mathcal{Z})$ is compact (resp.\ pseudocompact) if $K|_{U_I} \in \mathcal{C}_{\Box}(U_I)$ is compact (resp.\ pseudocompact) for every $I \in P_r$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) By Lemma~\ref{lem:box-cech} (or by assumption for an open cover of analytic stacks), $\mathcal{Z}^{\Box}$ is the geometric realization of the \v{C}ech nerve of $\coprod_{i=1}^r U_i^{\Box} \to \mathcal{Z}^{\Box}$. Since each $U_i^{\Box} \to \mathcal{Z}^{\Box}$ is a monomorphism in the $\infty$-topos $\operatorname{Shv}_{\mathcal{D}}(\operatorname{AnRing}^{\mathrm{op}})$, the standard comparison between the \v{C}ech nerve of a finite cover by monomorphisms and the punctured cube $P_r^{\mathrm{op}}$ (via the cofinality of nondegenerate simplices in the barycentric subdivision of the $(r-1)$-simplex \cite[Proposition~6.1.3.10]{Lur09}) shows that $\mathcal{Z}^{\Box} \simeq \operatorname*{colim}_{I \in P_r^{\mathrm{op}}} U_I^{\Box}$. Applying Proposition~\ref{prop:stack-descent}(1) immediately yields $\mathcal{C}_{\Box}(\mathcal{Z}) \xrightarrow{\sim} \lim_{I \in P_r} \mathcal{C}_{\Box}(U_I)$.

(2) In any limit of $\infty$-categories $\mathcal{C} \simeq \lim_{I \in P_r} \mathcal{C}_I$, mapping spaces (and in a limit of stable $\infty$-categories with exact transition functors, mapping spectra) are computed as the limit of the termwise mapping spectra \cite[Corollary~3.3.3.2]{Lur09}, giving~(2).

(3) Suppose $K|_{U_I}$ is compact in $\mathcal{C}_{\Box}(U_I)$ for every $I \in P_r$, and let $(L_\nu)$ be any filtered diagram in $\mathcal{C}_{\Box}(\mathcal{Z})$. Because each restriction functor $(-)|_{U_I}$ preserves filtered colimits (Proposition~\ref{prop:stack-descent}(1)) and finite limits in the $\infty$-category $\mathrm{Sp}$ of spectra commute with filtered colimits (since $\mathrm{Sp}$ is stable, finite limits are finite colimits up to shift \cite[Proposition~1.1.4.1]{Lur17}), part~(2) yields
\begin{align*}
\operatorname{Map}_{\mathcal{C}_{\Box}(\mathcal{Z})}\!\left(K, \operatorname*{colim}_\nu L_\nu\right)
&\simeq \lim_{I \in P_r} \operatorname{Map}_{\mathcal{C}_{\Box}(U_I)}\!\left(K|_{U_I}, \operatorname*{colim}_\nu (L_\nu|_{U_I})\right) \\
&\simeq \lim_{I \in P_r} \operatorname*{colim}_\nu \operatorname{Map}_{\mathcal{C}_{\Box}(U_I)}(K|_{U_I}, L_\nu|_{U_I}) \\
&\simeq \operatorname*{colim}_\nu \lim_{I \in P_r} \operatorname{Map}_{\mathcal{C}_{\Box}(U_I)}(K|_{U_I}, L_\nu|_{U_I}) \\
&\simeq \operatorname*{colim}_\nu \operatorname{Map}_{\mathcal{C}_{\Box}(\mathcal{Z})}(K, L_\nu).
\end{align*}
Hence $K$ is compact. The exact same calculation with an arbitrary direct sum $\bigoplus_\alpha L_\alpha$ of a uniformly bounded-below family $(L_\alpha)$ (using that restriction preserves direct sums and lower cohomological bounds, and that finite limits in $\mathrm{Sp}$ commute with arbitrary direct sums) proves the statement for pseudocompact objects.
\end{proof}

\begin{lemma}\label{lem:inf-cat}
The following categorical facts hold in $\operatorname{Pr}_{\mathrm{st}}^L$ and $\operatorname{CAlg}(\operatorname{Pr}_{\mathrm{st}}^L)$:
\begin{enumerate}[label=(\arabic*)]
\item \emph{Limits and lifting to essential images.} Let $F\colon \mathcal{C} \to \mathcal{D}$ be a fully faithful functor of $\infty$-categories and let $K$ be a small simplicial set. Then postcomposition $F_*\colon \operatorname{Fun}(K, \mathcal{C}) \to \operatorname{Fun}(K, \mathcal{D})$ is fully faithful, and a diagram $D\colon K \to \mathcal{D}$ lies in the essential image of $F_*$ if and only if $D(k)$ lies in the essential image of $F$ for every vertex $k \in K$. Moreover, if $(F_i\colon \mathcal{C}_i \to \mathcal{D}_i)_{i \in I}$ is a natural transformation of diagrams $I \to \operatorname{CAlg}(\operatorname{Pr}_{\mathrm{st}}^L)$ such that each $F_i$ is fully faithful, then the induced limit functor
\[
F = \lim_{i \in I} F_i\colon \lim_{i \in I} \mathcal{C}_i \longrightarrow \lim_{i \in I} \mathcal{D}_i
\]
is fully faithful, colimit-preserving, and strong symmetric monoidal, and an object $d = (d_i) \in \lim_{i \in I} \mathcal{D}_i$ lies in the essential image of $F$ if and only if $d_i$ lies in the essential image of $F_i$ for every $i \in I$.
\item \emph{Module categories under fully faithful symmetric monoidal functors.} Let $F\colon \mathcal{C} \to \mathcal{D}$ be a fully faithful, colimit-preserving, strong symmetric monoidal functor in $\operatorname{CAlg}(\operatorname{Pr}_{\mathrm{st}}^L)$, and let $A \in \operatorname{CAlg}(\mathcal{C})$. Then the induced functor
\[
F_A\colon \operatorname{Mod}_A(\mathcal{C}) \longrightarrow \operatorname{Mod}_{FA}(\mathcal{D})
\]
is fully faithful, colimit-preserving, and strong symmetric monoidal. Furthermore, an object $N \in \operatorname{Mod}_{FA}(\mathcal{D})$ lies in the essential image of $F_A$ if and only if its underlying object $U_{FA}(N) \in \mathcal{D}$ lies in the essential image of $F$.
\item \emph{Gluing right adjoints via Beck--Chevalley.} Let $I$ be a small $\infty$-category and let $L_\bullet\colon \mathcal{C}_\bullet \to \mathcal{D}_\bullet$ be a natural transformation of diagrams $I \to \operatorname{Cat}_{\infty}$ with transition functors $u_\alpha\colon \mathcal{C}_i \to \mathcal{C}_j$ and $v_\alpha\colon \mathcal{D}_i \to \mathcal{D}_j$ for each morphism $\alpha\colon i \to j$ in $I$. Suppose that every $L_i$ admits a right adjoint $R_i\colon \mathcal{D}_i \to \mathcal{C}_i$, and that for every $\alpha\colon i \to j$ the canonical Beck--Chevalley mate
\[
\mathrm{bc}_\alpha\colon u_\alpha \circ R_i \longrightarrow R_j \circ v_\alpha
\]
is an equivalence. Then the limit functor $L = \lim_{i \in I} L_i\colon \lim_{i \in I} \mathcal{C}_i \to \lim_{i \in I} \mathcal{D}_i$ admits a right adjoint $R = \lim_{i \in I} R_i$ computed termwise.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $\mathcal{D}' \subset \mathcal{D}$ be the full subcategory spanned by the essential image of $F$. Since $F$ is fully faithful, it factors as an equivalence $\mathcal{C} \xrightarrow{\sim} \mathcal{D}'$ followed by the full subcategory inclusion $\mathcal{D}' \hookrightarrow \mathcal{D}$. Postcomposition with an equivalence is an equivalence $\operatorname{Fun}(K, \mathcal{C}) \xrightarrow{\sim} \operatorname{Fun}(K, \mathcal{D}')$, and $\operatorname{Fun}(K, \mathcal{D}') \hookrightarrow \operatorname{Fun}(K, \mathcal{D})$ is the full subcategory spanned by those functors landing in $\mathcal{D}'$ on every vertex of $K$. This proves the first assertion.

For the second assertion, the limit $F = \lim_{i \in I} F_i$ is computed in $\operatorname{CAlg}(\operatorname{Pr}_{\mathrm{st}}^L)$ (hence automatically colimit-preserving and strong symmetric monoidal \cite[Corollary~3.2.2.5]{Lur17}). On mapping spaces, $\operatorname{Map}_{\lim \mathcal{C}_i}(c, c') \simeq \lim_{i \in I} \operatorname{Map}_{\mathcal{C}_i}(c_i, c'_i) \xrightarrow{\sim} \lim_{i \in I} \operatorname{Map}_{\mathcal{D}_i}(F_i c_i, F_i c'_i) \simeq \operatorname{Map}_{\lim \mathcal{D}_i}(Fc, Fc')$, proving that $F$ is fully faithful. Finally, let $\mathcal{D}'_i \subset \mathcal{D}_i$ be the essential image of $F_i$; because $F_\bullet$ is a natural transformation, the transition functors $v_\alpha\colon \mathcal{D}_i \to \mathcal{D}_j$ carry $\mathcal{D}'_i$ into $\mathcal{D}'_j$. Thus $\lim_{i \in I} \mathcal{C}_i \xrightarrow{\sim} \lim_{i \in I} \mathcal{D}'_i$, and $\lim_{i \in I} \mathcal{D}'_i \hookrightarrow \lim_{i \in I} \mathcal{D}_i$ is the full subcategory of cartesian sections $d = (d_i)$ with $d_i \in \mathcal{D}'_i$ for every $i \in I$.

(2) Because $F$ is strong symmetric monoidal and colimit-preserving, $F_A\colon \operatorname{Mod}_A(\mathcal{C}) \to \operatorname{Mod}_{FA}(\mathcal{D})$ is strong symmetric monoidal and colimit-preserving \cite[Proposition~4.8.4.6]{Lur17}, and fits into a commutative square with the free-module and forgetful adjunctions:
\[
\begin{array}{ccc}
\operatorname{Mod}_A(\mathcal{C}) & \xrightarrow{\;F_A\;} & \operatorname{Mod}_{FA}(\mathcal{D}) \\
U_A\Big\downarrow\phantom{U_A} & & \phantom{U_{FA}}\Big\downarrow U_{FA} \\
\mathcal{C} & \xrightarrow{\;F\;} & \mathcal{D},
\end{array}
\qquad
F_A(A \otimes X) \simeq FA \otimes F(X).
\]
To prove that $F_A$ is fully faithful, let $M, M' \in \operatorname{Mod}_A(\mathcal{C})$. If $M = A \otimes X$ is a free $A$-module ($X \in \mathcal{C}$), then using the free/forgetful adjunctions and full faithfulness of $F$:
\begin{align*}
\operatorname{Map}_{\operatorname{Mod}_{FA}(\mathcal{D})}(F_A(A \otimes X), F_A(M'))
&\simeq \operatorname{Map}_{\operatorname{Mod}_{FA}(\mathcal{D})}(FA \otimes FX, F_A M') \\
&\simeq \operatorname{Map}_{\mathcal{D}}(FX, U_{FA} F_A M') \\
&\simeq \operatorname{Map}_{\mathcal{D}}(FX, F U_A M') \\
&\simeq \operatorname{Map}_{\mathcal{C}}(X, U_A M') \\
&\simeq \operatorname{Map}_{\operatorname{Mod}_A(\mathcal{C})}(A \otimes X, M').
\end{align*}
For a general $M \in \operatorname{Mod}_A(\mathcal{C})$, the monadic bar construction \cite[Proposition~4.7.3.14]{Lur17} exhibits $M \simeq |\operatorname{Bar}_{\bullet}(A, A, M)|$ as the geometric realization of a simplicial diagram of free $A$-modules $[n] \mapsto A^{\otimes (n+1)} \otimes U_A(M)$. Because $F_A$ preserves geometric realizations, we obtain
\begin{align*}
\operatorname{Map}_{\operatorname{Mod}_{FA}(\mathcal{D})}(F_A M, F_A M')
&\simeq \lim_{[n] \in \Delta} \operatorname{Map}_{\operatorname{Mod}_{FA}(\mathcal{D})}\!\left(F_A(A^{\otimes (n+1)} \otimes U_A M), F_A M'\right) \\
&\simeq \lim_{[n] \in \Delta} \operatorname{Map}_{\operatorname{Mod}_A(\mathcal{C})}\!\left(A^{\otimes (n+1)} \otimes U_A M, M'\right) \\
&\simeq \operatorname{Map}_{\operatorname{Mod}_A(\mathcal{C})}(M, M'),
\end{align*}
proving that $F_A$ is fully faithful.

Now let $N \in \operatorname{Mod}_{FA}(\mathcal{D})$ be an object such that $U_{FA}(N) \simeq F(X)$ for some $X \in \mathcal{C}$. Form the simplicial bar resolution $\operatorname{Bar}_{\bullet}(FA, FA, N) \in \operatorname{Fun}(\Delta^{\mathrm{op}}, \operatorname{Mod}_{FA}(\mathcal{D}))$ with $n$-simplices
\[
\operatorname{Bar}_n(FA, FA, N) \simeq (FA)^{\otimes (n+1)} \otimes U_{FA}(N) \simeq F_A\!\left(A^{\otimes (n+1)} \otimes X\right)
\]
and geometric realization $|\operatorname{Bar}_{\bullet}(FA, FA, N)| \xrightarrow{\sim} N$ \cite[Theorem~4.7.3.5]{Lur17}. Because every term of the simplicial diagram $\operatorname{Bar}_{\bullet}(FA, FA, N)$ lies in the essential image of the fully faithful functor $F_A$, part~(1) lifts $\operatorname{Bar}_{\bullet}(FA, FA, N)$ to a simplicial diagram $B_{\bullet} \in \operatorname{Fun}(\Delta^{\mathrm{op}}, \operatorname{Mod}_A(\mathcal{C}))$ equipped with an equivalence $F_A(B_{\bullet}) \simeq \operatorname{Bar}_{\bullet}(FA, FA, N)$. Setting $M := |B_{\bullet}| \in \operatorname{Mod}_A(\mathcal{C})$ and using colimit preservation of $F_A$ gives
\[
F_A(M) \simeq |F_A(B_{\bullet})| \simeq |\operatorname{Bar}_{\bullet}(FA, FA, N)| \simeq N,
\]
showing that $N$ lies in the essential image of $F_A$. The converse is immediate from $U_{FA} \circ F_A \simeq F \circ U_A$.

(3) Passing to Cartesian fibrations via the Grothendieck construction \cite[Section~3.2]{Lur09}, the natural transformation $L_\bullet\colon \mathcal{C}_\bullet \to \mathcal{D}_\bullet$ corresponds to a functor of Cartesian fibrations $\widetilde{L}\colon \widetilde{\mathcal{C}} \to \widetilde{\mathcal{D}}$ over $I^{\mathrm{op}}$ that preserves Cartesian edges. By Lurie's relative adjunction criterion \cite[Proposition~7.3.2.6]{Lur17}, $\widetilde{L}$ admits a right adjoint $\widetilde{R}\colon \widetilde{\mathcal{D}} \to \widetilde{\mathcal{C}}$ relative to $I^{\mathrm{op}}$ precisely because each fiberwise functor $L_i$ admits a right adjoint $R_i$. Moreover, an edge in $\widetilde{\mathcal{D}}$ lying over $\alpha^{\mathrm{op}}\colon j \to i$ is Cartesian if and only if it corresponds to $v_\alpha$, and $\widetilde{R}$ sends it to the composite $u_\alpha R_i(d) \xrightarrow{\mathrm{bc}_\alpha} R_j v_\alpha(d)$; hence $\widetilde{R}$ preserves Cartesian edges if and only if every Beck--Chevalley mate $\mathrm{bc}_\alpha\colon u_\alpha R_i \to R_j v_\alpha$ is an equivalence. When this holds, applying $\operatorname{Fun}^{\mathrm{Cart}}_{/I^{\mathrm{op}}}(I^{\mathrm{op}}, -)$ (which computes the limit of the diagram \cite[Corollary~3.3.3.2]{Lur09}) sends the relative adjunction $\widetilde{L} \dashv \widetilde{R}$ to the desired adjunction $L = \lim_i L_i \dashv \lim_i R_i = R$.
\end{proof}

\section{Analytic-ring pushouts and relative realizations over Tate rings}\label{app:analytic}

In this appendix, we prove the analytic-ring pushout, Tor-independent base-change, bounded-chart refinement, and affine Tate-affinoid module results invoked in Sections~\ref{sec:rel-ff} and~\ref{sec:loc-huber}.

\subsection{Integral pairs and Tor-independent base change}

For any discrete ring $B$, let $B_{\mathrm{disc}}$ denote $B$ with the discrete topology and write $(B_{\mathrm{disc}}, B_{\mathrm{disc}}^+)^{\Box}$ for the solid analytic ring structure associated to the discrete Huber pair $(B, B)$ (i.e., where all elements of $B$ are integral; equivalently, the pushout along $\mathbb{Z}[T] \to B$ of $\mathbb{Z}_{\Box}$). Note that in \cite[A.7--A.9]{LH26}, for a discrete ring $B$, the analytic ring with trivial completeness condition on $B_{\mathrm{disc}}$ is denoted $B_{\mathrm{disc}}$ (so $D(B_{\mathrm{disc}}) = D(\operatorname{Cond}(B_{\mathrm{disc}}))$), while for a ring homomorphism $R \to B$ over a complete Tate Huber pair $(R, R^+)$, the relative algebraic analytic ring is defined as the pushout in $\operatorname{AnRing}$:
\[
B_R^{\mathrm{alg}} := (R, R^+)^{\Box} \otimes_{(R_{\mathrm{disc}}, R_{\mathrm{disc}})} (B_{\mathrm{disc}}, B_{\mathrm{disc}}),
\]
meaning the analytic ring structure on the condensed animated ring $\underline{R} \otimes_{R_{\mathrm{disc}}}^{\mathbf{L}} B_{\mathrm{disc}}$ induced from $(R, R^+)^{\Box}$ \cite[A.9]{LH26}.

\begin{lemma}\label{lem:integral-pair}
Let $\varphi\colon P \to B$ be a homomorphism of discrete commutative rings, and let $\mathcal{A}$ be an analytic ring equipped with a morphism of analytic rings $(P_{\mathrm{disc}}, P_{\mathrm{disc}}) \to \mathcal{A}$ (i.e., a map of discrete rings $P \to \pi_0 \underline{\mathcal{A}}(\ast)$). Then the pushout $\mathcal{B} := \mathcal{A} \otimes_{(P_{\mathrm{disc}}, P_{\mathrm{disc}})} (B_{\mathrm{disc}}, B_{\mathrm{disc}})$ in $\operatorname{AnRing}$ is given by the condensed animated ring
\[
\underline{\mathcal{B}} \simeq L_{\mathcal{A}}\!\left(\underline{\mathcal{A}} \otimes_{P_{\mathrm{disc}}}^{\mathbf{L}} B_{\mathrm{disc}}\right)
\]
equipped with the analytic ring structure induced from $\mathcal{A}$ along $\underline{\mathcal{A}} \to \underline{\mathcal{B}}$. In particular, if $\underline{\mathcal{A}} \otimes_{P_{\mathrm{disc}}}^{\mathbf{L}} B_{\mathrm{disc}}$ is already $\mathcal{A}$-complete, then $\underline{\mathcal{B}} \simeq \underline{\mathcal{A}} \otimes_{P_{\mathrm{disc}}}^{\mathbf{L}} B_{\mathrm{disc}}$, and a condensed $\underline{\mathcal{B}}$-module $M$ is $\mathcal{B}$-complete if and only if its restriction to $\underline{\mathcal{A}}$ is $\mathcal{A}$-complete.
\end{lemma}

\begin{proof}
By \cite[Proposition~12.8]{Sch26a}, given any analytic ring $\mathcal{A}$ and any morphism of condensed animated rings $\underline{\mathcal{A}} \to R$ such that $R$ is $\mathcal{A}$-complete, there exists a unique induced analytic ring structure $\mathcal{A}_{R/}$ on $R$ whose category of complete modules $D(\mathcal{A}_{R/})$ consists of those condensed $R$-modules whose underlying $\underline{\mathcal{A}}$-module is $\mathcal{A}$-complete; moreover, $\mathcal{A}_{R/}$ is characterized by the universal property that for any analytic ring $\mathcal{C}$,
\[
\operatorname{Map}_{\operatorname{AnRing}}(\mathcal{A}_{R/}, \mathcal{C}) \simeq \operatorname{Map}_{\operatorname{AnRing}}(\mathcal{A}, \mathcal{C}) \times_{\operatorname{Map}_{\operatorname{CondCAlg}}(\underline{\mathcal{A}}, \underline{\mathcal{C}})} \operatorname{Map}_{\operatorname{CondCAlg}}(R, \underline{\mathcal{C}}).
\]
On the other hand, for the discrete analytic ring $(P_{\mathrm{disc}}, P_{\mathrm{disc}})$ with trivial completeness condition (so every condensed $P_{\mathrm{disc}}$-module is complete), morphisms of analytic rings $(P_{\mathrm{disc}}, P_{\mathrm{disc}}) \to \mathcal{C}$ are simply morphisms of condensed animated rings $P_{\mathrm{disc}} \to \underline{\mathcal{C}}$, and similarly for $(B_{\mathrm{disc}}, B_{\mathrm{disc}})$.

Set $R := L_{\mathcal{A}}(\underline{\mathcal{A}} \otimes_{P_{\mathrm{disc}}}^{\mathbf{L}} B_{\mathrm{disc}})$, which is an $\mathcal{A}$-complete condensed animated $\underline{\mathcal{A}}$-algebra (as $L_{\mathcal{A}}$ is strong symmetric monoidal \cite[Proposition~12.4]{Sch26a}). For any analytic ring $\mathcal{C}$ equipped with a morphism $\mathcal{A} \to \mathcal{C}$, the underlying condensed animated ring $\underline{\mathcal{C}}$ is automatically $\mathcal{A}$-complete \cite[Proposition~12.6]{Sch26a}; therefore, by the universal properties of $L_{\mathcal{A}}$ and of the derived pushout $\underline{\mathcal{A}} \otimes_{P_{\mathrm{disc}}}^{\mathbf{L}} B_{\mathrm{disc}}$ in $\operatorname{CondCAlg}$, we have natural equivalences
\begin{align*}
\operatorname{Map}_{\operatorname{AnRing}}(\mathcal{A}_{R/}, \mathcal{C})
&\simeq \operatorname{Map}_{\operatorname{AnRing}}(\mathcal{A}, \mathcal{C}) \times_{\operatorname{Map}_{\operatorname{CondCAlg}}(\underline{\mathcal{A}}, \underline{\mathcal{C}})} \operatorname{Map}_{\operatorname{CondCAlg}}(R, \underline{\mathcal{C}}) \\
&\simeq \operatorname{Map}_{\operatorname{AnRing}}(\mathcal{A}, \mathcal{C}) \times_{\operatorname{Map}_{\operatorname{CondCAlg}}(\underline{\mathcal{A}}, \underline{\mathcal{C}})} \operatorname{Map}_{\operatorname{CondCAlg}}(\underline{\mathcal{A}} \otimes_{P_{\mathrm{disc}}}^{\mathbf{L}} B_{\mathrm{disc}}, \underline{\mathcal{C}}) \\
&\simeq \operatorname{Map}_{\operatorname{AnRing}}(\mathcal{A}, \mathcal{C}) \times_{\operatorname{Map}_{\operatorname{CondCAlg}}(P_{\mathrm{disc}}, \underline{\mathcal{C}})} \operatorname{Map}_{\operatorname{CondCAlg}}(B_{\mathrm{disc}}, \underline{\mathcal{C}}) \\
&\simeq \operatorname{Map}_{\operatorname{AnRing}}(\mathcal{A}, \mathcal{C}) \times_{\operatorname{Map}_{\operatorname{AnRing}}(P_{\mathrm{disc}}, \mathcal{C})} \operatorname{Map}_{\operatorname{AnRing}}(B_{\mathrm{disc}}, \mathcal{C}).
\end{align*}
By Yoneda's lemma, $\mathcal{A}_{R/}$ is the pushout $\mathcal{A} \otimes_{(P_{\mathrm{disc}}, P_{\mathrm{disc}})} (B_{\mathrm{disc}}, B_{\mathrm{disc}})$ in $\operatorname{AnRing}$. The final assertion is immediate when $\underline{\mathcal{A}} \otimes_{P_{\mathrm{disc}}}^{\mathbf{L}} B_{\mathrm{disc}}$ is already $\mathcal{A}$-complete.
\end{proof}

\begin{lemma}\label{lem:tor-indep-disc}
Let $(R, R^+) \to (R', {R'}^{+})$ be a morphism of complete Huber pairs, and let $B$ be an $R$-algebra such that $\operatorname{Tor}_i^R(B, R') = 0$ for all $i > 0$. Set $B' := B \otimes_R R'$. Then:
\begin{enumerate}[label=(\arabic*)]
\item In $D_{\Box}(R', {R'}^{+})$, there is a canonical equivalence of commutative algebras
\[
(R', {R'}^{+})^{\Box} \otimes_{(R, R^+)^{\Box}}^{\mathbf{L}} \operatorname{Cond}_R(B) \xrightarrow{\;\sim\;} \operatorname{Cond}_{R'}(B').
\]
\item For every $M \in D(B)$, there is a canonical equivalence in $D_{\Box}(R', {R'}^{+})$:
\[
(R', {R'}^{+})^{\Box} \otimes_{(R, R^+)^{\Box}}^{\mathbf{L}} \operatorname{Cond}_R(M) \xrightarrow{\;\sim\;} \operatorname{Cond}_{R'}\!\left(R' \otimes_R^{\mathbf{L}} M\right).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
We first prove~(2) for an arbitrary $M \in D(R)$. By definition of condensification \cite[Theorem~5.9]{And21}, $\operatorname{Cond}_R(M) = L_{(R, R^+)^{\Box}}(\underline{R} \otimes_{R_{\mathrm{disc}}}^{\mathbf{L}} M_{\mathrm{disc}})$ (in fact $\underline{R} \otimes_{R_{\mathrm{disc}}}^{\mathbf{L}} M_{\mathrm{disc}}$ is already $(R, R^+)^{\Box}$-complete when computed in $D_{\Box}(R, R^+)$ via colimit-preserving solid scalar extension from $R_{\mathrm{disc}}$). Specifically, the solid scalar-extension functor $D(R) \to D_{\Box}(R, R^+)$ is given by composing discrete condensification $D(R) \to D(R_{\mathrm{disc}})$ with analytic scalar extension $(R, R^+)^{\Box} \otimes_{R_{\mathrm{disc}}}^{\mathbf{L}} (-)$ \cite[Lemma~5.10]{And21}.

Consider the commutative square of morphisms of analytic rings
\[
\begin{array}{ccc}
R_{\mathrm{disc}} & \longrightarrow & R'_{\mathrm{disc}} \\
\Big\downarrow & & \Big\downarrow \\
(R, R^+)^{\Box} & \longrightarrow & (R', {R'}^{+})^{\Box}.
\end{array}
\]
By associativity of analytic scalar extension along this commutative square, for every $M \in D(R)$ we obtain natural equivalences
\begin{align*}
(R', {R'}^{+})^{\Box} \otimes_{(R, R^+)^{\Box}}^{\mathbf{L}} \operatorname{Cond}_R(M)
&\simeq (R', {R'}^{+})^{\Box} \otimes_{(R, R^+)^{\Box}}^{\mathbf{L}} \!\left((R, R^+)^{\Box} \otimes_{R_{\mathrm{disc}}}^{\mathbf{L}} M_{\mathrm{disc}}\right) \\
&\simeq (R', {R'}^{+})^{\Box} \otimes_{R_{\mathrm{disc}}}^{\mathbf{L}} M_{\mathrm{disc}} \\
&\simeq (R', {R'}^{+})^{\Box} \otimes_{R'_{\mathrm{disc}}}^{\mathbf{L}} \!\left(R'_{\mathrm{disc}} \otimes_{R_{\mathrm{disc}}}^{\mathbf{L}} M_{\mathrm{disc}}\right) \\
&\simeq (R', {R'}^{+})^{\Box} \otimes_{R'_{\mathrm{disc}}}^{\mathbf{L}} \!\left(R' \otimes_R^{\mathbf{L}} M\right)_{\mathrm{disc}} \\
&= \operatorname{Cond}_{R'}\!\left(R' \otimes_R^{\mathbf{L}} M\right),
\end{align*}
where the fourth step uses that discrete condensification $(- )_{\mathrm{disc}}\colon D(R) \to D(R_{\mathrm{disc}})$ is strong symmetric monoidal \cite[Lemma~5.7]{And21}. This proves~(2).

For~(1), take $M = B$ in~(2) and observe that all equivalences above are symmetric monoidal and hence respect commutative algebra structures. Since $\operatorname{Tor}_i^R(B, R') = 0$ for all $i > 0$, we have $R' \otimes_R^{\mathbf{L}} B \simeq (B \otimes_R R')[0] = B'[0]$ as commutative $R'$-algebras, yielding $(R', {R'}^{+})^{\Box} \otimes_{(R, R^+)^{\Box}}^{\mathbf{L}} \operatorname{Cond}_R(B) \xrightarrow{\sim} \operatorname{Cond}_{R'}(B')$.
\end{proof}

\subsection{Universal bounded charts, base change, and Tate-affinoid module descriptions}

We next verify rational base change and refinement independence for algebraic and analytic realizations over complete Tate Huber pairs.

\begin{lemma}\label{lem:bounded-bc}
Let $u\colon V' = \operatorname{Spa}(R', {R'}^{+}) \hookrightarrow V = \operatorname{Spa}(R, R^+)$ be a rational localization of strongly noetherian complete Tate affinoids, let $B$ be a finitely presented $R$-algebra, and set $B' := B \otimes_R R'$. Then:
\begin{enumerate}[label=(\arabic*)]
\item There is a canonical equivalence of analytic rings
\[
B_R^{\mathrm{alg}} \otimes_{(R, R^+)^{\Box}} (R', {R'}^{+})^{\Box} \xrightarrow{\;\sim\;} (B')_{R'}^{\mathrm{alg}},
\]
inducing $(\operatorname{Spec} B)^{\mathrm{alg}} \times_{V^{\Box}} (V')^{\Box} \xrightarrow{\sim} (\operatorname{Spec} B')^{\mathrm{alg}}$.
\item Choose a finite set of generators $b = (b_1, \dots, b_m)$ of $B$ over $R$ with image $b' = (b'_1, \dots, b'_m)$ in $B'$, and a topologically nilpotent unit $\varpi \in R^+$ with image $\varpi' \in {R'}^{+}$. Then for every $n \ge 0$, rational base change yields a canonical equivalence of universal bounded analytic rings
\[
B_{|\varpi^n b| \le 1}^{\mathrm{univ}} \otimes_{(R, R^+)^{\Box}} (R', {R'}^{+})^{\Box} \xrightarrow{\;\sim\;} (B')_{|{\varpi'}^n b'| \le 1}^{\mathrm{univ}}.
\]
Moreover, given any two choices of finite generating sets $(b, \varpi)$ and $(\tilde{b}, \tilde{\varpi})$ for $B$ over $R$, the resulting increasing sequences of universal bounded charts $(B_{|\varpi^n b| \le 1}^{\mathrm{univ}})_{n \ge 0}$ and $(B_{|\tilde{\varpi}^k \tilde{b}| \le 1}^{\mathrm{univ}})_{k \ge 0}$ are mutually cofinal (every chart in one sequence maps into a chart of the other).
\item Passing to sequential colimits yields a canonical equivalence of analytic stacks over $(V')^{\Box}$:
\[
(\operatorname{Spec} B)^{\mathrm{an}} \times_{V^{\Box}} (V')^{\Box} \xrightarrow{\;\sim\;} (\operatorname{Spec} B')^{\mathrm{an}},
\]
compatibly with $j_{\operatorname{Spec} B}$ and $j_{\operatorname{Spec} B'}$ and coherent under composition of rational localizations.
\end{enumerate}
\end{lemma}

\begin{proof}
Because $V' \hookrightarrow V$ is a rational localization of strongly noetherian complete Tate affinoids, $R \to R'$ is flat \cite[Lemma~2.2.6]{KL19}, so $\operatorname{Tor}_i^R(B, R') = 0$ for all $i > 0$.

(1) By definition, $B_R^{\mathrm{alg}} = (R, R^+)^{\Box} \otimes_{R_{\mathrm{disc}}} B_{\mathrm{disc}}$. Using associativity of pushouts in $\operatorname{AnRing}$ and flatness of $R \to R'$ (so that $R'_{\mathrm{disc}} \otimes_{R_{\mathrm{disc}}}^{\mathbf{L}} B_{\mathrm{disc}} \simeq B'_{\mathrm{disc}}$), we compute
\begin{align*}
B_R^{\mathrm{alg}} \otimes_{(R, R^+)^{\Box}} (R', {R'}^{+})^{\Box}
&\simeq (R', {R'}^{+})^{\Box} \otimes_{R_{\mathrm{disc}}} B_{\mathrm{disc}} \\
&\simeq (R', {R'}^{+})^{\Box} \otimes_{R'_{\mathrm{disc}}} \!\left(R'_{\mathrm{disc}} \otimes_{R_{\mathrm{disc}}} B_{\mathrm{disc}}\right) \\
&\simeq (R', {R'}^{+})^{\Box} \otimes_{R'_{\mathrm{disc}}} B'_{\mathrm{disc}} = (B')_{R'}^{\mathrm{alg}}.
\end{align*}
Applying $\operatorname{AnSpec}$ gives $(\operatorname{Spec} B)^{\mathrm{alg}} \times_{V^{\Box}} (V')^{\Box} \xrightarrow{\sim} (\operatorname{Spec} B')^{\mathrm{alg}}$.

(2) Recall from \cite[Lemma~A.8 and A.10]{LH26} that for the polynomial ring $P = R[T_1, \dots, T_m]$, the universal bounded chart $P_{|\varpi^n T| \le 1}^{\mathrm{univ}}$ is the solid analytic ring $(R\langle \varpi^n T_1, \dots, \varpi^n T_m \rangle, R^+\langle \varpi^n T_1, \dots, \varpi^n T_m \rangle)^{\Box}$, which is the solid pushout of $(R, R^+)^{\Box}$ along $\mathbb{Z}_{\Box} \to (\mathbb{Z}[\varpi^n T_1, \dots, \varpi^n T_m], \mathbb{Z}[\varpi^n T_1, \dots, \varpi^n T_m])^{\Box}$. For $B = P/I$, $B_{|\varpi^n b| \le 1}^{\mathrm{univ}}$ is defined as the pushout $P_{|\varpi^n T| \le 1}^{\mathrm{univ}} \otimes_{P_{\mathrm{disc}}} B_{\mathrm{disc}}$ in $\operatorname{AnRing}$.

Let $P' = R'[T_1, \dots, T_m]$, so $B' = P'/IP' = B \otimes_P P'$. Because $R\langle \varpi^n T_1, \dots, \varpi^n T_m \rangle \widehat{\otimes}_R R' \simeq R'\langle {\varpi'}^n T_1, \dots, {\varpi'}^n T_m \rangle$ as strongly noetherian Tate rings (indeed, $\operatorname{Spa}(R'\langle {\varpi'}^n T \rangle, {R'}^{+}\langle {\varpi'}^n T \rangle)$ is the fiber product of the polydisc $\operatorname{Spa}(R\langle \varpi^n T \rangle, R^+\langle \varpi^n T \rangle)$ over $V$ with the rational subdomain $V' \hookrightarrow V$), solid base change along $(R, R^+)^{\Box} \to (R', {R'}^{+})^{\Box}$ gives
\[
P_{|\varpi^n T| \le 1}^{\mathrm{univ}} \otimes_{(R, R^+)^{\Box}} (R', {R'}^{+})^{\Box} \xrightarrow{\;\sim\;} (P')_{|{\varpi'}^n T| \le 1}^{\mathrm{univ}}.
\]
Pushing out along $P_{\mathrm{disc}} \to B_{\mathrm{disc}}$ and using $P'_{\mathrm{disc}} \otimes_{P_{\mathrm{disc}}}^{\mathbf{L}} B_{\mathrm{disc}} \simeq B'_{\mathrm{disc}}$ (since $P \to P'$ is flat) yields
\begin{align*}
B_{|\varpi^n b| \le 1}^{\mathrm{univ}} \otimes_{(R, R^+)^{\Box}} (R', {R'}^{+})^{\Box}
&\simeq (P')_{|{\varpi'}^n T| \le 1}^{\mathrm{univ}} \otimes_{P_{\mathrm{disc}}} B_{\mathrm{disc}} \\
&\simeq (P')_{|{\varpi'}^n T| \le 1}^{\mathrm{univ}} \otimes_{P'_{\mathrm{disc}}} B'_{\mathrm{disc}} = (B')_{|{\varpi'}^n b'| \le 1}^{\mathrm{univ}}.
\end{align*}

For mutual cofinality of two generating sets $(b_1, \dots, b_m; \varpi)$ and $(\tilde{b}_1, \dots, \tilde{b}_k; \tilde{\varpi})$, express each $\tilde{b}_j$ as a polynomial $f_j(b_1, \dots, b_m)$ with coefficients in $R$. Because $\varpi$ and $\tilde{\varpi}$ are both topologically nilpotent units in $R$, there exists an integer $c \ge 1$ such that $\varpi^c \in \tilde{\varpi} R^+$ and $\tilde{\varpi}^c \in \varpi R^+$, and such that $\varpi^c$ times every coefficient of every polynomial $f_j$ lies in $R^+$. Let $d = \max_j \deg(f_j)$. Then whenever $|\varpi^n b_i| \le 1$ for all $i$, every monomial of degree $e \le d$ in the $b_i$ satisfies $|\varpi^{dn} b_1^{e_1} \cdots b_m^{e_m}| \le 1$, so $|\varpi^{dn+c} \tilde{b}_j| \le 1$ and hence $|\tilde{\varpi}^{c(dn+c)} \tilde{b}_j| \le 1$ for all $j = 1, \dots, k$. By the universal property of universal bounded charts (imposing integralness of the generators $\tilde{\varpi}^N \tilde{b}_j$ in the plus ring), the map $B_R^{\mathrm{alg}} \to B_{|\varpi^n b| \le 1}^{\mathrm{univ}}$ factors uniquely through $B_{|\tilde{\varpi}^{N} \tilde{b}| \le 1}^{\mathrm{univ}}$ for $N = c(dn + c)$! By symmetry, the two sequences are mutually cofinal.

(3) Recall that $(\operatorname{Spec} B)^{\mathrm{an}} \simeq \operatorname*{colim}_{n \ge 0} \operatorname{AnSpec} B_{|\varpi^n b| \le 1}^{\mathrm{univ}}$ (by the intertwining of $\mathcal{U}_n$ and $\underline{\mathcal{U}}_n$ in \cite[A.11 and~A.15]{LH26}). Because colimits in the $\infty$-topos $\operatorname{Shv}_{\mathcal{D}}(\operatorname{AnRing}^{\mathrm{op}})$ are universal \cite[Theorem~6.1.0.6]{Lur09}, pulling back along $(V')^{\Box} \to V^{\Box}$ commutes with the sequential colimit and applies~(2) termwise to yield
\[
(\operatorname{Spec} B)^{\mathrm{an}} \times_{V^{\Box}} (V')^{\Box} \simeq \operatorname*{colim}_{n \ge 0} \operatorname{AnSpec}\!\left((B')_{|{\varpi'}^n b'| \le 1}^{\mathrm{univ}}\right) \simeq (\operatorname{Spec} B')^{\mathrm{an}},
\]
compatibly with the maps to $(\operatorname{Spec} B)^{\mathrm{alg}}$ and $(\operatorname{Spec} B')^{\mathrm{alg}}$ and coherent under composition of rational localizations.
\end{proof}

Finally, we establish the module description of affine algebraic realizations and relative full faithfulness over a complete Tate Huber pair.

\begin{lemma}\label{lem:tate-affine-mod}
Let $(R, R^+)$ be a complete Tate Huber pair, let $B$ be a finitely presented $R$-algebra, and let $q\colon U = \operatorname{Spec} B \to \operatorname{Spec} R$ be the structural morphism. Then:
\begin{enumerate}[label=(\arabic*)]
\item There is a canonical symmetric monoidal equivalence
\[
\mathcal{C}_{\Box}(U^{\mathrm{alg}}) \xrightarrow{\;\sim\;} \operatorname{Mod}_{\operatorname{Cond}_R(B)}(D_{\Box}(R, R^+))
\]
under which $\mathbf{R}q_*^{\mathrm{alg}}$ corresponds to the forgetful functor and $(q^{\mathrm{alg}})^*$ corresponds to scalar extension $\operatorname{Cond}_R(B) \otimes (-)$.
\item Condensification induces a functor
\[
\alpha_U^{\mathrm{alg}}\colon D(B) \simeq \operatorname{Mod}_B(D(R)) \longrightarrow \operatorname{Mod}_{\operatorname{Cond}_R(B)}(D_{\Box}(R, R^+)) \simeq \mathcal{C}_{\Box}(U^{\mathrm{alg}})
\]
which is fully faithful, colimit-preserving, and strong symmetric monoidal, and satisfies $\mathbf{R}q_*^{\mathrm{alg}} \circ \alpha_U^{\mathrm{alg}} \simeq \operatorname{Cond}_R \circ \mathbf{R}q_*$. Moreover, an object $K \in \mathcal{C}_{\Box}(U^{\mathrm{alg}})$ lies in the essential image of $\alpha_U^{\mathrm{alg}}$ if and only if $\mathbf{R}q_*^{\mathrm{alg}}(K)$ lies in the essential image of $\operatorname{Cond}_R\colon D(R) \to D_{\Box}(R, R^+)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By definition, $U^{\mathrm{alg}} = \operatorname{AnSpec} B_R^{\mathrm{alg}}$, where $B_R^{\mathrm{alg}} = (R, R^+)^{\Box} \otimes_{R_{\mathrm{disc}}} B_{\mathrm{disc}}$ in $\operatorname{AnRing}$. By Lemma~\ref{lem:integral-pair}, the underlying condensed animated ring of $B_R^{\mathrm{alg}}$ is
\[
\underline{B_R^{\mathrm{alg}}} \simeq L_{(R, R^+)^{\Box}}\!\left(\underline{R} \otimes_{R_{\mathrm{disc}}}^{\mathbf{L}} B_{\mathrm{disc}}\right) = \operatorname{Cond}_R(B) \in \operatorname{CAlg}(D_{\Box}(R, R^+)),
\]
and the analytic ring structure on $B_R^{\mathrm{alg}}$ is the one induced from $(R, R^+)^{\Box}$. By \cite[Proposition~12.8]{Sch26a}, a condensed $\operatorname{Cond}_R(B)$-module is $B_R^{\mathrm{alg}}$-complete if and only if its underlying condensed $\underline{R}$-module is $(R, R^+)^{\Box}$-complete. Consequently, $D(B_R^{\mathrm{alg}}) = \mathcal{C}_{\Box}(U^{\mathrm{alg}})$ identifies canonically and symmetrically monoidally with $\operatorname{Mod}_{\operatorname{Cond}_R(B)}(D_{\Box}(R, R^+))$, with $\mathbf{R}q_*^{\mathrm{alg}}$ the forgetful functor and $(q^{\mathrm{alg}})^*$ the free-module functor $\operatorname{Cond}_R(B) \otimes (-)$.

(2) By \cite[Theorem~5.9 and Lemma~5.10]{And21}, the condensification functor $\operatorname{Cond}_R\colon D(R) \to D_{\Box}(R, R^+)$ is fully faithful, colimit-preserving, and strong symmetric monoidal. Applying Lemma~\ref{lem:inf-cat}(2) to $F = \operatorname{Cond}_R$ and $A = B \in \operatorname{CAlg}(D(R))$ immediately yields all assertions of~(2).
\end{proof}

\begin{proposition}\label{prop:tate-rel-ff}
Let $(R, R^+)$ be a complete Tate Huber pair and let $T \to \operatorname{Spec} R$ be a separated finitely presented morphism. Gluing the affine functors of Lemma~\ref{lem:tate-affine-mod} along a finite affine open cover of $T$ defines a fully faithful, colimit-preserving, strong symmetric monoidal functor
\[
\alpha_T^{\mathrm{alg}}\colon D_{\mathrm{qc}}(T) \longrightarrow \mathcal{C}_{\Box}(T^{\mathrm{alg}}),
\]
independent of the choice of cover and compatible with derived pullbacks along morphisms $h\colon T' \to T$ of separated finitely presented $R$-schemes: $(h^{\mathrm{alg}})^* \circ \alpha_T^{\mathrm{alg}} \simeq \alpha_{T'}^{\mathrm{alg}} \circ \mathbf{L}h^*$.
\end{proposition}

\begin{proof}
Choose a finite affine open cover $(U_a)_{a=1}^m$ of $T$. Because $T$ is separated over the affine scheme $\operatorname{Spec} R$, every finite intersection $U_{a_0 \cdots a_k} = U_{a_0} \cap \dots \cap U_{a_k}$ is affine and finitely presented over $\operatorname{Spec} R$. By Zariski descent for $D_{\mathrm{qc}}(T)$ and by stack descent (Proposition~\ref{prop:stack-descent}) applied to the \v{C}ech realization of $T^{\mathrm{alg}}$ \cite[Theorem~A.13]{LH26}, we have symmetric monoidal equivalences
\[
D_{\mathrm{qc}}(T) \xrightarrow{\;\sim\;} \lim_{[k] \in \Delta} \prod_{a_0, \dots, a_k} D_{\mathrm{qc}}(U_{a_0 \cdots a_k}), \qquad
\mathcal{C}_{\Box}(T^{\mathrm{alg}}) \xrightarrow{\;\sim\;} \lim_{[k] \in \Delta} \prod_{a_0, \dots, a_k} \mathcal{C}_{\Box}(U_{a_0 \cdots a_k}^{\mathrm{alg}}).
\]
On each inclusion $U' = \operatorname{Spec} B' \hookrightarrow U = \operatorname{Spec} B$ of affine opens, strong symmetric monoidality of $\operatorname{Cond}_R$ identifies $(U')^{\mathrm{alg}}$-restriction with $\operatorname{Cond}_R(B') \otimes_{\operatorname{Cond}_R(B)} (-)$, compatibly with $\alpha_U^{\mathrm{alg}}$ and $\alpha_{U'}^{\mathrm{alg}}$. Thus the affine functors of Lemma~\ref{lem:tate-affine-mod} assemble into a morphism of cosimplicial diagrams in $\operatorname{CAlg}(\operatorname{Pr}_{\mathrm{st}}^L)$ whose termwise components are fully faithful. Applying Lemma~\ref{lem:inf-cat}(1) shows that the limit functor $\alpha_T^{\mathrm{alg}}\colon D_{\mathrm{qc}}(T) \to \mathcal{C}_{\Box}(T^{\mathrm{alg}})$ is fully faithful, colimit-preserving, and strong symmetric monoidal. Independence of the cover and compatibility with derived pullbacks follow by taking common finite affine refinements exactly as in Proposition~\ref{prop:rel-ff}(1).
\end{proof}

\end{document}